\documentclass[12pt,a4paper]{article}
\usepackage{amsfonts}
\usepackage{curvatureflows}
\newcommand{\CFfigurealt}[1]{\BeginAccSupp{method=escape,Alt={#1}}}
\newcommand{\CFfigureend}{\EndAccSupp{}}
\RequirePackage[unicode]{hyperref}
\newcommand{\CFnotation}{\phantomsection\hypertarget{cfnotation}{}\section*{Index of notation}\addcontentsline{toc}{section}{Index of notation}}
\newcommand{\CFglossary}{\phantomsection\section*{Glossary of key concepts}\addcontentsline{toc}{section}{Glossary of key concepts}}
\newcommand{\sml}{\sffamily\fontsize{10.1}{12.3}\selectfont}
\newcommand{\heading}[1]{\par\begingroup\color{Navy}\fontsize{22.5}{25}\selectfont\bfseries #1\par\endgroup\vspace{2pt}}
\newcommand{\subhead}[1]{\par\addvspace{9pt}{\sffamily\bfseries\color{Navy}\fontsize{13.5}{16.4}\selectfont #1\par}\vspace{-3pt}}
\newcommand{\CFtag}[1]{{\sffamily\bfseries\color{Navy}#1}}
\newcommand{\CFhyp}[1]{#1\par\nobreak}
\newcommand{\CFdata}[1]{#1\par\nobreak}
\newcommand{\CFcon}{\ignorespaces}
\newcommand{\CFuse}[2]{\hyperref[#1]{#2\,{\sml(p.\,\pageref*{#1})}}}
\newcommand{\CFproofhead}[2]{\par\addvspace{7pt}\Needspace{4\baselineskip}\CFtag{\hyperref[#1]{Proof of #2}}\par\nobreak}
\newcommand{\CFstep}[2]{\par\addvspace{6pt}\Needspace{3\baselineskip}{\sffamily\bfseries\color{Blue}Step #1\enspace ·\enspace\color{Navy}#2}\par\nobreak\vspace{-1pt}\ignorespaces}
\DeclareRobustCommand{\CFprog}[1]{\hyperref[cfprog:#1]{\mbox{[Prog~#1]}}}
\newcommand{\CFprogram}[5]{\par\addvspace{8pt}\Needspace{7\baselineskip}\phantomsection\label{cfprog:#1}%
\noindent\CFtag{[Prog #1]}\quad\texttt{anc/#2}\hfill\CFtag{#3}\par\nobreak
#4\par\nobreak\vspace{-2pt}{\sml #5\par}}
\usepackage{mathtools,booktabs,caption,enumitem,tabularx,needspace,titlesec,bookmark}
\input{glyphtounicode}
\CFmeta{2}{The MPF atlas in \(\mathbb R^3\)}{30 December 2026 · v4.4}
\hypersetup{pdftitle={An atlas of maximum-principle functions for curvature flows in \unichar{"211D}\unichar{"00B3}},
pdfsubject={Sharp thresholds for powers of H\unichar{"00F6}lder means},
pdfkeywords={maximum-principle function, curvature flow, power means, sharp exponents, 53E10, 35K55, 34A40},
pdfauthor={Martin Franzen},bookmarksnumbered=true,bookmarksdepth=2,bookmarksopenlevel=1,
pdflang={en},pdfpagelayout=TwoPageRight,linktoc=all}
\colorlet{slate}{Navy!90!Ink}
\titleformat{\section}{\raggedright\color{Navy}\bfseries\fontsize{17.4}{20.4}\selectfont}{\thesection}{.68em}{}
\titleformat{\subsection}{\color{Navy}\sffamily\bfseries\fontsize{13.5}{16.4}\selectfont}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{4pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newcommand{\lead}[1]{\par\addvspace{7pt}\Needspace{3\baselineskip}{\sffamily\bfseries\color{Navy}#1\par}\nobreak\vspace{-2pt}\ignorespaces}

\newcommand{\jump}[2]{\hyperref[#1]{#2\enspace p.\,\pageref*{#1}}}
\newcommand{\trail}[1]{\par\addvspace{8pt}{\sml\color{Navy}\textbf{#1}\par}}

\newcommand{\scopebox}[2]{\begin{tcolorbox}[colback=Note,colframe=Navy,leftrule=1pt]\textbf{#1.} #2\end{tcolorbox}}

\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par}

\setlist[itemize]{topsep=3pt,itemsep=2pt,leftmargin=1.5em}\setlist[enumerate]{topsep=3pt,itemsep=2pt,leftmargin=2.1em}
\newcommand{\R}{\mathbb R}\newcommand{\dd}{\mathrm d}

\newcommand{\Ee}{\mathcal E}\newcommand{\Gg}{\mathcal G}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\sgn}{sgn}
\allowdisplaybreaks[2]\emergencystretch=1.5em
\newcommand{\bP}{\widehat P}\newcommand{\vs}{\delta}\newcommand{\rx}{\varrho}\newcommand{\eps}{\varepsilon}
\newcommand{\Rr}{\mathcal R}\newcommand{\Aa}{\mathcal A}\newcommand{\adm}{\mathcal I}\newcommand{\PP}{\mathcal P}

\usetikzlibrary{positioning,backgrounds,patterns,decorations.pathreplacing}
\numberwithin{equation}{section}
\colorlet{navy}{Navy}\colorlet{link}{Navy}\colorlet{sea}{Navy}\colorlet{gold}{Gold}
\colorlet{soft}{Ink!85!white}\colorlet{pale}{Lem}\colorlet{boxb}{Result}
\colorlet{sky}{Pale}\colorlet{sand}{Note!72!white}\colorlet{rust}{Blue}
\newcommand{\para}[1]{\par\addvspace{5pt}\noindent{\color{Navy}\sffamily\bfseries #1}\enspace}
\newcommand{\normaltext}{\CFnormal}
\newcommand{\compacttext}{\CFcompact}
\newcommand{\resumetext}[1]{\noindent{\sffamily\color{Navy}#1\par}\smallskip}
\renewcommand{\CFwhere}[1]{\gdef\running{#1}}
\begin{document}
\normaltext
\input{opening}
\clearpage\CFnormal\setlength{\parskip}{4.2pt plus .6pt minus .4pt}
\clearpage
\CFwhere{1\enspace / \enspace The full classification}
\normaltext
\section{An atlas of maximum-principle functions}\label{sec:answer}
\begingroup\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}\setlength{\topsep}{2pt}

\noindent Read the order $\xi$ horizontally and the signed degree $\sigma\ne0$ vertically. For curvatures $0<a\le b$ put $H=a+b$, $K=ab$ and $\abs A=\sqrt{a^2+b^2}$. We use
\begin{equation}\label{hoelder}
F_\xi^\sigma=\sgn(\sigma)f_\xi^\sigma,\qquad f_\xi=(a^\xi+b^\xi)^{1/\xi}\ (\xi\ne0),\qquad f_0=\sqrt{ab}.
\end{equation}
Omitting $2^{-1/\xi}$ for $\xi\ne0$ only rescales time. Positive $\sigma$ gives contraction and negative $\sigma$ expansion.

\begin{CFmain}{\hyperref[cf:proof:1]{The complete map}}\label{thm:A}\label{cf:item:1}
\CFhyp{For principal curvatures $a,b>0$ take $F_\xi^\sigma=\sgn(\sigma)f_\xi^\sigma$, $s=|\sigma|>0$, where $f_\xi=(a^\xi+b^\xi)^{1/\xi}$ for real $\xi\ne0$ and $f_0=\sqrt{ab}$.}
A global MPF is a symmetric $C^2$ test $w$ on $(0,\infty)^2$ of homogeneity degree $\chi$ with $\sigma\chi>0$, zero on the diagonal and positive elsewhere. For $a<b$ require $w_a<0<w_b$ and nonpositive reaction and gradient coefficients $C_w,E_w,G_w$ as in \CFuse{def:mpf}{Definition~\ref*{def:mpf}}.
\CFcon There are continuous, strictly increasing functions $s_+,s_-\colon[0,\infty)\to[2,\infty)$ with $s_+(0)=s_-(0)=2$ such that $F_\xi^\sigma$ admits an MPF exactly in the following cases.
\begin{center}\normalfont\small\renewcommand{\arraystretch}{1.10}\begin{tabular*}{.80\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
\textbf{Order}&\textbf{Contraction} ($\sigma=s$)&\textbf{Expansion} ($\sigma=-s$)\\\midrule
$\xi>0$&$1<s\le s_+(\xi)$&$0<s\le1$\\
$\xi=0$&$1<s\le2$&$0<s\le2$\\
$\xi<0$&never&$0<s\le s_-(-\xi)$\\\bottomrule
\end{tabular*}\end{center}
For $m>0$ the two thresholds at orders $m$ and $-m$ satisfy
\begin{equation}\label{Am}
s_+(m)<s_-(m)<\Aa(m):=\min_{x>0}\Bigl[Q+\tfrac12(Q+1)e^{mx}\Bigr],\qquad Q=\coth\tfrac x2 ,
\end{equation}
and the two curves have a common asymptotic slope $\Lambda_\infty\ge1$ such that
\begin{equation}\label{slope}
\lim_{m\to\infty}\frac{s_+(m)}m=\lim_{m\to\infty}\frac{s_-(m)}m=\Lambda_\infty,\qquad s_-(m)>\Lambda_\infty m .
\end{equation}
\end{CFmain}\endgroup
\lead{Reading the axes and reflecting the speed}
At order zero contraction has speed \(K^{\sigma/2}\). The central slice includes \((0,2)\) and \((0,-2)\) but excludes \((0,1)\).

At order one, the upper endpoint \(s_+(1)\) is included. Replacing \(H^s\) by \(-H^{-s}\) keeps the order fixed and gives only \(0<s\le1\). Reflecting both coordinates instead gives \(-(H/K)^s\), whose upper endpoint is \(s_-(1)\).

\vfill\trail{\jump{proof:A}{Proof of Theorem A}\qquad \jump{fig:map}{Parameter map}}

\clearpage
\CFwhere{1\enspace / \enspace Reading the parameter plane}
\normaltext

\subhead{Reading the parameter plane}
The vertical axis records a signed degree. To find the reflected speed, rotate a point through half a turn about the origin. To keep the underlying mean fixed, stay on the same vertical line.

\begin{center}\captionsetup{hypcap=false}
\CFfigurealt{Parameter map with two curved boundaries and the exceptional vertical slice at order zero.}%
\begin{tikzpicture}[x=85bp,y=11.4bp,font=\footnotesize,line join=round]
\fill[sand] (-2,-10) rectangle (2,10);
\fill[sea] (0,1) -- plot coordinates {(0.000000,2.000000) (0.000100,2.000764) (0.001000,2.006445) (0.003000,2.017593) (0.010000,2.052242) (0.022516,2.108108) (0.035031,2.160444) (0.047547,2.210767) (0.060063,2.259732) (0.072579,2.307702) (0.085094,2.354906) (0.097610,2.401499) (0.110126,2.447594) (0.122642,2.493272) (0.135157,2.538598) (0.147673,2.583624) (0.160189,2.628389) (0.172704,2.672927) (0.185220,2.717266) (0.197736,2.761428) (0.210252,2.805433) (0.222767,2.849299) (0.235283,2.893038) (0.247799,2.936664) (0.260314,2.980188) (0.272830,3.023619) (0.285346,3.066965) (0.297862,3.110234) (0.310377,3.153433) (0.322893,3.196567) (0.335409,3.239641) (0.347925,3.282662) (0.360440,3.325632) (0.372956,3.368555) (0.385472,3.411436) (0.397987,3.454277) (0.410503,3.497081) (0.423019,3.539850) (0.435535,3.582588) (0.448050,3.625297) (0.460566,3.667978) (0.473082,3.710633) (0.485597,3.753264) (0.498113,3.795873) (0.510629,3.838461) (0.523145,3.881029) (0.535660,3.923579) (0.548176,3.966113) (0.560692,4.008629) (0.573208,4.051131) (0.585723,4.093618) (0.598239,4.136092) (0.610755,4.178554) (0.623270,4.221004) (0.635786,4.263443) (0.648302,4.305871) (0.660818,4.348290) (0.673333,4.390700) (0.685849,4.433101) (0.698365,4.475493) (0.710881,4.517879) (0.723396,4.560257) (0.735912,4.602628) (0.748428,4.644992) (0.760943,4.687350) (0.773459,4.729704) (0.785975,4.772051) (0.798491,4.814392) (0.811006,4.856730) (0.823522,4.899063) (0.836038,4.941391) (0.848553,4.983715) (0.861069,5.026036) (0.873585,5.068353) (0.886101,5.110668) (0.898616,5.152977) (0.911132,5.195285) (0.923648,5.237590) (0.936164,5.279891) (0.948679,5.322191) (0.961195,5.364488) (0.973711,5.406783) (0.986226,5.449075) (0.998742,5.491366) (1.011258,5.533654) (1.023774,5.575941) (1.036289,5.618227) (1.048805,5.660511) (1.061321,5.702792) (1.073836,5.745073) (1.086352,5.787353) (1.098868,5.829631) (1.111384,5.871908) (1.123899,5.914185) (1.136415,5.956460) (1.148931,5.998734) (1.161447,6.041007) (1.173962,6.083280) (1.186478,6.125552) (1.198994,6.167824) (1.211509,6.210093) (1.224025,6.252364) (1.236541,6.294633) (1.249057,6.336902) (1.261572,6.379170) (1.274088,6.421438) (1.286604,6.463706) (1.299119,6.505973) (1.311635,6.548242) (1.324151,6.590507) (1.336667,6.632775) (1.349182,6.675040) (1.361698,6.717307) (1.374214,6.759572) (1.386730,6.801838) (1.399245,6.844104) (1.411761,6.886369) (1.424277,6.928635) (1.436792,6.970901) (1.449308,7.013166) (1.461824,7.055431) (1.474340,7.097699) (1.486855,7.139963) (1.499371,7.182228) (1.511887,7.224494) (1.524403,7.266760) (1.536918,7.309027) (1.549434,7.351293) (1.561950,7.393558) (1.574465,7.435824) (1.586981,7.478090) (1.599497,7.520357) (1.612013,7.562624) (1.624528,7.604890) (1.637044,7.647158) (1.649560,7.689425) (1.662075,7.731692) (1.674591,7.773960) (1.687107,7.816229) (1.699623,7.858497) (1.712138,7.900766) (1.724654,7.943033) (1.737170,7.985302) (1.749686,8.027572) (1.762201,8.069841) (1.774717,8.112111) (1.787233,8.154381) (1.799748,8.196650) (1.812264,8.238920) (1.824780,8.281191) (1.837296,8.323462) (1.849811,8.365733) (1.862327,8.408004) (1.874843,8.450278) (1.887358,8.492549) (1.899874,8.534821) (1.912390,8.577094) (1.924906,8.619367) (1.937421,8.661640) (1.949937,8.703913) (1.962453,8.746187) (1.974969,8.788462) (1.987484,8.830736) (2.000000,8.873011)} |- (0,1);
\fill[sea] (0,0) -- plot coordinates {(-0.000000,-2.000000) (-0.000100,-2.001075) (-0.001000,-2.008477) (-0.003000,-2.022263) (-0.010000,-2.063177) (-0.022516,-2.126758) (-0.035031,-2.185058) (-0.047547,-2.240432) (-0.060063,-2.293861) (-0.072579,-2.345875) (-0.085094,-2.396803) (-0.097610,-2.446864) (-0.110126,-2.496217) (-0.122642,-2.544977) (-0.135157,-2.593234) (-0.147673,-2.641058) (-0.160189,-2.688504) (-0.172704,-2.735619) (-0.185220,-2.782441) (-0.197736,-2.829002) (-0.210252,-2.875328) (-0.222767,-2.921442) (-0.235283,-2.967365) (-0.247799,-3.013113) (-0.260314,-3.058701) (-0.272830,-3.104143) (-0.285346,-3.149451) (-0.297862,-3.194635) (-0.310377,-3.239704) (-0.322893,-3.284666) (-0.335409,-3.329530) (-0.347925,-3.374300) (-0.360440,-3.418985) (-0.372956,-3.463589) (-0.385472,-3.508117) (-0.397987,-3.552575) (-0.410503,-3.596965) (-0.423019,-3.641293) (-0.435535,-3.685562) (-0.448050,-3.729774) (-0.460566,-3.773933) (-0.473082,-3.818042) (-0.485597,-3.862104) (-0.498113,-3.906120) (-0.510629,-3.950094) (-0.523145,-3.994025) (-0.535660,-4.037919) (-0.548176,-4.081775) (-0.560692,-4.125596) (-0.573208,-4.169383) (-0.585723,-4.213138) (-0.598239,-4.256861) (-0.610755,-4.300555) (-0.623270,-4.344221) (-0.635786,-4.387860) (-0.648302,-4.431472) (-0.660818,-4.475059) (-0.673333,-4.518622) (-0.685849,-4.562162) (-0.698365,-4.605679) (-0.710881,-4.649175) (-0.723396,-4.692650) (-0.735912,-4.736106) (-0.748428,-4.779541) (-0.760943,-4.822959) (-0.773459,-4.866358) (-0.785975,-4.909740) (-0.798491,-4.953105) (-0.811006,-4.996455) (-0.823522,-5.039788) (-0.836038,-5.083105) (-0.848553,-5.126409) (-0.861069,-5.169697) (-0.873585,-5.212972) (-0.886101,-5.256234) (-0.898616,-5.299482) (-0.911132,-5.342718) (-0.923648,-5.385942) (-0.936164,-5.429154) (-0.948679,-5.472353) (-0.961195,-5.515542) (-0.973711,-5.558720) (-0.986226,-5.601886) (-0.998742,-5.645042) (-1.011258,-5.688188) (-1.023774,-5.731325) (-1.036289,-5.774452) (-1.048805,-5.817570) (-1.061321,-5.860677) (-1.073836,-5.903776) (-1.086352,-5.946867) (-1.098868,-5.989949) (-1.111384,-6.033022) (-1.123899,-6.076087) (-1.136415,-6.119145) (-1.148931,-6.162194) (-1.161447,-6.205236) (-1.173962,-6.248271) (-1.186478,-6.291299) (-1.198994,-6.334319) (-1.211509,-6.377332) (-1.224025,-6.420339) (-1.236541,-6.463339) (-1.249057,-6.506333) (-1.261572,-6.549319) (-1.274088,-6.592300) (-1.286604,-6.635275) (-1.299119,-6.678244) (-1.311635,-6.721206) (-1.324151,-6.764163) (-1.336667,-6.807114) (-1.349182,-6.850059) (-1.361698,-6.893001) (-1.374214,-6.935934) (-1.386730,-6.978865) (-1.399245,-7.021788) (-1.411761,-7.064709) (-1.424277,-7.107622) (-1.436792,-7.150531) (-1.449308,-7.193436) (-1.461824,-7.236336) (-1.474340,-7.279232) (-1.486855,-7.322122) (-1.499371,-7.365008) (-1.511887,-7.407890) (-1.524403,-7.450768) (-1.536918,-7.493640) (-1.549434,-7.536509) (-1.561950,-7.579374) (-1.574465,-7.622235) (-1.586981,-7.665093) (-1.599497,-7.707944) (-1.612013,-7.750793) (-1.624528,-7.793637) (-1.637044,-7.836479) (-1.649560,-7.879316) (-1.662075,-7.922151) (-1.674591,-7.964981) (-1.687107,-8.007808) (-1.699623,-8.050631) (-1.712138,-8.093450) (-1.724654,-8.136267) (-1.737170,-8.179080) (-1.749686,-8.221890) (-1.762201,-8.264697) (-1.774717,-8.307500) (-1.787233,-8.350299) (-1.799748,-8.393096) (-1.812264,-8.435889) (-1.824780,-8.478680) (-1.837296,-8.521470) (-1.849811,-8.564253) (-1.862327,-8.607035) (-1.874843,-8.649814) (-1.887358,-8.692592) (-1.899874,-8.735363) (-1.912390,-8.778133) (-1.924906,-8.820902) (-1.937421,-8.863666) (-1.949937,-8.906429) (-1.962453,-8.949190) (-1.974969,-8.991946) (-1.987484,-9.034700) (-2.000000,-9.077452)} |- (0,0);
\fill[sea] (0,0) rectangle (2,-1);
\foreach \x in {-1,0,1} \draw[navy!35,densely dotted] (\x,-10)--(\x,10);
\draw[gold,line width=1.9bp,preaction={draw=Navy,line width=2.5bp}] (0,1)--plot coordinates {(0.000000,2.000000) (0.000100,2.000764) (0.001000,2.006445) (0.003000,2.017593) (0.010000,2.052242) (0.022516,2.108108) (0.035031,2.160444) (0.047547,2.210767) (0.060063,2.259732) (0.072579,2.307702) (0.085094,2.354906) (0.097610,2.401499) (0.110126,2.447594) (0.122642,2.493272) (0.135157,2.538598) (0.147673,2.583624) (0.160189,2.628389) (0.172704,2.672927) (0.185220,2.717266) (0.197736,2.761428) (0.210252,2.805433) (0.222767,2.849299) (0.235283,2.893038) (0.247799,2.936664) (0.260314,2.980188) (0.272830,3.023619) (0.285346,3.066965) (0.297862,3.110234) (0.310377,3.153433) (0.322893,3.196567) (0.335409,3.239641) (0.347925,3.282662) (0.360440,3.325632) (0.372956,3.368555) (0.385472,3.411436) (0.397987,3.454277) (0.410503,3.497081) (0.423019,3.539850) (0.435535,3.582588) (0.448050,3.625297) (0.460566,3.667978) (0.473082,3.710633) (0.485597,3.753264) (0.498113,3.795873) (0.510629,3.838461) (0.523145,3.881029) (0.535660,3.923579) (0.548176,3.966113) (0.560692,4.008629) (0.573208,4.051131) (0.585723,4.093618) (0.598239,4.136092) (0.610755,4.178554) (0.623270,4.221004) (0.635786,4.263443) (0.648302,4.305871) (0.660818,4.348290) (0.673333,4.390700) (0.685849,4.433101) (0.698365,4.475493) (0.710881,4.517879) (0.723396,4.560257) (0.735912,4.602628) (0.748428,4.644992) (0.760943,4.687350) (0.773459,4.729704) (0.785975,4.772051) (0.798491,4.814392) (0.811006,4.856730) (0.823522,4.899063) (0.836038,4.941391) (0.848553,4.983715) (0.861069,5.026036) (0.873585,5.068353) (0.886101,5.110668) (0.898616,5.152977) (0.911132,5.195285) (0.923648,5.237590) (0.936164,5.279891) (0.948679,5.322191) (0.961195,5.364488) (0.973711,5.406783) (0.986226,5.449075) (0.998742,5.491366) (1.011258,5.533654) (1.023774,5.575941) (1.036289,5.618227) (1.048805,5.660511) (1.061321,5.702792) (1.073836,5.745073) (1.086352,5.787353) (1.098868,5.829631) (1.111384,5.871908) (1.123899,5.914185) (1.136415,5.956460) (1.148931,5.998734) (1.161447,6.041007) (1.173962,6.083280) (1.186478,6.125552) (1.198994,6.167824) (1.211509,6.210093) (1.224025,6.252364) (1.236541,6.294633) (1.249057,6.336902) (1.261572,6.379170) (1.274088,6.421438) (1.286604,6.463706) (1.299119,6.505973) (1.311635,6.548242) (1.324151,6.590507) (1.336667,6.632775) (1.349182,6.675040) (1.361698,6.717307) (1.374214,6.759572) (1.386730,6.801838) (1.399245,6.844104) (1.411761,6.886369) (1.424277,6.928635) (1.436792,6.970901) (1.449308,7.013166) (1.461824,7.055431) (1.474340,7.097699) (1.486855,7.139963) (1.499371,7.182228) (1.511887,7.224494) (1.524403,7.266760) (1.536918,7.309027) (1.549434,7.351293) (1.561950,7.393558) (1.574465,7.435824) (1.586981,7.478090) (1.599497,7.520357) (1.612013,7.562624) (1.624528,7.604890) (1.637044,7.647158) (1.649560,7.689425) (1.662075,7.731692) (1.674591,7.773960) (1.687107,7.816229) (1.699623,7.858497) (1.712138,7.900766) (1.724654,7.943033) (1.737170,7.985302) (1.749686,8.027572) (1.762201,8.069841) (1.774717,8.112111) (1.787233,8.154381) (1.799748,8.196650) (1.812264,8.238920) (1.824780,8.281191) (1.837296,8.323462) (1.849811,8.365733) (1.862327,8.408004) (1.874843,8.450278) (1.887358,8.492549) (1.899874,8.534821) (1.912390,8.577094) (1.924906,8.619367) (1.937421,8.661640) (1.949937,8.703913) (1.962453,8.746187) (1.974969,8.788462) (1.987484,8.830736) (2.000000,8.873011)};
\draw[gold,line width=1.9bp,preaction={draw=Navy,line width=2.5bp}] (2,-1)--(0,-1)--plot coordinates {(-0.000000,-2.000000) (-0.000100,-2.001075) (-0.001000,-2.008477) (-0.003000,-2.022263) (-0.010000,-2.063177) (-0.022516,-2.126758) (-0.035031,-2.185058) (-0.047547,-2.240432) (-0.060063,-2.293861) (-0.072579,-2.345875) (-0.085094,-2.396803) (-0.097610,-2.446864) (-0.110126,-2.496217) (-0.122642,-2.544977) (-0.135157,-2.593234) (-0.147673,-2.641058) (-0.160189,-2.688504) (-0.172704,-2.735619) (-0.185220,-2.782441) (-0.197736,-2.829002) (-0.210252,-2.875328) (-0.222767,-2.921442) (-0.235283,-2.967365) (-0.247799,-3.013113) (-0.260314,-3.058701) (-0.272830,-3.104143) (-0.285346,-3.149451) (-0.297862,-3.194635) (-0.310377,-3.239704) (-0.322893,-3.284666) (-0.335409,-3.329530) (-0.347925,-3.374300) (-0.360440,-3.418985) (-0.372956,-3.463589) (-0.385472,-3.508117) (-0.397987,-3.552575) (-0.410503,-3.596965) (-0.423019,-3.641293) (-0.435535,-3.685562) (-0.448050,-3.729774) (-0.460566,-3.773933) (-0.473082,-3.818042) (-0.485597,-3.862104) (-0.498113,-3.906120) (-0.510629,-3.950094) (-0.523145,-3.994025) (-0.535660,-4.037919) (-0.548176,-4.081775) (-0.560692,-4.125596) (-0.573208,-4.169383) (-0.585723,-4.213138) (-0.598239,-4.256861) (-0.610755,-4.300555) (-0.623270,-4.344221) (-0.635786,-4.387860) (-0.648302,-4.431472) (-0.660818,-4.475059) (-0.673333,-4.518622) (-0.685849,-4.562162) (-0.698365,-4.605679) (-0.710881,-4.649175) (-0.723396,-4.692650) (-0.735912,-4.736106) (-0.748428,-4.779541) (-0.760943,-4.822959) (-0.773459,-4.866358) (-0.785975,-4.909740) (-0.798491,-4.953105) (-0.811006,-4.996455) (-0.823522,-5.039788) (-0.836038,-5.083105) (-0.848553,-5.126409) (-0.861069,-5.169697) (-0.873585,-5.212972) (-0.886101,-5.256234) (-0.898616,-5.299482) (-0.911132,-5.342718) (-0.923648,-5.385942) (-0.936164,-5.429154) (-0.948679,-5.472353) (-0.961195,-5.515542) (-0.973711,-5.558720) (-0.986226,-5.601886) (-0.998742,-5.645042) (-1.011258,-5.688188) (-1.023774,-5.731325) (-1.036289,-5.774452) (-1.048805,-5.817570) (-1.061321,-5.860677) (-1.073836,-5.903776) (-1.086352,-5.946867) (-1.098868,-5.989949) (-1.111384,-6.033022) (-1.123899,-6.076087) (-1.136415,-6.119145) (-1.148931,-6.162194) (-1.161447,-6.205236) (-1.173962,-6.248271) (-1.186478,-6.291299) (-1.198994,-6.334319) (-1.211509,-6.377332) (-1.224025,-6.420339) (-1.236541,-6.463339) (-1.249057,-6.506333) (-1.261572,-6.549319) (-1.274088,-6.592300) (-1.286604,-6.635275) (-1.299119,-6.678244) (-1.311635,-6.721206) (-1.324151,-6.764163) (-1.336667,-6.807114) (-1.349182,-6.850059) (-1.361698,-6.893001) (-1.374214,-6.935934) (-1.386730,-6.978865) (-1.399245,-7.021788) (-1.411761,-7.064709) (-1.424277,-7.107622) (-1.436792,-7.150531) (-1.449308,-7.193436) (-1.461824,-7.236336) (-1.474340,-7.279232) (-1.486855,-7.322122) (-1.499371,-7.365008) (-1.511887,-7.407890) (-1.524403,-7.450768) (-1.536918,-7.493640) (-1.549434,-7.536509) (-1.561950,-7.579374) (-1.574465,-7.622235) (-1.586981,-7.665093) (-1.599497,-7.707944) (-1.612013,-7.750793) (-1.624528,-7.793637) (-1.637044,-7.836479) (-1.649560,-7.879316) (-1.662075,-7.922151) (-1.674591,-7.964981) (-1.687107,-8.007808) (-1.699623,-8.050631) (-1.712138,-8.093450) (-1.724654,-8.136267) (-1.737170,-8.179080) (-1.749686,-8.221890) (-1.762201,-8.264697) (-1.774717,-8.307500) (-1.787233,-8.350299) (-1.799748,-8.393096) (-1.812264,-8.435889) (-1.824780,-8.478680) (-1.837296,-8.521470) (-1.849811,-8.564253) (-1.862327,-8.607035) (-1.874843,-8.649814) (-1.887358,-8.692592) (-1.899874,-8.735363) (-1.912390,-8.778133) (-1.924906,-8.820902) (-1.937421,-8.863666) (-1.949937,-8.906429) (-1.962453,-8.949190) (-1.974969,-8.991946) (-1.987484,-9.034700) (-2.000000,-9.077452)};
\draw[gold,line width=1.5bp,dashed] (0,1)--(2,1);
\draw[white,dashed,line width=.9bp] (-2,-2)--(0,0) (1,1)--(2,2);
\draw[sky,densely dotted,line width=1.25bp] plot coordinates {(0.000000,2.000000) (0.000100,2.000747) (0.000152,2.001102) (0.000231,2.001626) (0.000351,2.002395) (0.000534,2.003525) (0.000811,2.005180) (0.001233,2.007602) (0.001874,2.011139) (0.002848,2.016297) (0.004329,2.023803) (0.006579,2.034706) (0.010000,2.050514) (0.015000,2.072545) (0.020000,2.093707) (0.025000,2.114239) (0.030000,2.134283) (0.035000,2.153930) (0.040000,2.173247) (0.045000,2.192281) (0.050000,2.211070) (0.055000,2.229644) (0.060000,2.248026) (0.065000,2.266236) (0.070000,2.284291) (0.075000,2.302204) (0.080000,2.319988) (0.085000,2.337652) (0.090000,2.355207) (0.095000,2.372660) (0.100000,2.390018) (0.105000,2.407288) (0.110000,2.424475) (0.115000,2.441584) (0.120000,2.458620) (0.125000,2.475587) (0.130000,2.492489) (0.135000,2.509329) (0.140000,2.526111) (0.145000,2.542838) (0.150000,2.559512) (0.155000,2.576135) (0.160000,2.592711) (0.165000,2.609240) (0.170000,2.625726) (0.175000,2.642171) (0.180000,2.658575) (0.185000,2.674941) (0.190000,2.691269) (0.195000,2.707563) (0.200000,2.723822) (0.205000,2.740048) (0.210000,2.756243) (0.215000,2.772408) (0.220000,2.788543) (0.225000,2.804649) (0.230000,2.820729) (0.235000,2.836782) (0.240000,2.852809) (0.245000,2.868812) (0.250000,2.884790) (0.255000,2.900746) (0.260000,2.916679) (0.265000,2.932590) (0.270000,2.948480) (0.275000,2.964349) (0.280000,2.980199) (0.285000,2.996029) (0.290000,3.011841) (0.295000,3.027634) (0.300000,3.043409) (0.305000,3.059167) (0.310000,3.074909) (0.315000,3.090634) (0.320000,3.106343) (0.325000,3.122036) (0.330000,3.137715) (0.335000,3.153378) (0.340000,3.169028) (0.345000,3.184663) (0.350000,3.200284) (0.355000,3.215893) (0.360000,3.231488) (0.365000,3.247070) (0.370000,3.262640) (0.375000,3.278198) (0.380000,3.293744) (0.385000,3.309279) (0.390000,3.324802) (0.395000,3.340314) (0.400000,3.355815) (0.405000,3.371305) (0.410000,3.386785) (0.415000,3.402255) (0.420000,3.417715) (0.425000,3.433166) (0.430000,3.448606) (0.435000,3.464038) (0.440000,3.479460) (0.445000,3.494873) (0.450000,3.510278) (0.455000,3.525674) (0.460000,3.541061) (0.465000,3.556440) (0.470000,3.571811) (0.475000,3.587174) (0.480000,3.602529) (0.485000,3.617877) (0.490000,3.633217) (0.495000,3.648550) (0.500000,3.663875) (0.505000,3.679193) (0.510000,3.694505) (0.515000,3.709809) (0.520000,3.725107) (0.525000,3.740398) (0.530000,3.755682) (0.535000,3.770960) (0.540000,3.786232) (0.545000,3.801498) (0.550000,3.816758) (0.555000,3.832011) (0.560000,3.847259) (0.565000,3.862501) (0.570000,3.877737) (0.575000,3.892968) (0.580000,3.908193) (0.585000,3.923413) (0.590000,3.938628) (0.595000,3.953837) (0.600000,3.969041) (0.605000,3.984240) (0.610000,3.999435) (0.615000,4.014624) (0.620000,4.029808) (0.625000,4.044988) (0.630000,4.060163) (0.635000,4.075333) (0.640000,4.090499) (0.645000,4.105660) (0.650000,4.120817) (0.655000,4.135970) (0.660000,4.151118) (0.665000,4.166262) (0.670000,4.181402) (0.675000,4.196538) (0.680000,4.211669) (0.685000,4.226797) (0.690000,4.241921) (0.695000,4.257041) (0.700000,4.272157) (0.705000,4.287270) (0.710000,4.302379) (0.715000,4.317484) (0.720000,4.332585) (0.725000,4.347683) (0.730000,4.362778) (0.735000,4.377868) (0.740000,4.392956) (0.745000,4.408040) (0.750000,4.423121) (0.755000,4.438199) (0.760000,4.453273) (0.765000,4.468344) (0.770000,4.483412) (0.775000,4.498477) (0.780000,4.513539) (0.785000,4.528598) (0.790000,4.543654) (0.795000,4.558707) (0.800000,4.573757) (0.805000,4.588804) (0.810000,4.603848) (0.815000,4.618890) (0.820000,4.633928) (0.825000,4.648964) (0.830000,4.663997) (0.835000,4.679028) (0.840000,4.694056) (0.845000,4.709081) (0.850000,4.724104) (0.855000,4.739124) (0.860000,4.754142) (0.865000,4.769157) (0.870000,4.784170) (0.875000,4.799180) (0.880000,4.814188) (0.885000,4.829194) (0.890000,4.844197) (0.895000,4.859198) (0.900000,4.874197) (0.905000,4.889193) (0.910000,4.904187) (0.915000,4.919179) (0.920000,4.934169) (0.925000,4.949157) (0.930000,4.964142) (0.935000,4.979126) (0.940000,4.994107) (0.945000,5.009086) (0.950000,5.024063) (0.955000,5.039038) (0.960000,5.054012) (0.965000,5.068983) (0.970000,5.083952) (0.975000,5.098919) (0.980000,5.113885) (0.985000,5.128848) (0.990000,5.143810) (0.995000,5.158770) (1.000000,5.173728) (1.005000,5.188684) (1.010000,5.203638) (1.015000,5.218591) (1.020000,5.233542) (1.025000,5.248491) (1.030000,5.263438) (1.035000,5.278384) (1.040000,5.293328) (1.045000,5.308270) (1.050000,5.323211) (1.055000,5.338150) (1.060000,5.353088) (1.065000,5.368023) (1.070000,5.382958) (1.075000,5.397890) (1.080000,5.412822) (1.085000,5.427751) (1.090000,5.442679) (1.095000,5.457606) (1.100000,5.472531) (1.105000,5.487455) (1.110000,5.502377) (1.115000,5.517298) (1.120000,5.532217) (1.125000,5.547135) (1.130000,5.562051) (1.135000,5.576966) (1.140000,5.591880) (1.145000,5.606792) (1.150000,5.621703) (1.155000,5.636613) (1.160000,5.651521) (1.165000,5.666428) (1.170000,5.681334) (1.175000,5.696239) (1.180000,5.711142) (1.185000,5.726044) (1.190000,5.740944) (1.195000,5.755844) (1.200000,5.770742) (1.205000,5.785639) (1.210000,5.800534) (1.215000,5.815429) (1.220000,5.830322) (1.225000,5.845215) (1.230000,5.860106) (1.235000,5.874995) (1.240000,5.889884) (1.245000,5.904772) (1.250000,5.919658) (1.255000,5.934543) (1.260000,5.949428) (1.265000,5.964311) (1.270000,5.979193) (1.275000,5.994074) (1.280000,6.008954) (1.285000,6.023833) (1.290000,6.038710) (1.295000,6.053587) (1.300000,6.068463) (1.305000,6.083338) (1.310000,6.098211) (1.315000,6.113084) (1.320000,6.127956) (1.325000,6.142826) (1.330000,6.157696) (1.335000,6.172565) (1.340000,6.187433) (1.345000,6.202300) (1.350000,6.217165) (1.355000,6.232030) (1.360000,6.246894) (1.365000,6.261758) (1.370000,6.276620) (1.375000,6.291481) (1.380000,6.306341) (1.385000,6.321201) (1.390000,6.336060) (1.395000,6.350917) (1.400000,6.365774) (1.405000,6.380630) (1.410000,6.395485) (1.415000,6.410340) (1.420000,6.425193) (1.425000,6.440046) (1.430000,6.454898) (1.435000,6.469748) (1.440000,6.484599) (1.445000,6.499448) (1.450000,6.514297) (1.455000,6.529144) (1.460000,6.543991) (1.465000,6.558837) (1.470000,6.573683) (1.475000,6.588527) (1.480000,6.603371) (1.485000,6.618214) (1.490000,6.633057) (1.495000,6.647898) (1.500000,6.662739) (1.505000,6.677579) (1.510000,6.692419) (1.515000,6.707257) (1.520000,6.722095) (1.525000,6.736932) (1.530000,6.751769) (1.535000,6.766605) (1.540000,6.781440) (1.545000,6.796274) (1.550000,6.811108) (1.555000,6.825941) (1.560000,6.840773) (1.565000,6.855605) (1.570000,6.870436) (1.575000,6.885266) (1.580000,6.900096) (1.585000,6.914925) (1.590000,6.929753) (1.595000,6.944581) (1.600000,6.959408) (1.605000,6.974235) (1.610000,6.989060) (1.615000,7.003886) (1.620000,7.018710) (1.625000,7.033534) (1.630000,7.048358) (1.635000,7.063180) (1.640000,7.078002) (1.645000,7.092824) (1.650000,7.107645) (1.655000,7.122465) (1.660000,7.137285) (1.665000,7.152104) (1.670000,7.166923) (1.675000,7.181741) (1.680000,7.196558) (1.685000,7.211375) (1.690000,7.226192) (1.695000,7.241007) (1.700000,7.255823) (1.705000,7.270637) (1.710000,7.285451) (1.715000,7.300265) (1.720000,7.315078) (1.725000,7.329890) (1.730000,7.344702) (1.735000,7.359514) (1.740000,7.374325) (1.745000,7.389135) (1.750000,7.403945) (1.755000,7.418754) (1.760000,7.433563) (1.765000,7.448372) (1.770000,7.463179) (1.775000,7.477987) (1.780000,7.492794) (1.785000,7.507600) (1.790000,7.522406) (1.795000,7.537211) (1.800000,7.552016) (1.805000,7.566820) (1.810000,7.581624) (1.815000,7.596428) (1.820000,7.611231) (1.825000,7.626033) (1.830000,7.640835) (1.835000,7.655637) (1.840000,7.670438) (1.845000,7.685239) (1.850000,7.700039) (1.855000,7.714839) (1.860000,7.729638) (1.865000,7.744437) (1.870000,7.759235) (1.875000,7.774033) (1.880000,7.788831) (1.885000,7.803628) (1.890000,7.818424) (1.895000,7.833221) (1.900000,7.848016) (1.905000,7.862812) (1.910000,7.877607) (1.915000,7.892401) (1.920000,7.907196) (1.925000,7.921989) (1.930000,7.936783) (1.935000,7.951575) (1.940000,7.966368) (1.945000,7.981160) (1.950000,7.995952) (1.955000,8.010743) (1.960000,8.025534) (1.965000,8.040325) (1.970000,8.055115) (1.975000,8.069904) (1.980000,8.084694) (1.985000,8.099483) (1.990000,8.114271) (1.995000,8.129060) (2.000000,8.143847)};
\draw[white,line width=2.8bp] (-2,0)--(2,0);
\draw[navy] (-2,0)--(2,0) (-2,-10) rectangle (2,10);
\foreach \x/\lab in {-2/{K/|A|},-1/{K/H},0/{\sqrt{K}},1/H,2/{|A|}}{
\node[above=2pt,text=sea] at (\x,10) {$\lab$};
\node[below=1pt] at (\x,-10) {$\x$};}
\foreach \y in {-10,-8,-6,-4,-2,-1,0,1,2,4,6,8,10} \draw[navy] (-2,\y)--++(-.03,0) node[left,inner sep=2pt,font=\footnotesize] {$\y$};
\node[rotate=90] at (-2.32,0) {degree $\sigma$};
\node at (0,-11.8) {order $\xi$ of the H\"older mean};
\foreach \x/\y in {1/5.495616,2/8.87301,-1/-5.64938} \draw[draw=navy,fill=gold,thick] (\x,\y)++(-.046,0)--++(.046,.33)--++(.046,-.33)--++(-.046,-.33)--cycle;
\node[above left=3pt,fill=sand,inner sep=1pt] at (1,5.4956) {$s_+(1)\approx5.4956$};
\node[above left=3pt,fill=sand,inner sep=1pt] at (2,8.873) {$s_+(2)\approx8.8730$};
\node[below right=3pt,fill=sand,inner sep=1pt] at (-1,-5.6494) {$-s_-(1)\approx-5.6494$};
\foreach \x/\y in {-1.25/5.9,1.24/-5.9} \node[navy,font=\sffamily\bfseries\large] at (\x,\y) {\(\times\) No MPF};
\foreach \x/\y in {1.55/5.05,-1.43/-3.55} \node[white,font=\sffamily\bfseries\large] at (\x,\y) {MPF exists};
\node at (-1.25,.5) {$0<\sigma\le1$};
\node[white] at (1.03,-.53) {$-1\le\sigma<0$};
\node[white] at (-1.6,-.66) {$\xi=\sigma$};
\node[white] at (1.5,2.56) {$\xi=\sigma$};
\draw[sky] (.55,3.8)--(.52,2.35) node[below,inner sep=1pt] {limit for $v$};
\draw[navy] (1.22,6.23)--(.56,7.53) node[left,inner sep=2pt] {$\sigma=s_+(\xi)$};
\draw[navy] (-1.4,-7.03)--(-1.01,-8.6) node[right,inner sep=2pt] {$\sigma=-s_-(-\xi)$};
\draw[white,line width=1.6bp] (1,1)--(1,5);
\draw[white,line width=1bp] (.956,5)--(1.044,5);
\foreach \x/\y in {0/2,0/-2,1/2,1/3,1/4,2/2}
 \draw[draw=navy,fill=white] (\x,\y) circle[radius=2.15bp];
\foreach \x in {0,1} \draw[navy,fill=gold] (\x,1)++(-.027,-.20) rectangle ++(.054,.40);
\node[left=3pt,font=\small] at (0,2) {Andrews};
\node[left=3pt,font=\small] at (0,1) {Chow};
\node[right=3pt,font=\small] at (1,.48) {Huisken};
\node[white,right=1.5pt,font=\scriptsize] at (1,3.55) {Schulze \& Schn\"urer};
\node[right=3pt,font=\small] at (0,-2) {Schn\"urer};
\end{tikzpicture}\CFfigureend

\captionof{figure}{\textbf{The MPF atlas.} Crosses denote exclusion. The blue region includes the solid gold boundary but excludes the dashed line $\sigma=1$. The family omits $\sigma=0$. The pale dotted curve gives the numerical limit for $v$, white dashes mark $\xi=\sigma$ and diamonds locate three endpoints from Table~\ref{tab:cert}. For the authors and formulas see Figure~\ref{map:history} and Table~\ref{tab:history}. \CFprog{9}}\label{fig:map}
\end{center}

\lead{What the marks mean}
The solid curves trace the analytic endpoints. Their plotted coordinates are numerical samples. The diamonds mark orders with certified enclosures in Table~\ref{tab:cert}. The pale curve lies inside the contracting region wherever another MPF improves on \(v\).

The gold squares mark round convergence at degree one, outside the MPF region. At \(H^2\) a dot sits on a bar. Schn\"urer's test at the dot is specific to \(H^2\). The bar reaches \(H^5\), and a modification goes farther (point~8 in Figure~\ref{map:history}).

\vfill\trail{\jump{thm:A}{Classification}\qquad \jump{map:history}{Historical map}}

\clearpage
\CFwhere{1.1\enspace / \enspace Certified exponents}
\normaltext
\subsection{Reading the atlas along a vertical line}
\begin{CFmain}{\hyperref[cf:proof:2]{Certified bounds for the critical exponents}}\label{thm:B}\label{cf:item:2}
\CFhyp{For principal curvatures $a,b>0$ and $m\in\{1/2,1,2,5,10\}$, let $s_+(m)$ and $s_-(m)$ be the largest magnitudes $s$ admitting a global maximum-principle function for $(a^m+b^m)^{s/m}$ and $-(a^{-m}+b^{-m})^{s/m}$, respectively. Put $H=a+b$, $K=ab$, $\abs A=\sqrt{a^2+b^2}$ and $f_m=(a^m+b^m)^{1/m}$.}
\CFcon For each $m$ in Table~\ref{tab:cert}, the critical magnitudes $s_+(m)$ and $s_-(m)$ lie strictly between the indicated bounds. The two boundary points are $(m,s_+(m))$ and $(-m,-s_-(m))$.
\par\begingroup\centering\fontsize{10.1}{12.3}\selectfont\setlength{\tabcolsep}{3pt}\captionsetup{hypcap=false}\captionof{table}{Each pair $(L,U)$ gives the strict inequalities $L<s_\pm(m)<U$.}\label{tab:cert}
\par\vspace{4pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}\toprule
$m$&Dual speeds&$s_+(m)$ lies between&$s_-(m)$ lies between\\\midrule
$\frac12$&$(\sqrt a+\sqrt b)^{2s}$ and dual&$3.8022944$, $3.8022945$&$3.9127517$, $3.9127518$\\
$1$&$H^s$ and $-(H/K)^s$&$5.4956156$, $5.4956157$&$5.6493792$, $5.6493793$\\
$2$&$\abs A^s$ and $-(\abs A/K)^s$&$8.8730103$, $8.8730104$&$9.077452$, $9.077453$\\
$5$&$f_5^s$ and dual&$19.0128429$, $19.0128430$&$19.2855431$, $19.2855432$\\
$10$&$f_{10}^s$ and dual&$35.9234444$, $35.9234445$&$36.2394629$, $36.2394631$\\\bottomrule
\end{tabular*}\par\endgroup
\end{CFmain}
For comparison, the rounded values of $\Aa(m)$ in the same row order are $4.2937$, $6.4641$, $10.7897$, $23.7517$, $45.3491$. Since $f_m f_{-m}=K$, the dual of $f_m^s$ is $-(f_m/K)^s$. See \CFuse{sec:cert}{the certificates} and \CFprog{1}.

\begin{center}\captionsetup{hypcap=false}
\CFfigurealt{Three bars end near 5.174, 5.496 and 5.649. Only the last reaches 5.6.}%
\begin{tikzpicture}[x=.97bp,y=1bp,font=\small]
\fill[sand] (105,14) rectangle (410,106);
\fill[sky!60] (256.16,14) rectangle (303.06,106);
\foreach \x/\lab in {105/5,166/5.2,227/5.4,288/5.6,349/5.8,410/6}{
\draw[navy!24,line width=.4bp] (\x,14)--(\x,106);
\node at (\x,4) {$\lab$};}
\draw[navy,densely dashed] (227,14)--(227,106);
\draw[navy,densely dotted,line width=.9bp] (288,14)--(288,106);
\foreach \y/\x/\labeltxt/\val in {90/158.07/{$v$ for $H^s$}/{\approx5.174},60/256.16/{MPF for $H^s$}/{5.4956156\ldots},30/303.06/{MPF for $-(H/K)^s$}/{5.6493792\ldots}}{
\node[anchor=west,inner sep=0pt] at (0,\y) {\labeltxt};
\ifnum\y=90\draw[Blue,line width=3bp,densely dotted] (105,\y)--(\x,\y);\else\draw[sea,line width=5.2bp] (105,\y)--(\x,\y);\fi
\ifnum\y=90\node[anchor=west,inner sep=1bp,fill=sand] at (\x+8,\y) {$\val$};
\else\node[anchor=west,inner sep=1bp,fill=sand] at (311,\y) {$\val$};\fi
\ifnum\y=90\draw[navy,fill=sky] (\x-2.8,\y-3) rectangle (\x+2.8,\y+3);
\else\draw[navy,fill=gold,thick] (\x,\y) circle[radius=3.6bp];\fi}
\node[anchor=west] at (416,4) {$s$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Three tests between five and six.} The square estimates the limit for $v$. The dots mark $s_+(1)$ and $s_-(1)$, both attained (Table~\ref{tab:cert}). Only the expansion admits an MPF for \(s_+(1)<s\le s_-(1)\), including the right edge of the strip. \CFprog{8}}\label{fig:opening}
\end{center}
Follow $\xi=1$ upwards in Figure~\ref{fig:map}. At $\sigma=5.4$ every candidate with vanishing reaction term fails, yet an MPF exists (Remark~\ref{rem:conj}). The point $(1,5.6)$ lies outside the blue region. Its reflection $(-1,-5.6)$ lies inside. The gradient conditions are unchanged under reflection. Lemma~\ref{lem:first} explains the change in the reaction condition.

\lead{Checking the two signs at \(s=5.6\)}
The upper certificate gives \(s_+(1)<5.4956157<5.6\). The lower certificate on the reflected line gives \(5.6<5.6493792<s_-(1)\). The two strict comparisons settle the example without reading a height from the plot.
\vfill\trail{\jump{sec:cert}{Proof of B}\qquad \jump{rem:conj}{Exact failures of the vanishing test}}

\clearpage
\CFwhere{1.2–1.3\enspace / \enspace Definitions and geometry}
\normaltext
\subsection{What changes under condition (5)?}
Part~I \cite{Fr} imposed an extra boundary condition. We use its proof convention.
\begin{CFmain}{\hyperref[cf:proof:3]{The role of condition (5)}}\label{thm:C}\label{cf:item:3}
\CFhyp{For curvatures $a,b>0$ take $F_\xi^\sigma=\sgn(\sigma)f_\xi^\sigma$ with $s=|\sigma|>0$. Put $f_\xi=(a^\xi+b^\xi)^{1/\xi}$ for real $\xi\ne0$ and $f_0=\sqrt{ab}$. A global MPF is a symmetric $C^2$ test $w$ on $(0,\infty)^2$ of degree $\chi$ with $\chi\sigma>0$, zero on $a=b$ and positive elsewhere. For $a<b$ require $w_a<0<w_b$ and $C_w,E_w,G_w\le0$ as in \CFuse{def:mpf}{Definition~\ref*{def:mpf}}. For $\xi<0$ let $s_-(-\xi)$ be the largest expanding magnitude $s$ allowed by these four conditions.

Set $r=a/b$ and $\alpha=-w_a/w_b$. Differentiate with $b$ fixed before evaluating at $(a,b)=(r,1)$ as $r\downarrow0$. Condition (5) requires (i) or (ii) for $\sigma>0$ and (ii) or (iii) for $\sigma<0$, with $c>0$ and $d\in\R$.
\[
\begin{aligned}
 \text{(i)}\ &\alpha=c,\quad\alpha_a=0,\\
 \text{(ii)}\ &\alpha=c/r+o(r^{-1}),\quad\alpha_a=-c/r^2+o(r^{-1}),\\
 \text{(iii)}\ &\alpha=(c+dr)/r^2+o(r^{-1}),\quad\alpha_a=-(2c+dr)/r^3+o(r^{-1}).
\end{aligned}
\]}
In (iii) the denominator is $r^3$ as in the proof in Part~I, correcting the printed $r^2$ (see \CFuse{def:old}{Definition~\ref*{def:old}}).\par
\CFcon Only two ranges in Theorem~\ref{thm:A} change. For $0<\xi<1$ no contraction admits an MPF with (5). For $-1<\xi<0$ expansion admits one exactly for $0<s<s_-(-\xi)$.
\end{CFmain}

{\sml\color{Navy}\textbf{Proof}\enspace · \enspace \jump{proof:C}{Exclusions and constructions}\qquad \jump{note:printed}{Printed condition}\par}
\lead{Two ways to cross a boundary}
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Speed & Conditions (1)--(4) & With condition (5)\\\midrule
\(f_{1/2}^s\) & \(1<s\le s_+(1/2)\) & Empty\\
\(-f_{-1/2}^s\) & \(0<s\le s_-(1/2)\) & \(0<s<s_-(1/2)\)\\\bottomrule
\end{tabular*}
\end{center}
By Table~\ref{tab:cert}, \(s=3\) lies below both thresholds. Condition (5) removes this example in contraction and keeps it in expansion. Figure~\ref{fig:cond} shows the change at both endpoints.
\subsection{What follows for the evolving surface?}
\noindent Throughout the contracting MPF region, smooth closed connected strictly convex surfaces shrink to round points without initial pinching (Corollary~\ref{cor:flow}). Known expansion results extend beyond the MPF region. The converse fails at $\sigma=1$, where every order gives round convergence \cite[Theorem~1]{ASurf} but none admits an MPF.

\para{Beyond the boundary.} For $H^6$ there is no global MPF. Corollary~\ref{cor:attain} gives a largest open cone, with ratio strictly between $9.807294354$ and $9.807294355$ (Appendix~\ref{app:reach}). Proposition~\ref{prop:cone} tests ratios above $7/5$. Cone preservation does not follow.\par
\smallskip
\noindent\textbf{Proof guide.} Sections~\ref{sec:extremal}--\ref{sec:proofA} prove the classification and $5<s_+(1)<6$ analytically. Section~\ref{sec:cert} certifies the decimals.

\clearpage
\CFwhere{1\enspace / \enspace Earlier results by formula}
\compacttext
\begingroup

\noindent{\Large\bfseries A key to the historical atlas}\par\smallskip
\noindent Follow the dashed diagonal in Figure~\ref{map:history}. At $(4,4)$ the speed is $a^4+b^4$. Schn\"urer's formula in entry~2 gives one MPF. A second comes from the trace powers in entry~4. The resulting functions have degrees $3$ and $6$, respectively.
\begin{center}
\captionsetup{hypcap=false}\captionof{table}{\textbf{The functions behind Figure~\ref{map:history}.} Each entry in the last column is multiplied by $D=(a-b)^2$ to give $w$, up to a positive constant. The speed carries the sign and $s=|\sigma|$. For entries 1--8 we give selected ranges for the displayed functions.}\label{tab:history}
\fontsize{9.8}{11.5}\selectfont\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{}c@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{No.}& \textbf{Source} & \textbf{Speed $F$} & \textbf{Factor $w/D$}\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Contraction}\\
1 & Andrews (1999) \cite{AGau} & $K$ & $1$\\
2 & Schn\"urer (2005) \cite{Sn1} & $\abs A^2$ & $H/K$\\
&& $H^2$ & $H^3/(\abs A^2 K)$\\
&& $H^3$ & $H^2(\abs A^2+K)/[(\abs A^2-K)K]$\\
&& $H^4$ & $H^6(\abs A^2+K)/K^2$\\
&& $a^3+b^3$ & $(3\abs A^2+2K)/K$\\
&& $a^j+b^j$, $j=4,5,6$ & $H(a^{j-2}+b^{j-2})/K$\\
&& $\abs A^4$ & $(H^2\abs A^2+2K^2)/(HK)$\\
3 & Schulze \& Schn\"urer & $H^s$, $1<s\le5$ & $H^{2s}/K^2$\\
  & (2006) \cite{Sz2} &&\\[-2pt]
4 & Andrews \& Chen & $K^{s/2}$, $1<s\le2$ & $K^{s-2}$\\
  & (2012) \cite{AC} & $\abs A^s$, estimated limit $8.15$ & $\abs A^{2s}/K^2$\\
  & & $a^s+b^s$, $s>1$ & $(a^s+b^s)^2/K^2$\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Expansion}\\
5 & Schn\"urer (2006) \cite{Sn2} & $-1/K$, $-H/K$ & $1/K^2$\\
&& $-1/H$, $-(H/K)^2$, $-(\abs A/K)^2$ & $1/(HK)$\\
&& $-(H/K)^3$ & $H^6/[\abs A^2(\abs A^2+K)K^3]$\\
6 & Li (2010) \cite{L,Fr} & $-K^{-s/2}$, $0<s<2$ & $1/K^{1+s/2}$\\
7 & Franzen (2015) \cite{Fr} & $-H^{-s}$, $0<s<1$ & $\abs A^2/(H K^{s+2})$\\
&& $-\abs A^{-s}$, $0<s\le1$ & $(a^3+b^3)/(\abs A K^{s+2})$\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Beyond the vanishing function}\\
8 & This paper, p.~\pageref{ex:modified} & $H^s$, $1<s\le21/4$ & $(H^{2s}/K^2)(D/H^2)^{1/25}$\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Round points without an MPF}\\
9 & Chow (1985) \cite{Ch} & $\sqrt K$ & No MPF at $\sigma=1$\\
10 & Huisken (1984) \cite{Hu} & $H$ & No MPF at $\sigma=1$\\
\bottomrule
\end{tabular*}
\end{center}
\para{Reading the ranges.} See \CFprog{6} and \CFprog{7} for cross-checks. The last two estimates in entry~4 were announced in \cite[Remark~3.3]{AC}. The number $8.15$ is approximate. The function fails there by Remark~\ref{rem:conj}. For the trace powers see Remark~\ref{rem:trace}. Entry~6 follows the attribution in \cite[Corollary~7.4]{Fr}. Entry~7 reproduces the functions in \cite[Lemmas~8.5 and~9.5]{Fr}.

\para{The small gap above five.} At $s=21/4$ and $a/b=1/2$, the right side of \eqref{V2} minus the left side for $v$ is $-3/1445$. Yet the small factor $(D/H^2)^{1/25}$ in entry~8 is enough to give an MPF at this speed. The proof on page~\pageref{ex:modified} reduces to the signs of polynomial coefficients.
\endgroup

\clearpage
\CFwhere{1.4\enspace / \enspace The four sign conditions}
\normaltext
\subsection{The flow and the sign conditions}
Let a smooth closed connected strictly convex surface in $\R^3$ move by
\begin{equation}\label{flow}\partial_\tau \mathbf X=-F\nu,\end{equation}
where $\mathbf X(\cdot,\tau)$ parametrizes the surface $M_\tau$ at time $\tau$, $\nu$ is the outer unit normal and $F=F(a,b)$ is a function of the principal curvatures $a,b>0$. Throughout, $F$ is smooth and symmetric on $\Gamma_+=(0,\infty)^2$, homogeneous of degree $\sigma\ne0$, and $F_a,F_b>0$. This is the \emph{standing assumption}. By Euler's identity $\sigma F>0$, so surfaces contract for $\sigma>0$ and expand for $\sigma<0$.

Schn\"urer formulated conditions on monotone quantities for a search algorithm, for contracting flows in \cite[Section~8.1]{Sn1} (Section~4.1 in the extended arXiv version) and for expanding flows in \cite[Section~8.1]{Sn2}. His candidates are rational functions of the principal curvatures, and the conditions are in essence (1)--(4) below. In Part~I \cite{Fr} (see also \cite{Diss}) I made them a definition and replaced rationality by a condition (5) on the behavior as $a/b\downarrow0$. 
\begin{CFdefinition}{Maximum-principle function}\label{def:mpf}\label{cf:item:4}
\CFdata{Let $a,b$ be positive principal curvatures and $\Gamma_+=(0,\infty)^2$. The smooth symmetric speed $F$ has positive partial derivatives and homogeneity degree $\sigma\ne0$, meaning $F(ta,tb)=t^\sigma F(a,b)$ for $t>0$. Subscripts denote partial derivatives. In \eqref{CEG}, $C_w$ measures reaction and $E_w,G_w$ are the gradient coefficients. The test degree is $\chi$.}
A symmetric function $w\in C^2(\Gamma_+)$, homogeneous of degree $\chi\ne0$, is a \emph{maximum-principle function} (MPF) for $F$ if
\begin{enumerate}[label=(\arabic*)]
\item $w(a,a)=0$, and $w(a,b)>0$ for $a\neq b$;
\item $\sigma\chi>0$, so $F$ and $w$ have degrees of the same sign;
\item $w_a<0$ for $a<b$, and $w_a>0$ for $a>b$;
\item $C_w\le0$, $E_w\le0$ and $G_w\le0$ for all $a\ne b$.
\end{enumerate}
\phantomsection\label{def:hessian}Off the diagonal put $\alpha=-w_a/w_b$. For $f=F$ or $w$, with $\alpha$ held fixed, set $D_\alpha^2 f=f_{aa}+2\alpha f_{ab}+\alpha^2f_{bb}$, and
\begin{equation}\label{CEG}
\begin{aligned}
C_w&=(aw_a+bw_b)(a^2F_a+b^2F_b)+(1-\sigma)F(a^2w_a+b^2w_b),\\
E_w&=w_aD_\alpha^2 F-F_aD_\alpha^2 w+2\alpha^2B_\times,\\
\alpha^2G_w&=w_bD_\alpha^2 F-F_bD_\alpha^2 w+2B_\times,
\end{aligned}\quad B_\times=\frac{w_bF_a-w_aF_b}{a-b}.
\end{equation}
\end{CFdefinition}
For a positive spatial maximum of $w$, $C_w$ is the reaction term and $E_w,G_w$ are the coefficients of two squares. We derive the formula below. Condition (5) enters only when we compare the two definitions in Section~\ref{sec:five}.

\vfill\trail{\jump{lem:log}{Logarithmic form}\qquad \jump{sec:five}{Earlier condition (5)}}

\clearpage
\CFwhere{1.5\enspace / \enspace Round convergence}
\normaltext
\subsection{The geometric consequence}
\begin{CFcorollary}{\hyperref[cf:proof:5]{Round convergence}}\label{cor:flow}\label{cf:item:5}
\CFhyp{Use the signed power of the order-$\xi$ mean of the two principal curvatures, of nonzero degree $\sigma$, with the global test in \CFuse{def:mpf}{Definition~\ref*{def:mpf}}. Let $(\xi,\sigma)$ lie in the region of Theorem~\ref{thm:A}.}
\CFcon Under the flow with speed $F_\xi^\sigma$ every smooth closed connected strictly convex surface in $\R^3$ has the following behavior.
\begin{enumerate}[label=(\alph*)]
\item If $\sigma>0$, the surface contracts to a point in finite time. After translation to that point and rescaling by the radius of the shrinking sphere with the same extinction time, it converges smoothly to the unit sphere.
\item If $\sigma<0$, the surface expands to infinity and becomes round after rescaling.
\end{enumerate}
\end{CFcorollary}

\noindent Paper~1 \cite[Theorem~A]{CF1} gives a general criterion. We prove (a) directly. Wherever the curvatures differ by a fixed factor, the MPF bounds the larger one. Eventually the whole surface enters the pinching range of Andrews' theorem.

\para{Two examples.} In the $H$ family, Theorem~\ref{thm:B} and part (a) give round convergence for $H^{5.4}$ even though the vanishing function fails. For the trace speed $a^\sigma+b^\sigma$ the order grows with the degree. The whole ray $\xi=\sigma>1$ is covered by the explicit function in Remark~\ref{rem:trace}.
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:5}
\CFproofhead{cf:item:5}{Corollary~\ref*{cf:item:5}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:atlas:366}
\CFstep{1}{Point extinction}
\begingroup
In (a) we have $\xi\ge0$ and $\sigma>1$. For $F=f_\xi^\sigma$ we check \cite[(1.3)--(1.6), Theorem~1.1]{GHL}. In the principal radii $\lambda_i$ put $g=f_{-\xi}$, $p_i=\lambda_i^{-\xi}/\sum_j\lambda_j^{-\xi}$ and $v_i=u_i/\lambda_i$. Differentiating $\log g$ twice along $\lambda+tu$ gives
\[
 \frac{D^2g[u,u]}g
 =-(1+\xi)\left(\sum_i p_i v_i^2-\left(\sum_i p_i v_i\right)^2\right)
 =-(1+\xi)p_1p_2(v_1-v_2)^2.
\]
At $\xi=0$ the same formula follows from $g=\sqrt{\lambda_1\lambda_2}$. Thus $g$ is concave and extends by zero to the boundary. Since $z\mapsto-z^{-\sigma}$ is increasing and concave, $-F(1/\lambda_1,1/\lambda_2)=-g^{-\sigma}$ is concave and its reciprocal vanishes at the boundary. The speed is symmetric, positive and strictly increasing in each curvature. Guan, Huang and Liu therefore give smooth strict convexity up to contraction to a point at a finite time $\tau_{\mathrm e}$.

\vfill\trail{\jump{cor:flow}{Geometric statement}\qquad \jump{pinch}{Next step}}
\clearpage
\CFwhere{1.5\enspace / \enspace Maximum principle and a uniform ratio}
\normaltext
\phantomsection\label{pinch}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:atlas:388}
\CFstep{2}{Control the maximum}
Let $w$ be supplied by Theorem~\ref{thm:A}. At any positive spatial maximum we have $a<b$. Choose a principal orthonormal frame and put $S_i=\nabla_i(h_{kl})$, where $(h_{kl})$ is the second fundamental form, of norm $\abs A$. Write $\dot F^{ij}=\partial F/\partial h_{ij}$. The curvature evolution equation \cite[Eq.~(6)]{ASurf} and homogeneity give, with subscripts $1,2$ on the functions denoting differentiation in $a,b$,
\[
 (\partial_\tau-\dot F^{ij}\nabla_i\nabla_j)w
 = C_w+\sum_{i=1}^2\bigl(w_iD^2F[S_i,S_i]-F_iD^2w[S_i,S_i]\bigr).
\]
Here the second differentials are taken on symmetric matrices. For either function $\phi$ they are
\[
 D^2\phi[S,S]=\phi_{aa}S_{11}^2+2\phi_{ab}S_{11}S_{22}
 +\phi_{bb}S_{22}^2+2\frac{\phi_a-\phi_b}{a-b}S_{12}^2 .
\]
Since $\nabla_i h_{22}=\alpha\nabla_i h_{11}$ at the maximum, the Codazzi identities $\nabla_1h_{12}=\nabla_2h_{11}$ and $\nabla_2h_{12}=\nabla_1h_{22}$ reduce the right side to
\[
 C_w+E_w(\nabla_1h_{11})^2+G_w(\nabla_2h_{22})^2\le0 .
\]
A first contact with $W_0+\epsilon_0(1+\tau)$, where $W_0=\max_{M_0}w$ and $\epsilon_0>0$, would occur at a positive spatial maximum and contradict this inequality. In particular the calculation never divides by $a-b$ at an umbilic. Letting $\epsilon_0\downarrow0$ gives $w\le W_0$ up to extinction.

\lead{Keeping the curvature ratio bounded}
We will use a lower speed estimate on a fixed cone. To see why the solution stays in such a cone, first apply the speed evolution equation
\[
  (\partial_\tau-\dot F^{ij}\nabla_i\nabla_j)F
  =F(a^2 F_a+b^2 F_b)>0 .
\]
Thus \(F\ge F_0:=\min_{M_0} F>0\). The quotient \(\Psi=w^{\sigma/\chi}/F\) has degree zero, so it only depends on \(x=\log(b/a)\). In the notation \(q=bF_b/(\sigma F)\), \(\eta=-bw_b/(\chi w)\) of Lemma~\ref{lem:log}, we have \(\eta<-1\) and \((\log \Psi)'=-\sigma(\eta+q)\). Consequently
\[
 \left(\log\frac{\Psi}{e^x-1}\right)'
 =\underbrace{(1-\sigma)\eta-\sigma q-\frac{a}{b-a}}_{\ge0\ \text{by }C_w\le0}
  -(1+\eta)>0 .
\]
For \(b/a\ge2\) we obtain \(\Psi(\log 2)(b/a-1)\le \Psi(x)\le W_0^{\sigma/\chi}/F_0\). Since \(\Psi(\log 2)>0\), there is a uniform finite bound \(b/a\le\Pi\), including points with \(b/a<2\).

\clearpage
\CFwhere{1.5\enspace / \enspace From pinching to the sphere}
\normaltext
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:atlas:421}
\CFstep{3}{Improve the ratio}
Fix $\epsilon>0$. Wherever $b\ge(1+\epsilon)a$, homogeneity of degree $\chi>0$ and condition (3) yield
\[
 W_0\ge b^\chi w(a/b,1)\ge b^\chi w((1+\epsilon)^{-1},1).
\]
Thus $b\le C_\epsilon=(W_0/w((1+\epsilon)^{-1},1))^{1/\chi}$ there, and $b\le(1+\epsilon)a+C_\epsilon$ everywhere. Since the circumradius tends to zero, \cite[Theorem~3.1]{AM} implies that the ratio of circumradius to inradius tends to one. To check the cone hypothesis, choose
\[
 \frac{(\Pi-1)^2}{2(\Pi+1)^2}<\delta_0<\frac12.
\]
For the trace-free second fundamental form \(A^\circ\), this gives
\(\abs{A^\circ}^2/H^2=(b-a)^2/(2H^2)<\delta_0\). On \(H=1\) the closure of this cone stays in the positive quadrant. Thus the derivatives of the normalized speed \(2^\sigma F/F(1,1)\) are bounded there.

We may now apply the lower speed estimate of Andrews and McCoy \cite[Proposition~12.1]{AM}. For all sufficiently late times, uniformly on $M_\tau$,
\[
 F(1,1)b^\sigma\ge F(a,b)\ge c(\tau_{\mathrm e}-\tau)^{-\sigma/(1+\sigma)} .
\]
In particular $\min_{M_\tau}b\to\infty$. Eventually no point can have $b\le C_\epsilon$, so $\max_{M_\tau}b/a\to1$. Restart the flow when that maximum is below $1+2/(\sigma-1)$. Smooth convergence follows from \cite[Theorem~3]{ASurf}. The normalizations $F(1,1)=2^\sigma$ in \cite{AM} and $F(1,1)=1$ in \cite{ASurf} amount to constant changes of time.

In fact, writing \(c=F(1,1)\), the spherical radius satisfies \(R'=-cR^{-\sigma}\). Integration gives
\[
 R^{1+\sigma}=(1+\sigma)c(\tau_{\mathrm e}-\tau).
\]
Replacing \(F\) by \(F/c\) multiplies the remaining time by \(c\), so the rescaling in the restarted problem agrees with part~(a).

\textbf{Expansion.} Here $\sigma=-s$. After translating an interior point to the origin, the convex surface is a radial graph. For $0<s\le1$ and every $\xi$, Li, Wang and Wei \cite[Assumption~1.1 and Theorem~1.2]{LW1} give existence for all time and exponential convergence of the rescaled surfaces in $C^\infty$. For $s>1$ the map requires $\xi\le0$. In that case $f_\xi$ is concave by the same Hessian formula and vanishes on the boundary of the cone. Gerhardt \cite[Theorem~1.2]{Ge} gives expansion to infinity in finite time and roundness after rescaling. In both applications we may normalize $f_\xi(1,1)=2$ by rescaling time.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{cor:flow}{Corollary 1.2}\qquad \jump{sec:prev}{Related work}}

\clearpage
\CFwhere{1.6\enspace / \enspace Local tests and the reach}
\normaltext
\subsection{How far does the test reach?}\label{sec:reachintro}
The point $(1,6)$ lies outside the blue region. How much of the test survives there? For $H^6$ the second map suggests a ratio near $9.8$ (Figure~\ref{fig:relief}). Appendix~\ref{app:reach} proves that one test covers all ratios below $9.807294354$.
\begin{CFdefinition}{Cone and reach}\label{def:cone}\label{cf:item:6}
\CFdata{For principal curvatures $(a,b)\in\Gamma_+=(0,\infty)^2$, take the speed $\sgn(\sigma)(a^\xi+b^\xi)^{\sigma/\xi}$ of order $\xi\ne0$ and degree $\sigma\ne0$, or $\sgn(\sigma)(ab)^{\sigma/2}$ at $\xi=0$. An MPF is a symmetric homogeneous curvature test with the required derivative, reaction and gradient signs.}
For $R>1$ let $\Gamma_R$ be the cone of all $(a,b)\in\Gamma_+$ with $\max\{a,b\}<R\min\{a,b\}$. The \emph{reach} $\Rr(\xi,\sigma)\in[1,\infty]$ is the supremum of all $R>1$ for which there is an MPF on $\Gamma_R$, that is, a function $w\in C^2(\Gamma_R)$ with the properties of Definition~\ref{def:mpf} on $\Gamma_R$. If there is no such $R$, the reach is~$1$.
\end{CFdefinition}
\begin{CFproposition}{\hyperref[cf:proof:7]{The reach of the test}}\label{prop:reach}\label{cf:item:7}
\CFhyp{Let $\Rr$ denote the supremal admissible curvature ratio for local tests, $s=\lvert \sigma\rvert$ the degree magnitude and $\xi$ the order in \eqref{hoelder}.}
\CFcon \begin{enumerate}[label=(\alph*)]
\item For $s>1$ put $x_s=\log((s+1)/(s-1))$. Then $\Rr(\xi,\sigma)\ge e^{x_s}=(s+1)/(s-1)$. The same bound holds for every speed satisfying the standing assumption.
\item For $0<s\le1$ the reach is $\Rr(\xi,s)=1$ in contraction and $\Rr(\xi,-s)=\infty$ in expansion.
\item $\Rr(\xi,\sigma)=\infty$ if and only if $F_\xi^\sigma$ admits an MPF on all of $\Gamma_+$.
\end{enumerate}
\end{CFproposition}
For $x=\log(b/a)$ write $Q(x)=\coth(x/2)$. Then $Q(x_s)=s$. For $\sigma=s>1$, $e^{x_s}=1+2/(s-1)$ is Andrews' pinching constant \cite[Theorem~3]{ASurf}. For each fixed speed with $s>1$ the reach is strictly larger, as shown in Corollary~\ref{cor:attain}. Section~\ref{sec:reach} distinguishes existence on a cone from preservation of that cone by the flow. See also \cite{Sz2,AM}.

\scopebox{The sixth power}{For \(H^6\) a global test is impossible. The largest open cone admits a test and its limiting ratio satisfies \(9.807294354<\Rr(1,6)<9.807294355\) (Appendix~\ref{app:reach}). This does not imply preservation of the cone by the flow.}

\vfill\trail{\jump{sec:reach}{Proof of the reach bound}\qquad \jump{rem:pinching}{Preservation}}

\clearpage
\CFwhere{1.6\enspace / \enspace Contours of finite reach}
\normaltext
\begin{center}\captionsetup{hypcap=false}\CFfigurealt{Contours of finite reach surround the dark region of global MPFs.}%
\includegraphics[width=.93\linewidth]{fig_relief.pdf}\CFfigureend
\captionof{figure}{\textbf{The reach of the MPF test.} Blue marks infinite reach. Each contour joins flows with the same estimated reach. The other colors give numerical estimates from Proposition~\ref{prop:cone}, with contours including $2,3,5,10,30$. The white circles mark $H^6$ and $H^{10}$, with limiting ratios estimated at $9.8$ and $2.2$, respectively. Only the first is certified separately (Appendix~\ref{app:reach}). Cone preservation does not follow. \CFprog{10} \CFprog{11} \CFprog{14}}\label{fig:relief}\end{center}

\vfill\trail{\jump{prop:cone}{Test for a given cone}\qquad \jump{fig:world}{Global view}}

\clearpage
\CFwhere{1.7\enspace / \enspace The three comparisons}
\normaltext
\subsection{How the comparison argument determines the map}\label{sec:ideas}
The profile criterion on page~\pageref{prop:crit} answers an existence question at a single point of the atlas. To draw a curve we must also control what happens as that point moves. For $s=|\sigma|>1$ put $\vs=\sgn(\sigma)$, $m=\vs\,\xi$ and $x=\log(b/a)$. We focus on $m>0$. The other orders follow from a barrier and explicit tests.

\lead{Moving along a vertical line}
Keep $m$ and the direction of motion fixed. If $P$ works at $s$, then
\[
             \widetilde P=\frac{s-1}{\tilde s-1}\,P
             \qquad(1<\tilde s<s)
\]
works at $\tilde s$. The factor keeps the contracting reaction constraint exactly balanced and makes both gradient inequalities strict (Lemma~\ref{lem:shift}). This rules out gaps in a vertical slice. A closedness argument still has to show that the last admissible degree belongs to the slice.

\lead{Moving horizontally}
At fixed $s$ and $\vs$, increasing $m$ decreases the obstacle $h=e^{-mx}$. It also lowers the reaction bound. The two derivative bounds depend on $m$ in different ways. For the first, the sign needed for comparison follows from the blow-up barrier. For the second, the factors $P-h$ and $1/h$ both increase. Proposition~\ref{prop:openclosed}(b) makes the improvement strict.

\lead{Reflecting through the origin}
The points $(1,s)$ and $(-1,-s)$ have the same $m$. Their gradient equations coincide, so they have exactly the same largest profile whenever it exists. Only the reaction bound changes. At contact for $H^s$ the reflected speed $-(H/K)^s$ still has room to increase its degree magnitude.

\begin{definitionbox}{Where strictness matters}
A strict inequality at each finite $x$ need not persist under a small parameter change on the whole half-line. Near the left pole a cubic estimate controls the envelope. At the other end Lemma~\ref{lem:inf} excludes late contacts uniformly. Only the intervening compact interval is left for ordinary continuous dependence. These three estimates turn the last two comparisons into strict inequalities between thresholds.
\end{definitionbox}

\vfill\trail{\jump{lem:largest}{Largest profile}\qquad \jump{cor:contact}{Contact}}

\clearpage
\CFwhere{1.7\enspace / \enspace Contact and the obstacle}
\normaltext
\begin{center}\captionsetup{hypcap=false}\CFfigurealt{Touching bounds at the critical degree and the failure of the sixth power at the lower obstacle.}%
\includegraphics[width=\linewidth]{fig_profile.pdf}\CFfigureend
\captionof{figure}{\textbf{The critical exponent for $H^\sigma$.} (a) After division by the reaction bound the admissible region narrows to a point at $b/a\approx1.541$. (b) Backward solutions for $H^5$, the critical speed and $H^6$. The $H^6$ branch stops at $P=h$ near $b/a=2.91$ (open circle). Continuing it below $h$ would violate condition (3). These plots illustrate the argument. Section~\ref{sec:extremal} gives an analytic obstruction for $H^6$. \CFprog{12}}\label{fig:profile}\end{center}

\lead{How to read the two panels}
In the left panel the reaction bound has been divided out. A height of one means equality. The largest profile and the reaction bound have only one possible height at a point of contact. The horizontal axis records \(b/a\), so the logarithmic coordinate of the illustrated contact is about \(\log(1.541)\approx0.432\).

In the right panel the obstruction is different. The gradient equation itself can cease to give an admissible branch. For the sixth power it reaches the forbidden value \(h\) when followed towards smaller ratios. The proof on p.~\pageref{six} uses a comparison function with rational endpoint values.

\scopebox{Two equalities}{The reaction condition is weak, \(P\ge\varrho_\delta\). Equality is permitted. The sign of \(w_a\) is strict off the diagonal and requires \(P>h\). A point on \(h\) cannot be retained.}
\vfill\trail{\jump{sec:extremal}{Analytic obstruction}\qquad \jump{sec:cert}{Numerical certification}}

\clearpage
\CFwhere{1.7\enspace / \enspace Dependencies in the proof}
\normaltext
\begin{center}\captionsetup{hypcap=false}
\CFfigurealt{The normal form leads to a barrier, a maximal profile and a criterion for the two thresholds.}%
\begin{tikzpicture}[font=\footnotesize,>={Stealth[length=4pt]},b/.style={draw=navy!70,rounded corners=1pt,align=center,minimum height=8.5mm,text width=40mm},k/.style={b,fill=boxb,thick},t/.style={b,fill=navy,text=white}]
\node[b](nf){Normal form\\Lemmas \ref{lem:log}, \ref{lem:normal}};
\node[k,below=7mm of nf](ba){Barrier, lowering the exponent\\Lemmas \ref{lem:barrier}, \ref{lem:shift}};
\node[b,left=7mm of ba](ex){Explicit functions\\Proposition \ref{prop:explicit}};
\node[k,right=7mm of ba](la){Largest profile\\Lemmas \ref{lem:alive}--\ref{lem:inf}};
\node[k,below=7mm of la](cr){Criterion\\Proposition \ref{prop:crit}};
\node[b,below=7mm of ba](oc){Order, openness, closedness\\Proposition \ref{prop:openclosed}};
\node[t,below=7mm of oc](A){Theorem \textcolor{white}{\ref*{thm:A}}};
\node[t,left=7mm of A](C){Theorem \textcolor{white}{\ref*{thm:C}}};
\node[t,right=7mm of A](B){Theorem \textcolor{white}{\ref*{thm:B}} and reach};
\draw[->](nf)--(ba);\draw[->](nf)-|(ex);\draw[->](ba)--(la);\draw[->](la)--(cr);\draw[->](cr)--(oc);\draw[->](ba)--(oc);\draw[->](oc)--(A);\draw[->](ex)|-(oc);\draw[->](A)--(C);\draw[->](cr)--(B);\draw[->](A)--(B);
\end{tikzpicture}\CFfigureend
\captionof{figure}{Dependencies between the steps. The shaded boxes carry the main ideas.}\label{fig:dep}\end{center}
\para{How to read the atlas.}
\begin{itemize}
\item \emph{The two maps.} Table~\ref{tab:history} identifies the authors in Figure~\ref{map:history}. Locate $(1,6)$ in Figure~\ref{fig:map} and then in Figure~\ref{fig:relief}. The first asks whether an MPF works for every curvature ratio. The second asks how large a ratio it can cover.
\item \emph{A closer look.} Compare $\xi=1$ and $\xi=-1$ in Figure~\ref{fig:opening}. Figure~\ref{fig:profile} shows what happens to the profile when the degree reaches the boundary and then moves past it.
\item \emph{The proof.} Section~\ref{sec:normal} explains the reflection $(\xi,\sigma)\mapsto(-\xi,-\sigma)$. The proof of Theorem~\ref{thm:A} ends in Section~\ref{sec:proofA} and uses no computer.
\item \emph{Points to check closely.} For the largest profile, see Steps 3 and 5 of Lemma~\ref{lem:largest} and Lemmas~\ref{lem:cont} and~\ref{lem:inf}. For the constructions, see the attachment near the diagonal in Proposition~\ref{prop:crit}, the constant tail in Lemma~\ref{lem:constanttail} and the two ends of the interval in Proposition~\ref{prop:cone}.
\end{itemize}
\lead{Where computation enters}
The comparison arguments establish the shape of the region and the inclusion of its endpoints. Only Theorem~\ref{thm:B} needs interval arithmetic. The contour and profile plots use floating-point calculations.

\vfill\trail{\jump{proof:A}{Proof of A}\qquad \jump{sec:cert}{Proof of B}}
\clearpage
\CFwhere{1.8\enspace / \enspace What was known}
\normaltext
\subsection{Relation to Part I and to previous work}\label{sec:prev}
\para{From Gauss curvature to Part I.} For $F_0^\sigma=K^{\sigma/2}$ with $\sigma>2$, I first proved non-existence for rational MPFs \cite{FK}. Part~I \cite{Fr} replaced rationality by condition (5). In contraction this ruled out all negative orders, as well as $\xi=0$ with $\sigma>2$. For $H^\sigma$ and $\abs A^\sigma$ the corresponding non-existence results began at $5.98$ and $9.89$, respectively. It reported gaps from $5.17$ and $8.15$ up to these bounds. In expansion Part~I ruled out $\xi>0$ with $s>1$ and $\xi=0$ with $s>2$. Theorem~\ref{thm:A} removes (5). Theorem~\ref{thm:C} specifies exactly where (5) can be retained.

\para{The conjecture in Part I.} For $\sigma>1$ the function $v=F^2(a-b)^2/(ab)^2$ has $C_v\equiv0$. In \cite[Section~6]{Fr} I conjectured that for $\xi\ge0$ failure of such a vanishing function would rule out every MPF. Corollary~\ref{cor:conjecture} disproves this for every $\xi\ge1$ by an analytic comparison at the critical degree. For $0<\xi<1$ there is no contracting MPF satisfying (5), so this range gives no counterexample to the original conjecture.

\para{What roundness adds to point extinction.} For $\xi\ge0$ and $\sigma>1$ the first step of Corollary~\ref{cor:flow} applies even outside the MPF region. The same concavity computation shows that $f_\xi$ is inverse concave. Hence the only smooth closed strictly convex homothetic shrinkers are spheres \cite[Theorem~1.6]{GLW}. In the region of Theorem~\ref{thm:A} the MPF estimate supplies the missing pinching.

\para{The classical examples.} Huisken \cite{Hu} treated $H$, Chow \cite{Ch} treated $\sqrt K$, and Andrews \cite{AGau} treated $K$. For $K^{\sigma/2}$, smooth roundness holds for $\sigma>1/2$ \cite{AC,AGN,BCD}. Thus all $\sigma>2$ give examples beyond the upper boundary at $\xi=0$. Schn\"urer \cite{Sn1} proved roundness for $\abs A^2$. For $H^\sigma$ the appendix by Schulze and Schn\"urer \cite[Theorem~A.1]{Sz2} gives $1\le\sigma\le5$. Andrews and Chen \cite[Remark~3.3]{AC} announced estimates for $F\abs{a-b}/K$ up to about $5.16$ for $H^\sigma$, about $8.15$ for $\abs A^\sigma$, and for all trace powers $a^\sigma+b^\sigma$ with $\sigma>1$. These approximations need care at the endpoints (Remark~\ref{rem:conj}).

\para{Expansion beyond the map.} The examples $-K^{-1}$ and $-K^{-s/2}$ for $1<s\le2$ were studied in \cite{Sn2,L}. For $\xi\le0$ and every $s>0$, Scheuer \cite[Theorem~1.2]{Sc} even finds a spherical solution of radius $R_\tau$ whose Hausdorff distance from the evolving surface is $O(R_\tau^{-s/2})$ before rescaling. For $-H^{-s}$ with $s>1$ the situation changes. Kr\"oner and Scheuer prove roundness under a pinching assumption and exhibit loss of convexity without it \cite[Theorem~1.3 and Section~4]{KS}.

\para{The borderline Gauss power.} At \(\xi=0\) the speed for \(\sigma=1/2\) is \(K^{1/4}\). Even non-spherical ellipsoids shrink homothetically \cite{BCD}. For every negative degree the corresponding expansion becomes round \cite{Ge,LW1}.

\clearpage
\CFwhere{1.9\enspace / \enspace Sign and variable conventions}
\normaltext
\subsection{Notation and conventions}\label{sec:notation}
A point and its reflection through the origin have the same two parameters $m$ and $s$. We keep the direction of motion in the sign $\vs$.
\[
 \vs=\sgn(\sigma),\qquad m=\vs\,\xi,\qquad s=|\sigma|,\qquad (\xi,\sigma)=(\vs m,\vs s).
\]
The reflected order $m$ can be negative. For instance, $(1,-2)$ gives $m=-1$, even though $|\xi|=1$. We use $s_\vs(m)$ only for $m\ge0$, with $s_+$ for contraction and $s_-$ for expansion. For $a<b$ put $r=a/b=e^{-x}$, $x=\log(b/a)$ and $Q=\coth(x/2)$. The letters $C,c>0$ denote local constants.

\begin{center}
\captionsetup{hypcap=false}\captionof{table}{\textbf{Reflection and change of variable.} Follow one pair of speeds through the proof. Only the first two rows have \(m>0\) and use the scaled variable \(t=mx\).}
\renewcommand{\arraystretch}{1.36}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}llllll@{}}
\toprule
Speed & \((\xi,\sigma)\) & \(\delta\) & \(m\) & \(s\) & \(h=e^{-mx}\)\\\midrule
\(\abs A^3\)& \((2,3)\)& \(+1\)& \(2\)& \(3\)& \(r^2\)\\
\(-(\abs A/K)^3\)& \((-2,-3)\)& \(-1\)& \(2\)& \(3\)& \(r^2\)\\
\(-H^{-2}\)& \((1,-2)\)& \(-1\)& \(-1\)& \(2\)& \(r^{-1}\)\\
\(K\)& \((0,2)\)& \(+1\)& \(0\)& \(2\)& \(1\)\\\bottomrule
\end{tabular*}
\end{center}

\lead{Three independent variables}
The surface evolves in time \(\tau\). For each pair of ordered curvatures \(a<b\), the variable \(x\) measures the departure from equality. For \(m>0\) we sometimes replace \(x\) by \(t=mx\). This removes the order from the exponential \(h=e^{-t}\). A prime then denotes differentiation in \(t\), and both derivative bounds are divided by \(m\).

\lead{Scope of the classification}
We classify homogeneous functions of the two curvatures whose degree is nonzero. A monotone quantity of a different type may prove roundness by other means. For instance, Luo, Wei, Zhang and Zhou \cite[Theorem~1.1]{LWZZ} use a monotone entropy for flows by the \(k\)th elementary symmetric curvature with \(2\le k\le n-1\). This range starts at dimension \(n=3\).

\lead{Reading the symbols}
The letter \(A\) in \(\abs A\) refers to the second fundamental form. The symbols \(A,B\) in the profile equation denote scalar derivative bounds. The index at the end distinguishes these uses and gives the defining formulas.

\vfill\trail{\jump{sec:index}{Notation}\qquad \jump{glossary}{Glossary}}

\clearpage
\CFwhere{2\enspace / \enspace Logarithmic variables}
\normaltext
\section{The normal form}\label{sec:normal}
\noindent Homogeneity leaves one variable and one unknown function. A second substitution makes contraction and expansion look the same.

For $0<a<b$ put
\begin{equation}\label{qeta}
 x=\log\frac ba>0,\qquad q=\frac{bF_b}{\sigma F},\qquad \eta=-\frac{bw_b}{\chi w},\qquad Q=\coth\frac x2=\frac{b+a}{b-a}.
\end{equation}
By homogeneity $q$ and $\eta$ depend on $x$ only. A prime denotes $\dd/\dd x$, which is $b\,\partial_b$ at fixed $a$. We have
\begin{equation}\label{Q}
 Q>1,\qquad Q'=-\tfrac12(Q^2-1),\qquad \frac{2b}{b-a}=Q+1,\qquad \frac{2a}{b-a}=Q-1 .
\end{equation}
Euler's identity gives $aF_a=\sigma F(1-q)$ and $aw_a=\chi w(1+\eta)$, so $0<q<1$. Condition (3) says $\eta<-1$ if $\sigma>0$ and $\eta>0$ if $\sigma<0$.

\begin{CFlemma}{\hyperref[cf:proof:8]{The sign conditions in logarithmic form}}\label{lem:log}\label{cf:item:8}
\CFhyp{Let $0<a<b$ and use the smooth elliptic speed in \CFuse{def:mpf}{the MPF definition} and \eqref{qeta}. Let $w\in C^2(\Gamma_+)$ be symmetric, homogeneous of degree $\chi$ and satisfy (1)--(3).}
\CFcon Condition (4) is equivalent to
\begin{equation}\label{log4}
(1-\sigma)\eta-\sigma q\ge\tfrac12(Q-1),\qquad \sigma\Ee\le0,\qquad \sigma\Gg\ge0\qquad\text{for all }x>0,
\end{equation}
in this order for $C_w$, $E_w$, $G_w$, where
\begin{align*}
\Ee&=(1+\eta)q'+(1-q)\eta'+(1+\eta)(\eta+q)\bigl(\sigma(\eta+q)+Q(1+\eta)\bigr),\\
\Gg&=\eta q'-q\eta'+\eta(\eta+q)\bigl(\sigma(\eta+q)-Q\eta\bigr).
\end{align*}
\end{CFlemma}

\lead{What survives division}
The reaction term factors as
\[
 C_w=-\chi Fw(b-a)\bigl[(1-\sigma)\eta-\sigma q-\tfrac12(Q-1)\bigr].
\]
Here \(\chi F>0\) for both directions of motion. In the gradient terms an extra factor of \(\sigma\) remains, and the second square contributes a minus sign. Keeping these signs explains the two different tests in \eqref{log4}. Appendix~\ref{app:signs} gives the differentiation along the line on which the first derivative of \(w\) vanishes.

\vfill\trail{\jump{app:signs}{Proof of Lemma 2.1}\qquad \jump{pinch}{Use in pinching}}

\clearpage
\CFwhere{2\enspace / \enspace A common profile for both directions}
\normaltext

\lead{Reflection exchanges the gradient terms}
The map $a\mapsto1/a$, $b\mapsto1/b$ exchanges contraction and expansion. It turns $w$ and $F$ into
\begin{equation}\label{dual}
 w^*(a,b)=w(1/a,1/b),\qquad F^*(a,b)=-F(1/a,1/b),\qquad (F_\xi^\sigma)^*=F_{-\xi}^{-\sigma}.
\end{equation}
\begin{CFdefinition}{Profile and obstacle}\label{def:profile}\label{cf:item:9}
\CFdata{For positive curvatures $a<b$ put $x=\log(b/a)$. Use an elliptic speed $F$ of degree $\sigma\ne0$ and a positive test $w$ of degree $\chi$ with $\chi\sigma>0$. Subscripts denote partial derivatives. Put $q=bF_b/(\sigma F)$ and $\eta=-bw_b/(\chi w)$. The quantities $\Ee,\Gg$ are the two gradient expressions of \eqref{log4}. Reflection reciprocates both curvatures and reverses the speed sign.}
Reflection replaces $(\sigma,\chi,q,\eta)$ by $(-\sigma,-\chi,1-q,-1-\eta)$. Inserting this into Lemma~\ref{lem:log} shows that $\Ee$ and $\Gg$ change places. So we use the variables
\begin{equation}\label{uni}
 \begin{cases}\eps=-\eta,\quad \kappa=q&(\sigma>0),\\ \eps=1+\eta,\ \kappa=1-q&(\sigma<0),\end{cases}
 \qquad h=\frac{1-\kappa}\kappa,\qquad P=\frac{\eps-\kappa}\kappa .
\end{equation}
Here $\kappa\in(0,1)$ belongs to the speed, and $h=(1-\kappa)/\kappa>0$ as well. The function $P$ belongs to $w$. We call it the \emph{profile} of $w$. The signs $w_a<0<w_b$ in (3) mean $\eps>1$, equivalently $P>h$, in both cases.
\end{CFdefinition}
\begin{CFlemma}{\hyperref[cf:proof:10]{Normal form}}\label{lem:normal}\label{cf:item:10}
\CFhyp{Work on $x=\log(b/a)>0$ with $P$ the test profile and $h$ the speed obstacle of \CFuse{def:profile}{Definition~\ref*{def:profile}}. Let $s=\abs\sigma$ and $\vs=\sgn(\sigma)$.}
\CFcon A function $w$ with (1)--(3) satisfies (4) if and only if for all $x>0$
\begin{align}
P'&\ge A:=\kappa P(1+P)\bigl((s-Q)P-Q\bigr),\tag{G1}\label{G1}\\
P'&\ge B:=\frac{h'}hP-\frac\kappa hP(P-h)\bigl(sP+Q(P-h)\bigr),\tag{G2}\label{G2}\\
(s-\vs)P&\ge\vs+\frac{Q-\vs}{2\kappa}.\tag{R}\label{RR}
\end{align}
For $s>1$ the reaction inequality is $P\ge\rx_\vs$. In the $x$ variable,
\[
 \rx_\vs=\frac{Q(1+h)+\vs(1-h)}{2(s-\vs)},\qquad
 \rx_+=\frac{1+rh}{(s-1)(1-r)},\qquad \rx_-=\frac{r+h}{(s+1)(1-r)}.
\]
For $F_\xi^\sigma$ we have $h=e^{-mx}=r^m$ and $\kappa=1/(1+h)$ for every $m=\vs\,\xi\in\R$.
\end{CFlemma}

\vfill\trail{\jump{normalproof}{Proof of the normal form}\qquad \jump{sec:notation}{Sign conventions}}

\clearpage
\CFwhere{2\enspace / \enspace Reaction and reflection}
\normaltext
\phantomsection\label{normalproof}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:10}
\CFproofhead{cf:item:10}{Lemma~\ref*{cf:item:10}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normal-form:76}
\begingroup
Write \eqref{log4} in terms of $\eps$ and $\kappa$. For both signs of $\sigma$ the gradient conditions become
\begin{align*}
 \eps'&\ge\eps\Bigl[\frac{\kappa'}\kappa+\frac{(\eps-\kappa)(s(\eps-\kappa)-Q\eps)}\kappa\Bigr],\\
 \eps'&\ge(\eps-1)\Bigl[-\frac{\kappa'}{1-\kappa}-\frac{(\eps-\kappa)(s(\eps-\kappa)+Q(\eps-1))}{1-\kappa}\Bigr],
\end{align*}
and the reaction condition becomes $(s-\vs)\eps\ge\frac12(Q-\vs)+s\kappa$. Insert $\eps=\kappa(1+P)$, $\eps-1=\kappa(P-h)$ and $\kappa=1/(1+h)$. For $F_\xi^\sigma$ we have $q=b^\xi/(a^\xi+b^\xi)=(1+e^{-\xi x})^{-1}$, also for $\xi=0$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\eqref{G1} comes from $G_w$ in contraction and from $E_w$ in expansion, \eqref{G2} from the other one. The sign $\vs$ appears only in \eqref{RR}. Here are the first consequences.

\begin{CFlemma}{\hyperref[cf:proof:11]{The sign of the reaction bound}}\label{lem:first}\label{cf:item:11}
\CFhyp{Take an elliptic, smooth, homogeneous symmetric speed on the positive quadrant. Its signed degree is $\sigma$.}
\CFcon \begin{enumerate}[label=(\alph*)]
\item If $0<\sigma\le1$, no speed $F$ admits an MPF, not even on a cone $\Gamma_R$.
\item If $P>h$ satisfies \eqref{RR} for $\vs=1$, it satisfies \eqref{RR} for $\vs=-1$ with strict inequality.
\end{enumerate}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:11}
\CFproofhead{cf:item:11}{Lemma~\ref*{cf:item:11}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normal-form:93}
\begingroup
For $0<\sigma\le1$ the left side of \eqref{RR} is nonpositive and the right side is positive, proving (a). For (b), denote the left side minus the right side by $D_\vs$. At fixed $P,h,s$ we have
\[
 D_--D_+=2P+2-1/\kappa=2P+1-h>0
\]
since $P>h>0$. In particular, even $D_+=0$ implies $D_->0$.\done\endgroup

\scopebox{What reflection buys}{A contracting profile clears the expanding reaction bound strictly. The reverse implication can fail, as the two rows for order one in Figure~\ref{fig:opening} show. To increase the degree as well, we need to preserve the strict gap under a parameter change on an unbounded interval. This is the role of Proposition~\ref{prop:openclosed}(d).}

\vfill\trail{\jump{lem:normal}{Normal form}\qquad \jump{sec:barrier}{Scaled variables}}

\clearpage
\CFwhere{3\enspace / \enspace Scaling the order}
\normaltext
\section{A barrier and a comparison of exponents}\label{sec:barrier}
\noindent How large can a profile be at a given point if it is to exist for every larger curvature ratio? The answer also tells us how to decrease $s$ while keeping the sign fixed.

\para{Scaled variables.} For H\"older means with $m>0$ it is convenient to measure $x$ in units of $1/m$. Then the limit $m\to\infty$ becomes harmless. We put
\begin{equation}\label{scale}
 t=mx,\qquad \mu=\frac1m,\qquad \Lambda=\frac sm,\qquad Z(t)=Z_\mu(t)=\mu\coth\frac{\mu t}2=\frac Qm ,\qquad h=e^{-t}.
\end{equation}
For $H^\sigma$ with $\sigma>1$ we have $\mu=1$, $t=x$, $\Lambda=s=\sigma$ and $Z=Q$. We also allow $\mu=0$ with $Z_0(t)=2/t$. The function $Z_\mu(t)$ is continuous in $\mu\ge0$, increasing in $\mu$, decreasing in $t$, and
\begin{equation}\label{Z}
 Z'=-\tfrac12(Z^2-\mu^2),\qquad \mu<Z,\qquad \frac2t\le Z\le\mu+\frac2t .
\end{equation}
A prime denotes differentiation in the current variable. At $t=mx$ the values of $P,h,\rx_\vs$ stay the same, while the derivative bounds $A,B$ are divided by $m$.
 
For $\Lambda>\mu$ we thus obtain from \eqref{G1}, \eqref{G2} and \eqref{RR}, with $\kappa=1/(1+h)$,
\begin{align}
P'&\ge A=\kappa P(1+P)\bigl((\Lambda-Z)P-Z\bigr),\label{A}\\
P'&\ge B=-P-\frac{\kappa}h P(P-h)\bigl(\Lambda P+Z(P-h)\bigr),\label{B}\\
P&\ge\rx_\vs:=\frac{\vs\mu+\frac12(Z-\vs\mu)(1+h)}{\Lambda-\vs\mu}.\label{rx}
\end{align}
For $\mu=0$ the sign $\vs$ disappears from \eqref{rx}, and $\rx_+=\rx_-$. This is the reason why the two curves in Theorem~\ref{thm:A} have the same slope.

\begin{definitionbox}{Change of scale · Example at order two}
For \(F=\abs A^6\), we have \(m=2\), \(s=6\). Thus \(t=2x\), \(\mu=1/2\), \(\Lambda=3\). At \(b/a=2\), the two descriptions give
\[
 h=e^{-2x}=e^{-t}=\tfrac14,\qquad
 Q=\frac{2+1}{2-1}=3,\qquad Z=Q/2=\tfrac32 .
\]
The value of \(P\) is unchanged, and \(\dd P/\dd t=(\dd P/\dd x)/2\). The limit \(\mu=0\) below is a limit of these scaled equations.
\end{definitionbox}

\vfill\trail{\jump{lem:barrier}{Barrier}\qquad \jump{lem:shift}{Changing the exponent}}

\clearpage
\CFwhere{3\enspace / \enspace The blow-up barrier}
\normaltext
\begin{CFlemma}{\hyperref[cf:proof:12]{A barrier forcing finite-time blow-up}}\label{lem:barrier}\label{cf:item:12}
\CFhyp{Let $t>0$ be scaled logarithmic curvature ratio and $Z=Z_\mu$ as in \eqref{scale}. Let $\mu\ge0$ and $\Lambda>\mu$. Let $\kappa\in(0,1)$ be any function, $h=(1-\kappa)/\kappa$, and let $P>h$ satisfy $P'\ge\kappa P(1+P)((\Lambda-Z)P-Z)$. Where $Z<\Lambda$ put
\begin{equation}\label{N}
 N=\frac{2P(\Lambda-Z)}{Z+\mu}-1 .
\end{equation}}
\CFcon If $N(t_1)\ge0$, then $N$ stays positive after $t_1$ for as long as $P$ exists, and $P$ cannot extend to all later times. Thus on any interval extending to infinity,
\begin{equation}\label{bar}
 P<\frac{Z+\mu}{2(\Lambda-Z)}\quad\text{wherever }Z<\Lambda .
\end{equation}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:12}
\CFproofhead{cf:item:12}{Lemma~\ref*{cf:item:12}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normal-form:156}
\begingroup
Let $\eps=\kappa(1+P)$, so $1<\eps<1+P$. By \eqref{Z}, $\bigl(\frac{\Lambda-Z}{Z+\mu}\bigr)'=\frac{(Z-\mu)(\Lambda+\mu)}{2(Z+\mu)}$. By definition of $N$ we have
\[
(\Lambda-Z)P-Z=\tfrac12\bigl(N(Z+\mu)-(Z-\mu)\bigr),\qquad \frac{P(\Lambda+\mu)}{Z+\mu}=\frac{N+1}2+P .
\]
Hence
\begin{equation}\label{Np}
 N'\ge\tfrac12N(N+1)(Z+\mu)\eps+(Z-\mu)\bigl[P-\tfrac12(N+1)(\eps-1)\bigr],
\end{equation}
with equality if $P'=A$. If $N=0$, then $N'\ge(Z-\mu)\frac12P>0$. If $N\ge0$, the bracket is at least $\frac12(1-N)(\eps-1)\ge-\frac12N(N+1)(\eps-1)$, so
\[
 N'\ge\tfrac12N(N+1)\bigl[(Z+\mu)\eps-(Z-\mu)(\eps-1)\bigr]\ge\tfrac12N(N+1)(Z+\mu)\ge\frac{N^2}t .
\]
Since $Z$ decreases, $Z<\Lambda$ persists. After $t_1$ we have $N>0$ and $(-1/N)^\prime\ge1/t$. Thus $-1/N$ could not stay negative up to infinity.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{scale}{Scaling}\qquad \jump{cor:nec}{First exclusions}}

\clearpage
\CFwhere{3\enspace / \enspace Decreasing the degree}
\normaltext
\begin{CFcorollary}{\hyperref[cf:proof:13]{Orders and degrees excluded by the barrier}}\label{cor:nec}\label{cf:item:13}
\CFhyp{Use order $\xi$, reflected order $m=\vs\xi$ with $\vs=\sgn\sigma$, and $Q=\coth(x/2)$.}
\CFcon If $F_\xi^\sigma$ with $s=\abs\sigma>1$ admits an MPF, then $s<Q+\frac12(Q+1)e^{m x}$ for all $x>0$. In particular $m<0$ is impossible, $m=0$ implies $s\le2$, and $m>0$ implies $s<\Aa(m)$.
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:13}
\CFproofhead{cf:item:13}{Corollary~\ref*{cf:item:13}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normal-form:180}
\begingroup
Apply the barrier with $t=x$, $\mu=1$ and $\Lambda=s$. The lemma allows arbitrary $h$, so $m$ is unrestricted. By (3) and \eqref{bar}, $e^{-m x}=h<P<\frac{Q+1}{2(s-Q)}$ if $s>Q$. If $s\le Q$ the claim is trivial. Let $x\to\infty$, so $Q\to1$. We get $s\le1$ if $m<0$ and $s\le2$ if $m=0$. If $m>0$, the right side tends to infinity at both ends of $(0,\infty)$, so the minimum in \eqref{Am} is attained. With $r=e^{-x}$ and $m=1$ the right side is $\frac{1+r+r^2}{r(1-r)}$, and its minimum is $3+2\sqrt3$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\begin{CFlemma}{\hyperref[cf:proof:14]{Lowering the exponent}}\label{lem:shift}\label{cf:item:14}
\CFhyp{Let $A,B$ be the two profile fields in \eqref{A} and \eqref{B} and use \eqref{scale}. Let $\mu\ge0$, $\mu<\tilde \Lambda<\Lambda$ and $\theta=\frac{\Lambda-\mu}{\tilde \Lambda-\mu}>1$. Let $P>h$ satisfy \eqref{A}, \eqref{B} for $\Lambda$ on an interval, and \eqref{bar} where $Z<\Lambda$.}
\CFcon $\theta P$ satisfies \eqref{A}, \eqref{B} for $\tilde \Lambda$ with strict inequality. If $P\ge\rx_\vs$ for $\Lambda$, then $\theta P\ge\rx_\vs$ for $\tilde \Lambda$. In $x$ the same conclusion holds for \eqref{G1}, \eqref{G2}, \eqref{RR} with $m\in\R$, replacing $(\Lambda,\tilde \Lambda,\mu,Z)$ by $(s,\tilde s,1,Q)$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:14}
\CFproofhead{cf:item:14}{Lemma~\ref*{cf:item:14}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:normal-form:187}
\begingroup
Let $f=(\Lambda-Z)P-Z$. If $Z\ge\Lambda$, clearly $f<0$. If $Z<\Lambda$, \eqref{bar} gives $f<\frac12(Z+\mu)-Z<0$. Since $\tilde \Lambda\theta=\Lambda-\mu+\mu\theta$, we have $(\tilde \Lambda-Z)\theta P-Z=f-(Z-\mu)(\theta-1)P$. For \eqref{A} we have to show
\[
 (1+\theta P)\bigl(f-(Z-\mu)(\theta-1)P\bigr)<(1+P)f .
\]
This is equivalent to $f<(1+\theta P)(Z-\mu)$, which is true because $f<0$. For \eqref{B} note that $\tilde \Lambda\theta\ge\Lambda$ and $\theta P-h>P-h>0$, so
\[
 (\theta P-h)\bigl(\tilde \Lambda\theta P+Z(\theta P-h)\bigr)>(P-h)\bigl(\Lambda P+Z(P-h)\bigr).
\]
Finally $(\tilde \Lambda-\mu)\theta P=(\Lambda-\mu)P$ and $(\tilde \Lambda+\mu)\theta P\ge(\Lambda+\mu)P$, which proves the claim for \eqref{rx}. In $x$ the linear term $(h'/h)P$ in \eqref{G2} cancels in the comparison.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage\CFwhere{3\enspace / \enspace How the test changes}
\begin{CFremark}{In terms of $w$}\label{rem:shiftw}\label{cf:item:15}
\CFhyp{Take a positive profile satisfying the strict obstacle condition, at fixed order and sign.}
\CFcon Multiplying the profile by a constant $\theta\ge1$ at fixed $\xi$ and $\vs$ is an explicit operation on $w$. If $w$ has degree $\chi$ and profile $P$, then
\begin{equation}\label{wtheta}
 w_\theta=w\,f_\xi^{-\chi(1-1/\theta)}
\end{equation}
has degree $\chi/\theta$ and profile $\theta P$. Differentiate in $x$ at fixed $a$. In contraction $(\log w)'=\chi\eps$ and $(\log f_\xi)'=\kappa$, so the function $\eps_\theta$ of $w_\theta$ is $\frac{\theta}{\chi}\bigl(\chi\eps-\chi(1-\frac1\theta)\kappa\bigr)=\theta\eps-(\theta-1)\kappa=\kappa(1+\theta P)$. In expansion $(\log w)'=-\chi(\eps-1)$ and $(\log f_\xi)'=1-\kappa$, so
\[
 -\frac{\theta}{\chi}(\log w_\theta)'=\theta(\eps-1)+(\theta-1)(1-\kappa)
 =\theta\eps-(\theta-1)\kappa-1.
\]
Thus $\eps_\theta=\theta\eps-(\theta-1)\kappa$ in this case as well. In particular, an MPF for $F_\xi^{\vs s}$ yields the MPF $w\,f_\xi^{-\chi\frac{s-\tilde s}{s-1}}$ for $F_\xi^{\vs \tilde s}$, $1<\tilde s<s$.
\end{CFremark}

\lead{How one formula covers an interval of degrees}
For $H^s$, consider a test of the form
\[
 w_s=\frac{(a-b)^2 H^{2s}}{K^2}\,\phi(a/b)
\]
with a fixed shape factor $\phi$ such that $w_s$ is symmetric and $C^2$. Its degree is $\chi=2(s-1)$. Suppose the test works at some $s_0>1$. Choose $1<s<s_0$ and take $\theta=(s_0-1)/(s-1)$. Then \eqref{wtheta} at $s_0$ gives precisely
\[
 (w_{s_0})_\theta=w_{s_0}\,H^{-2(s_0-s)}=w_s .
\]
Consequently the same $\phi$ works throughout $1<s\le s_0$. The factor $\phi$ corrects the gradient signs at the upper end without altering the degree. Lowering $s$ then changes only the power of $H$.

\begin{definitionbox}{The two examples on page~\pageref{overview}}
For $\phi=1$ the computation on page~\pageref{five} checks the endpoint $s_0=5$. For $\phi(r)=((1-r)/(1+r))^{2/25}$ the polynomial test on page~\pageref{ex:modified} reaches $s_0=21/4$. Each verification covers all smaller exponents above one. The second exponent is a lower bound for $s_+(1)$, with no claim of optimality for either factor.
\end{definitionbox}

\vfill\trail{\jump{lem:barrier}{Barrier}\qquad \jump{prop:explicit}{Examples}}

\clearpage
\CFwhere{4\enspace / \enspace Three explicit tests}
\normaltext
\section{Explicit functions}\label{sec:explicit}
\noindent We return to $x$ and take derivatives at fixed $a$. In Proposition~\ref{prop:explicit}(a) the two speeds have signed degrees $s$ and $-s$. In (b) and (c) we have $\xi=-m$ and $\sigma=-s$.

\begin{CFproposition}{\hyperref[cf:proof:16]{Explicit tests for the two directions}}\label{prop:explicit}\label{cf:item:16}
\CFhyp{Use $s=\lvert \sigma\rvert$, $m=\sgn(\sigma)\xi$ for the speed in \eqref{hoelder}. The parameter restrictions differ by case.}
\CFcon \begin{enumerate}[label=(\alph*)]
\item Let $m\ge0$ and $1<s\le2$, or $m\ge1$ and $1<s\le m+2$. Then $v=\bigl(\frac{F\,(a-b)}{ab}\bigr)^2$ is an MPF for $F=F_m^s$, and $v^*(a,b)=v(1/a,1/b)$ is an MPF for $F_{-m}^{-s}$.
\item Let $0<s\le1$ and $m\le1$. Then $u=(a-b)^2(ab)^{-3/2}$ is an MPF for $F_{-m}^{-s}$.
\item Let $0<s\le1$ and $m\ge1$. Then $W=\dfrac{(a-b)^2}{ab\,\min\{a,b\}^{2(s+1)}}$ is an MPF for $F_{-m}^{-s}$.
\end{enumerate}
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:16}
\CFproofhead{cf:item:16}{Proposition~\ref*{cf:item:16}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:explicit:14}
\CFstep{1}{Reaction equality}
\begingroup
\emph{(a)} The function $v$ is smooth, symmetric, of degree $2(s-1)>0$, and vanishes exactly at $a=b$. From $(\log v)'=2s\kappa+Q+1-2$ we get for $\eps=(\log v)'/(2(s-1))$ equality in $(s-1)\eps\ge\frac12(Q-1)+s\kappa$, so equality in \eqref{RR}. With $r=e^{-x}$ and $h=r^m$, this gives
\begin{equation}\label{Pv}
 P=P_v=\rx_+=\frac{1+rh}{(s-1)(1-r)}.
\end{equation}
We show $P>h$, \eqref{G1} and \eqref{G2}. It suffices to check the largest $s$ in each range. Once verified there, Lemma~\ref{lem:barrier} gives \eqref{bar} and Lemma~\ref{lem:shift} covers smaller exponents, because $\frac{s-1}{\tilde s-1}P_v$ is the function $P_v$ for $\tilde s$. Put $d=\frac{(m+1)(1-r)}{1+rh}$. Since $\frac{P'}P=-\frac{(m+1)rh}{1+rh}-\frac r{1-r}$, we may express the two gradient inequalities as
\begin{align}
h(1+h)(d-1)&\le(P-h)(2P+3+h),\label{V1}\\
h(1+h)(1-d)&\le(P-h)(2P+1-h).\label{V2}
\end{align}

Let $D_i$ denote the right side minus the left side in the $i$th of these inequalities. Substitution of \eqref{Pv} gives the factorizations
\[
 P_v'-A=r\,C(r)D_1,\qquad P_v'-B=C(r)D_2/h,\qquad
 C(r)=\frac{1+rh}{(1+h)(1-r)^2(s-1)}>0.
\]
Thus no sign is lost in passing to \eqref{V1}--\eqref{V2}.

\vfill\trail{\jump{app:exp}{Expansion calculations}\qquad \jump{rem:conj}{Rational tests}}

\CFturn
\CFwhere{4\enspace / \enspace Verifying the vanishing test}
\normaltext

\resumetext{Proof of Proposition~\ref{prop:explicit}(a), continued. We check the two slacks in \eqref{V1} and \eqref{V2}, with \(P=P_v\) and \(h=r^m\).}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:explicit:39}
\CFstep{2}{Endpoint comparisons}
\emph{The case $s=2$.} Here $P=(1+rh)/(1-r)>1\ge h$. From $d\le(m+1)(1-r)$ we get $d-1\le m(1-r)$. Also $\frac1h-1=e^{mx}-1\ge mx\ge m(1-r)$. Hence the left side of \eqref{V1} divided by $h$ is at most $2m(1-r)$, and the right side divided by $h$ is at least $5(\frac1h-1)\ge5m(1-r)$. For \eqref{V2}, $d\ge1/P$, so the left side divided by $h$ is at most $2(1-1/P)\le2(P-1)$. The right side divided by $h$ is at least $(P-1)\cdot2P\ge2(P-1)$.

\emph{The case $m\ge1$, $s=m+2$.} Here $P=1/d$. We have $hd\le(m+1)(1-r)r^m\le\bigl(\frac m{m+1}\bigr)^m\le\frac12$, so $P\ge2h$. With $r=e^{-2z}$,
\[
 \sqrt h\,d=\frac{(m+1)\sinh z}{\cosh((m+1)z)}\le\tanh((m+1)z)<1 .
\]
In \eqref{V2} the right side is at least $h(1+3h)\ge h(1+h)$, which exceeds the left side. For \eqref{V1} multiply by $d^2$. Right side minus left side becomes
\[
 2+3d-hd-2hd^2-(h+h^2)d^3>3d-hd-(1+h)d=2d(1-h)\ge0,
\]
where we used $hd^2<1$ twice.

The dual $v^*$ still has profile $P_v=\rx_+$ by \eqref{uni}, so \eqref{G1}, \eqref{G2} hold, and \eqref{RR} for $\vs=-1$ follows from Lemma~\ref{lem:first}(b).

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:explicit:53}
\CFstep{3}{Small expanding degrees}
\emph{(b) and (c).} For \(s\le1\) in expansion the profiles come from \(u\) and \(W\). The split at \(m=1\) lets us bound \(q'\) in the first case and exploit the decay of \(h\) in the second. Appendix~\ref{app:exp} verifies both sets of signs, including regularity at the diagonal.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\begin{CFremark}{Trace powers}\label{rem:trace}\label{cf:item:17}
\CFhyp{Take the order equal to the positive or negative signed degree.}
\CFcon On the diagonal $\xi=\sigma$ of the atlas we have $m=s$ for both signs. For $s>1$ part (a) applies to both speeds. Andrews and Chen announced the contracting estimate in \cite[Remark~3.3]{AC}. For $0<s\le1$ part (b) covers expansion. Thus all trace speeds $\sgn(\sigma)(a^\sigma+b^\sigma)$ with $\sigma\notin[0,1]$ admit an explicit MPF.
\end{CFremark}

\vfill\trail{\jump{prop:explicit}{Statement}\qquad \jump{app:exp}{Parts (b) and (c)}}

\clearpage
\CFwhere{4\enspace / \enspace Failure of the vanishing test}
\normaltext
\begin{CFremark}{Two rational tests}\label{rem:conj}\label{cf:item:18}
\CFhyp{Consider the contracting profile and the vanishing reaction equation \eqref{RR}.}
\CFcon In contraction with $\sigma>1$, equality in \eqref{RR} forces $P=P_v$. Thus a violation of \eqref{V2} rules out every MPF with $C_w\equiv0$. For $H^{5.4}$ at $r=47/100$ and $\abs A^{8.15}$ at $r=7/10$, the right side minus the left side of \eqref{V2} is, respectively,
\[
 -\frac{54876315909}{8299409602000}\quad\text{and}\quad
 -\frac{30265258}{30895882875}.
\]
See \CFprog{4} for a cross-check. Figure~\ref{fig:vio} shows the surrounding intervals of failure. Thus $8.15$, an approximation in \cite[Remark~3.3]{AC}, cannot be used as an inclusive endpoint for $v$ as in \cite[Corollary~9.6]{Fr}. Both speeds nevertheless admit an MPF satisfying (5) by Theorems~\ref{thm:B} and~\ref{thm:C}. Corollary~\ref{cor:conjecture} gives a general proof at the critical degree.
\end{CFremark}

\begin{center}\captionsetup{hypcap=false}
\CFfigurealt{Two curves fall below the proposed degrees on small intervals of curvature ratios.}%
\begin{tikzpicture}[x=1bp,y=1bp,font=\footnotesize]
\foreach \xo/\lev/\pos/\bottom/\lab/\degval in {0/51/105/45.458/{H^{5.4}}/5.4,219/21.25/112/15.415/{|A|^{8.15}}/8.15}{
\begin{scope}[xshift=\xo bp]
\fill[sky!25] (0,0) rectangle (168,85);
\node[above right,navy,font=\normalsize] at (0,87) {$\lab$};
\node[above left,rust] at (168,87) {$\sigma=\degval$};
\begin{scope}
\clip (0,0) rectangle (168,85);
\ifnum\xo=0
\fill[gold!65] (0,\lev)--plot coordinates {(0.000000,51.000000) (0.767123,51.000000) (1.534247,51.000000) (2.301370,51.000000) (3.068493,51.000000) (3.835616,51.000000) (4.602740,51.000000) (5.369863,51.000000) (6.136986,51.000000) (6.904110,51.000000) (7.671233,51.000000) (8.438356,51.000000) (9.205479,51.000000) (9.972603,51.000000) (10.739726,51.000000) (11.506849,51.000000) (12.273973,51.000000) (13.041096,51.000000) (13.808219,51.000000) (14.575342,51.000000) (15.342466,51.000000) (16.109589,51.000000) (16.876712,51.000000) (17.643836,51.000000) (18.410959,51.000000) (19.178082,51.000000) (19.945205,51.000000) (20.712329,51.000000) (21.479452,51.000000) (22.246575,51.000000) (23.013699,51.000000) (23.780822,51.000000) (24.547945,51.000000) (25.315068,51.000000) (26.082192,51.000000) (26.849315,51.000000) (27.616438,51.000000) (28.383562,51.000000) (29.150685,51.000000) (29.917808,51.000000) (30.684932,51.000000) (31.452055,51.000000) (32.219178,51.000000) (32.986301,51.000000) (33.753425,51.000000) (34.520548,51.000000) (35.287671,51.000000) (36.054795,51.000000) (36.821918,51.000000) (37.589041,51.000000) (38.356164,51.000000) (39.123288,51.000000) (39.890411,51.000000) (40.657534,51.000000) (41.424658,51.000000) (42.191781,51.000000) (42.958904,51.000000) (43.726027,51.000000) (44.493151,51.000000) (45.260274,51.000000) (46.027397,51.000000) (46.794521,51.000000) (47.561644,51.000000) (48.328767,51.000000) (49.095890,51.000000) (49.863014,51.000000) (50.630137,51.000000) (51.397260,51.000000) (52.164384,51.000000) (52.931507,51.000000) (53.698630,51.000000) (54.465753,51.000000) (55.232877,51.000000) (56.000000,51.000000) (56.767123,51.000000) (57.534247,51.000000) (58.301370,51.000000) (59.068493,51.000000) (59.835616,51.000000) (60.602740,51.000000) (61.369863,51.000000) (62.136986,51.000000) (62.904110,51.000000) (63.671233,51.000000) (64.438356,51.000000) (65.205479,51.000000) (65.972603,51.000000) (66.739726,51.000000) (67.506849,51.000000) (68.273973,51.000000) (69.041096,51.000000) (69.808219,51.000000) (70.575342,51.000000) (71.342466,51.000000) (72.109589,51.000000) (72.876712,51.000000) (73.643836,51.000000) (74.410959,51.000000) (75.178082,51.000000) (75.945205,51.000000) (76.712329,51.000000) (77.479452,51.000000) (78.246575,51.000000) (79.013699,51.000000) (79.780822,51.000000) (80.547945,51.000000) (81.315068,51.000000) (82.082192,51.000000) (82.849315,51.000000) (83.616438,51.000000) (84.383562,51.000000) (85.150685,51.000000) (85.917808,51.000000) (86.684932,51.000000) (87.452055,51.000000) (88.219178,51.000000) (88.986301,51.000000) (89.753425,51.000000) (90.520548,51.000000) (91.287671,51.000000) (92.054795,51.000000) (92.821918,51.000000) (93.589041,51.000000) (94.356164,51.000000) (95.123288,51.000000) (95.890411,51.000000) (96.657534,51.000000) (97.424658,51.000000) (98.191781,51.000000) (98.958904,51.000000) (99.726027,51.000000) (100.493151,51.000000) (101.260274,50.582293) (102.027397,49.495816) (102.794521,48.427730) (103.561644,47.377883) (104.328767,46.346125) (105.095890,45.332308) (105.863014,44.336288) (106.630137,43.357922) (107.397260,42.397072) (108.164384,41.453601) (108.931507,40.527373) (109.698630,39.618258) (110.465753,38.726125) (111.232877,37.850847) (112.000000,36.992299) (112.767123,36.150358) (113.534247,35.324904) (114.301370,34.515820) (115.068493,33.722988) (115.835616,32.946295) (116.602740,32.185629) (117.369863,31.440880) (118.136986,30.711942) (118.904110,29.998708) (119.671233,29.301075) (120.438356,28.618941) (121.205479,27.952206) (121.972603,27.300774) (122.739726,26.664547) (123.506849,26.043433) (124.273973,25.437339) (125.041096,24.846175) (125.808219,24.269852) (126.575342,23.708284) (127.342466,23.161385) (128.109589,22.629073) (128.876712,22.111267) (129.643836,21.607885) (130.410959,21.118851) (131.178082,20.644087) (131.945205,20.183519) (132.712329,19.737073) (133.479452,19.304678) (134.246575,18.886264) (135.013699,18.481762) (135.780822,18.091106) (136.547945,17.714229) (137.315068,17.351067) (138.082192,17.001559) (138.849315,16.665643) (139.616438,16.343260) (140.383562,16.034350) (141.150685,15.738859) (141.917808,15.456730) (142.684932,15.187909) (143.452055,14.932344) (144.219178,14.689984) (144.986301,14.460779) (145.753425,14.244680) (146.520548,14.041640) (147.287671,13.851613) (148.054795,13.674556) (148.821918,13.510424) (149.589041,13.359176) (150.356164,13.220771) (151.123288,13.095169) (151.890411,12.982333) (152.657534,12.882225) (153.424658,12.794811) (154.191781,12.720054) (154.958904,12.657923) (155.726027,12.608384) (156.493151,12.571408) (157.260274,12.546965) (158.027397,12.535025) (158.794521,12.535562) (159.561644,12.548550) (160.328767,12.573964) (161.095890,12.611780) (161.863014,12.661974) (162.630137,12.724527) (163.397260,12.799416) (164.164384,12.886624) (164.931507,12.986132) (165.698630,13.097922) (166.465753,13.221979) (167.232877,13.358289) (168.000000,13.506837)}--(168,\lev)--cycle;
\draw[sea,very thick] plot coordinates {(0.000000,102.723972) (0.767123,102.461099) (1.534247,102.211582) (2.301370,101.975348) (3.068493,101.752325) (3.835616,101.542441) (4.602740,101.345629) (5.369863,101.161819) (6.136986,100.990945) (6.904110,100.832941) (7.671233,100.687744) (8.438356,100.555291) (9.205479,100.435520) (9.972603,100.328372) (10.739726,100.233786) (11.506849,100.151704) (12.273973,100.082072) (13.041096,100.024832) (13.808219,99.979930) (14.575342,99.947314) (15.342466,99.926930) (16.109589,99.918729) (16.876712,99.922660) (17.643836,99.938675) (18.410959,99.966725) (19.178082,100.006765) (19.945205,100.058747) (20.712329,100.122629) (21.479452,100.198366) (22.246575,100.285916) (23.013699,100.385237) (23.780822,100.496289) (24.547945,100.619032) (25.315068,100.753427) (26.082192,100.899437) (26.849315,101.057025) (27.616438,101.226156) (28.383562,101.406794) (29.150685,101.598905) (29.917808,101.802456) (30.684932,102.017416) (31.452055,102.243753) (32.219178,102.481436) (32.986301,102.730436) (33.753425,102.990725) (34.520548,103.262274) (35.287671,103.545056) (36.054795,103.839046) (36.821918,104.144218) (37.589041,104.460547) (38.356164,104.788010) (39.123288,105.126584) (39.890411,105.476247) (40.657534,105.836977) (41.424658,106.208754) (42.191781,106.591558) (42.958904,106.985371) (43.726027,107.390174) (44.493151,107.805949) (45.260274,108.232680) (46.027397,108.670351) (46.794521,109.118947) (47.561644,109.578452) (48.328767,110.048855) (49.095890,110.530140) (49.863014,111.022297) (50.630137,111.525314) (51.397260,112.039179) (52.164384,112.563882) (52.931507,113.099414) (53.698630,113.645767) (54.465753,114.202932) (55.232877,114.770901) (56.000000,115.349668) (56.767123,115.939227) (57.534247,116.539573) (58.301370,117.150701) (59.068493,117.772606) (59.835616,118.405286) (60.602740,119.048738) (61.369863,119.702960) (62.136986,120.367950) (62.904110,121.043707) (63.671233,121.730233) (64.438356,122.427526) (65.205479,123.135589) (65.972603,123.767204) (66.739726,121.611204) (67.506849,119.484554) (68.273973,117.386909) (69.041096,115.317928) (69.808219,113.277276) (70.575342,111.264625) (71.342466,109.279654) (72.109589,107.322045) (72.876712,105.391487) (73.643836,103.487676) (74.410959,101.610311) (75.178082,99.759097) (75.945205,97.933746) (76.712329,96.133973) (77.479452,94.359500) (78.246575,92.610051) (79.013699,90.885357) (79.780822,89.185155) (80.547945,87.509183) (81.315068,85.857188) (82.082192,84.228917) (82.849315,82.624125) (83.616438,81.042569) (84.383562,79.484013) (85.150685,77.948221) (85.917808,76.434965) (86.684932,74.944019) (87.452055,73.475162) (88.219178,72.028175) (88.986301,70.602846) (89.753425,69.198964) (90.520548,67.816323) (91.287671,66.454720) (92.054795,65.113955) (92.821918,63.793834) (93.589041,62.494164) (94.356164,61.214755) (95.123288,59.955423) (95.890411,58.715984) (96.657534,57.496261) (97.424658,56.296076) (98.191781,55.115258) (98.958904,53.953636) (99.726027,52.811043) (100.493151,51.687315) (101.260274,50.582293) (102.027397,49.495816) (102.794521,48.427730) (103.561644,47.377883) (104.328767,46.346125) (105.095890,45.332308) (105.863014,44.336288) (106.630137,43.357922) (107.397260,42.397072) (108.164384,41.453601) (108.931507,40.527373) (109.698630,39.618258) (110.465753,38.726125) (111.232877,37.850847) (112.000000,36.992299) (112.767123,36.150358) (113.534247,35.324904) (114.301370,34.515820) (115.068493,33.722988) (115.835616,32.946295) (116.602740,32.185629) (117.369863,31.440880) (118.136986,30.711942) (118.904110,29.998708) (119.671233,29.301075) (120.438356,28.618941) (121.205479,27.952206) (121.972603,27.300774) (122.739726,26.664547) (123.506849,26.043433) (124.273973,25.437339) (125.041096,24.846175) (125.808219,24.269852) (126.575342,23.708284) (127.342466,23.161385) (128.109589,22.629073) (128.876712,22.111267) (129.643836,21.607885) (130.410959,21.118851) (131.178082,20.644087) (131.945205,20.183519) (132.712329,19.737073) (133.479452,19.304678) (134.246575,18.886264) (135.013699,18.481762) (135.780822,18.091106) (136.547945,17.714229) (137.315068,17.351067) (138.082192,17.001559) (138.849315,16.665643) (139.616438,16.343260) (140.383562,16.034350) (141.150685,15.738859) (141.917808,15.456730) (142.684932,15.187909) (143.452055,14.932344) (144.219178,14.689984) (144.986301,14.460779) (145.753425,14.244680) (146.520548,14.041640) (147.287671,13.851613) (148.054795,13.674556) (148.821918,13.510424) (149.589041,13.359176) (150.356164,13.220771) (151.123288,13.095169) (151.890411,12.982333) (152.657534,12.882225) (153.424658,12.794811) (154.191781,12.720054) (154.958904,12.657923) (155.726027,12.608384) (156.493151,12.571408) (157.260274,12.546965) (158.027397,12.535025) (158.794521,12.535562) (159.561644,12.548550) (160.328767,12.573964) (161.095890,12.611780) (161.863014,12.661974) (162.630137,12.724527) (163.397260,12.799416) (164.164384,12.886624) (164.931507,12.986132) (165.698630,13.097922) (166.465753,13.221979) (167.232877,13.358289) (168.000000,13.506837)};
\else
\fill[gold!65] (0,\lev)--plot coordinates {(0.000000,21.250000) (0.767123,21.250000) (1.534247,21.250000) (2.301370,21.250000) (3.068493,21.250000) (3.835616,21.250000) (4.602740,21.250000) (5.369863,21.250000) (6.136986,21.250000) (6.904110,21.250000) (7.671233,21.250000) (8.438356,21.250000) (9.205479,21.250000) (9.972603,21.250000) (10.739726,21.250000) (11.506849,21.250000) (12.273973,21.250000) (13.041096,21.250000) (13.808219,21.250000) (14.575342,21.250000) (15.342466,21.250000) (16.109589,21.250000) (16.876712,21.250000) (17.643836,21.250000) (18.410959,21.250000) (19.178082,21.250000) (19.945205,21.250000) (20.712329,21.250000) (21.479452,21.250000) (22.246575,21.250000) (23.013699,21.250000) (23.780822,21.250000) (24.547945,21.250000) (25.315068,21.250000) (26.082192,21.250000) (26.849315,21.250000) (27.616438,21.250000) (28.383562,21.250000) (29.150685,21.250000) (29.917808,21.250000) (30.684932,21.250000) (31.452055,21.250000) (32.219178,21.250000) (32.986301,21.250000) (33.753425,21.250000) (34.520548,21.250000) (35.287671,21.250000) (36.054795,21.250000) (36.821918,21.250000) (37.589041,21.250000) (38.356164,21.250000) (39.123288,21.250000) (39.890411,21.250000) (40.657534,21.250000) (41.424658,21.250000) (42.191781,21.250000) (42.958904,21.250000) (43.726027,21.250000) (44.493151,21.250000) (45.260274,21.250000) (46.027397,21.250000) (46.794521,21.250000) (47.561644,21.250000) (48.328767,21.250000) (49.095890,21.250000) (49.863014,21.250000) (50.630137,21.250000) (51.397260,21.250000) (52.164384,21.250000) (52.931507,21.250000) (53.698630,21.250000) (54.465753,21.250000) (55.232877,21.250000) (56.000000,21.250000) (56.767123,21.250000) (57.534247,21.250000) (58.301370,21.250000) (59.068493,21.250000) (59.835616,21.250000) (60.602740,21.250000) (61.369863,21.250000) (62.136986,21.250000) (62.904110,21.250000) (63.671233,21.250000) (64.438356,21.250000) (65.205479,21.250000) (65.972603,21.250000) (66.739726,21.250000) (67.506849,21.250000) (68.273973,21.250000) (69.041096,21.250000) (69.808219,21.250000) (70.575342,21.250000) (71.342466,21.250000) (72.109589,21.250000) (72.876712,21.250000) (73.643836,21.250000) (74.410959,21.250000) (75.178082,21.250000) (75.945205,21.250000) (76.712329,21.250000) (77.479452,21.250000) (78.246575,21.250000) (79.013699,21.250000) (79.780822,21.250000) (80.547945,21.250000) (81.315068,21.250000) (82.082192,21.250000) (82.849315,21.250000) (83.616438,21.250000) (84.383562,21.250000) (85.150685,21.250000) (85.917808,21.250000) (86.684932,21.250000) (87.452055,21.250000) (88.219178,21.250000) (88.986301,21.250000) (89.753425,21.250000) (90.520548,21.250000) (91.287671,21.250000) (92.054795,21.250000) (92.821918,21.250000) (93.589041,21.250000) (94.356164,21.250000) (95.123288,21.250000) (95.890411,21.250000) (96.657534,21.250000) (97.424658,21.038511) (98.191781,20.601849) (98.958904,20.180853) (99.726027,19.775517) (100.493151,19.385834) (101.260274,19.011798) (102.027397,18.653402) (102.794521,18.310640) (103.561644,17.983505) (104.328767,17.671993) (105.095890,17.376097) (105.863014,17.095812) (106.630137,16.831132) (107.397260,16.582052) (108.164384,16.348567) (108.931507,16.130671) (109.698630,15.928362) (110.465753,15.741633) (111.232877,15.570480) (112.000000,15.414899) (112.767123,15.274886) (113.534247,15.150437) (114.301370,15.041549) (115.068493,14.948217) (115.835616,14.870438) (116.602740,14.808209) (117.369863,14.761527) (118.136986,14.730389) (118.904110,14.714792) (119.671233,14.714733) (120.438356,14.730211) (121.205479,14.761222) (121.972603,14.807765) (122.739726,14.869837) (123.506849,14.947438) (124.273973,15.040564) (125.041096,15.149216) (125.808219,15.273390) (126.575342,15.413087) (127.342466,15.568306) (128.109589,15.739044) (128.876712,15.925303) (129.643836,16.127081) (130.410959,16.344378) (131.178082,16.577193) (131.945205,16.825528) (132.712329,17.089381) (133.479452,17.368754) (134.246575,17.663646) (135.013699,17.974059) (135.780822,18.299993) (136.547945,18.641449) (137.315068,18.998429) (138.082192,19.370933) (138.849315,19.758963) (139.616438,20.162521) (140.383562,20.581609) (141.150685,21.016227) (141.917808,21.250000) (142.684932,21.250000) (143.452055,21.250000) (144.219178,21.250000) (144.986301,21.250000) (145.753425,21.250000) (146.520548,21.250000) (147.287671,21.250000) (148.054795,21.250000) (148.821918,21.250000) (149.589041,21.250000) (150.356164,21.250000) (151.123288,21.250000) (151.890411,21.250000) (152.657534,21.250000) (153.424658,21.250000) (154.191781,21.250000) (154.958904,21.250000) (155.726027,21.250000) (156.493151,21.250000) (157.260274,21.250000) (158.027397,21.250000) (158.794521,21.250000) (159.561644,21.250000) (160.328767,21.250000) (161.095890,21.250000) (161.863014,21.250000) (162.630137,21.250000) (163.397260,21.250000) (164.164384,21.250000) (164.931507,21.250000) (165.698630,21.250000) (166.465753,21.250000) (167.232877,21.250000) (168.000000,21.250000)}--(168,\lev)--cycle;
\draw[sea,very thick] plot coordinates {(0.000000,208.208012) (0.767123,205.664419) (1.534247,203.138825) (2.301370,200.631201) (3.068493,198.141514) (3.835616,195.669734) (4.602740,193.215833) (5.369863,190.779778) (6.136986,188.361541) (6.904110,185.961093) (7.671233,183.578403) (8.438356,181.213442) (9.205479,178.866183) (9.972603,176.536595) (10.739726,174.224652) (11.506849,171.930323) (12.273973,169.653582) (13.041096,167.394400) (13.808219,165.152751) (14.575342,162.928605) (15.342466,160.721938) (16.109589,158.532720) (16.876712,156.360927) (17.643836,154.206530) (18.410959,152.069504) (19.178082,149.949823) (19.945205,147.847461) (20.712329,145.762392) (21.479452,143.694590) (22.246575,141.644030) (23.013699,139.610688) (23.780822,137.594538) (24.547945,135.595556) (25.315068,133.613717) (26.082192,131.648997) (26.849315,129.701372) (27.616438,127.770817) (28.383562,125.857311) (29.150685,123.960828) (29.917808,122.081345) (30.684932,120.218840) (31.452055,118.373290) (32.219178,116.544672) (32.986301,114.732963) (33.753425,112.938142) (34.520548,111.160186) (35.287671,109.399074) (36.054795,107.654783) (36.821918,105.927292) (37.589041,104.216580) (38.356164,102.522627) (39.123288,100.845410) (39.890411,99.184909) (40.657534,97.541104) (41.424658,95.913974) (42.191781,94.303500) (42.958904,92.709661) (43.726027,91.132437) (44.493151,89.571810) (45.260274,88.027759) (46.027397,86.500266) (46.794521,84.989311) (47.561644,83.494875) (48.328767,82.016941) (49.095890,80.555490) (49.863014,79.110502) (50.630137,77.681961) (51.397260,76.269849) (52.164384,74.874147) (52.931507,73.494838) (53.698630,72.131905) (54.465753,70.785331) (55.232877,69.455099) (56.000000,68.141192) (56.767123,66.843594) (57.534247,65.562287) (58.301370,64.297256) (59.068493,63.048485) (59.835616,61.815958) (60.602740,60.599659) (61.369863,59.399573) (62.136986,58.215684) (62.904110,57.047978) (63.671233,55.896439) (64.438356,54.761052) (65.205479,53.641803) (65.972603,52.538678) (66.739726,51.451662) (67.506849,50.380741) (68.273973,49.325902) (69.041096,48.287130) (69.808219,47.264412) (70.575342,46.257734) (71.342466,45.267084) (72.109589,44.292448) (72.876712,43.333814) (73.643836,42.391169) (74.410959,41.464500) (75.178082,40.553795) (75.945205,39.659042) (76.712329,38.780229) (77.479452,37.917345) (78.246575,37.070376) (79.013699,36.239313) (79.780822,35.424143) (80.547945,34.624856) (81.315068,33.841441) (82.082192,33.073887) (82.849315,32.322183) (83.616438,31.586319) (84.383562,30.866284) (85.150685,30.162069) (85.917808,29.473664) (86.684932,28.801059) (87.452055,28.144244) (88.219178,27.503209) (88.986301,26.877947) (89.753425,26.268447) (90.520548,25.674700) (91.287671,25.096699) (92.054795,24.534434) (92.821918,23.987897) (93.589041,23.457079) (94.356164,22.941973) (95.123288,22.442571) (95.890411,21.958865) (96.657534,21.490848) (97.424658,21.038511) (98.191781,20.601849) (98.958904,20.180853) (99.726027,19.775517) (100.493151,19.385834) (101.260274,19.011798) (102.027397,18.653402) (102.794521,18.310640) (103.561644,17.983505) (104.328767,17.671993) (105.095890,17.376097) (105.863014,17.095812) (106.630137,16.831132) (107.397260,16.582052) (108.164384,16.348567) (108.931507,16.130671) (109.698630,15.928362) (110.465753,15.741633) (111.232877,15.570480) (112.000000,15.414899) (112.767123,15.274886) (113.534247,15.150437) (114.301370,15.041549) (115.068493,14.948217) (115.835616,14.870438) (116.602740,14.808209) (117.369863,14.761527) (118.136986,14.730389) (118.904110,14.714792) (119.671233,14.714733) (120.438356,14.730211) (121.205479,14.761222) (121.972603,14.807765) (122.739726,14.869837) (123.506849,14.947438) (124.273973,15.040564) (125.041096,15.149216) (125.808219,15.273390) (126.575342,15.413087) (127.342466,15.568306) (128.109589,15.739044) (128.876712,15.925303) (129.643836,16.127081) (130.410959,16.344378) (131.178082,16.577193) (131.945205,16.825528) (132.712329,17.089381) (133.479452,17.368754) (134.246575,17.663646) (135.013699,17.974059) (135.780822,18.299993) (136.547945,18.641449) (137.315068,18.998429) (138.082192,19.370933) (138.849315,19.758963) (139.616438,20.162521) (140.383562,20.581609) (141.150685,21.016227) (141.917808,21.466380) (142.684932,21.932068) (143.452055,22.413295) (144.219178,22.910062) (144.986301,23.422373) (145.753425,23.950231) (146.520548,24.493639) (147.287671,25.052599) (148.054795,25.627116) (148.821918,26.217193) (149.589041,26.822833) (150.356164,27.444041) (151.123288,28.080821) (151.890411,28.733177) (152.657534,29.401113) (153.424658,30.084634) (154.191781,30.783745) (154.958904,31.498451) (155.726027,32.228756) (156.493151,32.974667) (157.260274,33.736187) (158.027397,34.513324) (158.794521,35.306082) (159.561644,36.114468) (160.328767,36.938488) (161.095890,37.778147) (161.863014,38.633453) (162.630137,39.504411) (163.397260,40.391029) (164.164384,41.293314) (164.931507,42.211272) (165.698630,43.144911) (166.465753,44.094238) (167.232877,45.059261) (168.000000,46.039988)};
\fi
\draw[rust,thick,dashed] (0,\lev)--(168,\lev);
\end{scope}
\draw[navy] (0,0) rectangle (168,85) (\pos,\bottom)--(\pos,\lev);
\draw[navy,fill=gold] (\pos,\lev) circle[radius=2.3bp];
\node[above=3pt,fill=white,inner sep=1.5pt] at (\pos,\lev) {\ifnum\xo=0$r=0.47$\else$r=0.70$\fi};
\node at (84,-21) {$r=a/b$};
\end{scope}}
\foreach \x/\a/\b in {0/0.32/0.66,56/0.40/0.68,112/0.48/0.70,168/0.56/0.72}{
\node[below] at (\x,0) {$\a$};\node[below] at (\x+219,0) {$\b$};}
\foreach \y/\a in {17/5.2,51/5.4,85/5.6} \node[left] at (0,\y) {$\a$};
\foreach \y/\a in {10.625/8.14,31.875/8.16,53.125/8.18,74.375/8.20} \node[left] at (219,\y) {$\a$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Where the vanishing function fails.} The curve gives the local upper bound on $\sigma$ imposed by \eqref{V1}--\eqref{V2} at each ratio. Where the dashed line lies above it, $v$ fails the test. The two marked points give the exact violations in Remark~\ref{rem:conj}. The vertical scales differ. \CFprog{8} \CFprog{9}}\label{fig:vio}\end{center}

\lead{A rational check at \(s=21/4\)}
The point \(r=1/2\) in the introductory example can be checked with smaller numbers. In \eqref{Pv} and \eqref{V2}, \(m=1\) gives \(h=1/2\),
\[
 d=\frac{2(1-r)}{1+r^2}=\frac45,\qquad
 P_v=\frac{1+r^2}{(s-1)(1-r)}=\frac{10}{17}.
\]
Thus the second slack is
\[
 D_2=\left(\frac{10}{17}-\frac12\right)
 \left(\frac{20}{17}+1-\frac12\right)
 -\frac12\cdot\frac32\cdot\frac15
 =\frac{3}{34}\cdot\frac{57}{34}-\frac{3}{20}=-\frac{3}{1445}.
\]
The next example raises the profile just enough to restore the failed inequality while retaining the other gradient sign.
\vfill\trail{\jump{tab:cert}{Certified bounds}\qquad \jump{ex:modified}{Improved test}}

\clearpage
\CFwhere{4\enspace / \enspace Changing the test at order one}
\normaltext
\para{Reading the two curves.} There is a simple way to draw Figure~\ref{fig:vio} without integrating an equation. Fix $r$ and put $z=P_v-h>0$. Only one of \eqref{V1} and \eqref{V2} can impose a positive lower bound on $z$, since their left sides have opposite signs. The active inequality reads
\[
  2z^2+B_0 z\ge C_0,\qquad
  B_0=(1+h)\begin{cases}3&d>1,\\1&d\le1,\end{cases}
  \qquad C_0=h(1+h)|d-1|.
\]
Its nonnegative root is $z_0=2C_0/(B_0+\sqrt{B_0^2+8C_0})$. Substituting into \eqref{Pv} gives the local upper bound
\[
 \sigma\le 1+\frac{1+rh}{(1-r)(h+z_0)}.
\]
At $d=1$ the strict condition $P_v>h$ excludes equality. Taking the infimum over $r$ gives the limiting degree for $v$ shown in Figure~\ref{fig:map}. A violation at even one ratio suffices. This is why the narrow dip on the right of Figure~\ref{fig:vio} carries as much weight as the broader one on the left.
\par\smallskip
\phantomsection\label{ex:modified}
\noindent\textbf{Point 8 in the atlas.}\enspace For $F=H^s$, multiply $v$ by $((a-b)^2/H^2)^{1/25}$. This preserves the degree and gives a $C^2$ function across the diagonal. Logarithmic differentiation gives
\[
 P=\frac{1+2r/25+r^2}{(s-1)(1-r)}>\rx_+ .
\]
By Lemmas~\ref{lem:barrier} and~\ref{lem:shift}, it suffices to check $s=21/4$. Here $h=r$ and $425(1-r)(P-r)=525r^2-417r+100>0$. Substitution in \eqref{G1} and \eqref{G2} gives
\[
 (P'-A,P'-B)=\frac{16\,(rJ_8(r),\,r^5J_8(1/r))}{425^3(1-r)^4(1+r)},
\]
where the coefficients of \(J_8\), in ascending order, are
\[
 (720000,-5048750,10717089,-6024100,1338750,-968750,390625).
\]
 Expanding $(k+\ell u)^6J_8((i+ju)/(k+\ell u))$ gives strictly positive coefficients for $(i,j,k,\ell)=(1,0,3,1),(2,11,6,6),(11,6,6,0)$. As $u\ge0$ varies, the three arguments cover $(0,\infty)$. Thus entry~8 of Table~\ref{tab:history} gives an MPF for $1<s\le21/4$.

\lead{Checking the three intervals}
The substitutions for \(r\) in order are \(1/(3+u)\), \((2+11u)/(6+6u)\) and \((11+6u)/6\). Their images are \((0,1/3]\), \([1/3,11/6)\) and \([11/6,\infty)\). Every denominator is positive. Positivity on all three intervals also covers \(1/r\) in the second slack.

\vfill\trail{\jump{tab:history}{Entry 8}\qquad \jump{rem:conj}{Rational obstructions}}

\clearpage
\CFwhere{5\enspace / \enspace What a global start requires}
\normaltext
\section{The extremal problem}\label{sec:extremal}
\noindent The upper envelope of global solutions determines how large an MPF profile can be.

For order $m>0$ and degree magnitude $s$, use $\mu=1/m$ and $\Lambda=s/m$ as in \eqref{scale}. The region $\PP=\{(\mu,\Lambda):\mu\ge0,\ \Lambda>\sqrt2\,\mu\}$ includes the limit $m\to\infty$. At finite order this means $s>\sqrt2$. Proposition~\ref{prop:explicit}(a) covers $1<s\le\sqrt2$.

\begin{CFdefinition}{Alive parameters and the largest profile}\label{def:alive}\label{cf:item:19}
\CFdata{Fix reciprocal order $\mu\ge0$ and scaled degree $\Lambda>\sqrt2\,\mu$. For scaled log ratio $t>0$ put $h=e^{-t}$, $\kappa=1/(1+h)$ and $Z=\mu\coth(\mu t/2)$ if $\mu>0$, $Z=2/t$ if $\mu=0$. The two derivative bounds \eqref{A}--\eqref{B} for a profile $P(t)$ are}
\[
 A=\kappa P(1+P)\bigl((\Lambda-Z)P-Z\bigr),\quad
 B=-P-\tfrac{\kappa}h P(P-h)\bigl(\Lambda P+Z(P-h)\bigr).
\]
A global solution satisfies $P'=\max\{A,B\}$ and $P>h$ for all $t\ge t_0>0$.
We call $(\mu,\Lambda)$ \emph{alive} if for \emph{every} $t_0>0$ some initial value $P_0>h(t_0)$ gives a global solution. Only for such a pair do we define
\begin{equation}\label{hatP}
 \bP(t_0)=\sup\{P_0>h(t_0):\ \text{the solution with }P(t_0)=P_0\text{ is global}\}\in(h(t_0),\infty] .
\end{equation}
\end{CFdefinition}
The field $M(t,P)=\max\{A,B\}$ is continuous in all variables and parameters and locally Lipschitz in $P$. Write $Z(t_\Lambda)=\Lambda$, so $t_\Lambda=mx_s$ for $\mu>0$ and $t_\Lambda=2/\Lambda$ otherwise. Since $B(t,h)=h'$, locally $(P-h)'\ge B(t,P)-B(t,h)\ge-C(P-h)$ for $P\ge h$. A solution starting above $h$ stays above it and continues unless it blows up.

By comparison, all values strictly between $h(t_0)$ and $\bP(t_0)$ give global solutions. The quantifier matters. For $(\mu,\Lambda)=(1,10)$, $P\equiv1/20$ is a strict supersolution on $[10,\infty)$, yet at $t=1$ the upper bound in \eqref{bar} is less than $0.202<h(1)$. Thus late starting points alone would give a false test.

\begin{CFlemma}{\hyperref[cf:proof:20]{Global solutions from every starting point}}\label{lem:alive}\label{cf:item:20}
\CFhyp{Use the parameter region $\PP$ and the maximum field $M$ of \CFuse{def:alive}{the global profile problem}. Let $(\mu,\Lambda)\in\PP$ and $0\le t_1\le t_\Lambda$. Suppose $P>h$ is $C^1$ on $(t_1,\infty)$ with $P'\ge M(t,P)$ and, if $t_1>0$, $P(t_1+)=\infty$.}
\CFcon The pair is alive, $\bP=\infty$ on $(0,t_1]$ and $\bP\ge P$ on $(t_1,\infty)$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:20}
\CFproofhead{cf:item:20}{Lemma~\ref*{cf:item:20}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:26}
\begingroup
From any $t_0>t_1$ a solution starting in $(h(t_0),P(t_0)]$ stays at or below $P$ and is global. If $0<t_0\le t_1$, every solution starting above $h$ decreases up to $t_1$ because $M<0$ for $t\le t_\Lambda$. It therefore extends a little beyond $t_1$, where it lies below $P$ at some point. Comparison again gives global existence.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\clearpage
\CFwhere{5\enspace / \enspace An analytic obstruction at degree six}
\normaltext
\phantomsection\label{six}
\para{An obstruction for $H^6$.} In Figure~\ref{fig:profile}(b) the last branch stops at $h$. In fact $(\mu,\Lambda)=(1,6)$ is not alive. Here $t=x$. With $h=e^{-x}$ put $u=3-7h$ and $L=9/[7(3+u)]$ on $\log(7/3)\le x\le\log 7$. Then $0\le u\le2$, $L-h=u^2/[7(3+u)]$ and direct substitution gives
\[
 (1-h^2)\bigl(A(x,L)-L'\bigr)=\frac{9u(u^3+u^2-5u+30)}{343(3+u)^3}\ge0 .
\]
A global solution starting above $h=L$ at the left endpoint would stay above $L$. At the right endpoint $L=9/35$ exceeds the barrier $1/4$ in \eqref{bar}. Thus $H^6$ admits no MPF, independently of Theorem~\ref{thm:B}. See Figure~\ref{fig:obstruction}.
\begin{center}\captionsetup{hypcap=false}
\CFfigurealt{A comparison function reaches the obstacle h at the left endpoint.}%
\begin{tikzpicture}[x=1bp,y=1bp,font=\small]
\fill[sky!25] (0,0) rectangle (276,99);
\foreach \b in {.15,.25,.35,.45} \draw[white,thick] (276,{247.5*(\b-.12)})--(0,{247.5*(\b-.12)}) node[left,text=navy,font=\footnotesize] {$0\b$};
\foreach \a in {3,4,5,6,7} \node[below] at ({(3*\a-7)*276/14},0) {$\a$};
\node[below] at (0,0) {$7/3$};
\node at (138,-22) {curvature ratio $b/a$};
\begin{scope}
\clip (0,0) rectangle (276,99);
\fill[gold!55] plot[domain=2.33333:7,samples=90] ({(3*\x-7)*276/14},{247.5*(9/(7*(6-7/\x))-.12)}) -- plot[domain=7:2.33333,samples=90] ({(3*\x-7)*276/14},{247.5*(\x/(5*\x-7)-.12)})--cycle;
\draw[navy!75,densely dotted,very thick] plot[domain=2.33333:7,samples=90] ({(3*\x-7)*276/14},{247.5*(1/\x-.12)});
\draw[sea,very thick] plot[domain=2.33333:7,samples=90] ({(3*\x-7)*276/14},{247.5*(9/(7*(6-7/\x))-.12)});
\draw[rust,thick,dashed] plot[domain=2.33333:7,samples=90] ({(3*\x-7)*276/14},{247.5*(\x/(5*\x-7)-.12)});
\end{scope}
\draw[navy] (0,0) rectangle (276,99);
\draw[fill=gold,navy] (0,76.37) circle[radius=2.5bp];
\node[sea,right] at (6,89) {$L=h=3/7$};
\draw[rust] (72,53)--(100,78) node[above,text=Navy] {upper bound};
\node[navy] at (168,10) {$h$};
\node[sea] at (98,37) {$L$};
\fill[sand] (292,0) rectangle (391,99);
\node at (341.5,85) {At $b/a=7$};
\node[sea,font=\normalsize] at (341.5,63) {$P>L=\frac{9}{35}$};
\node[Navy,font=\normalsize] at (341.5,39) {$P<\frac14$};
\node at (341.5,14) {gap $=\frac1{140}$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Why the sixth power fails.} At the left endpoint the lower comparison function $L$ meets $h$. A global solution must stay above the solid curve and below the dashed one. At the right endpoint these requirements contradict each other by exactly $1/140$.}\label{fig:obstruction}
\end{center}

\lead{The endpoint contradiction in numbers}
At the left endpoint \(h=3/7\) and \(u=0\). Hence \(L=3/7=h\). The cubic factor in the numerator above is positive since \(30-5u\ge20\) and \(u^3+u^2\ge0\). Thus \(L'\le A(x,L)\le M(x,L)\).

At \(x=\log 7\), \(h=1/7\), \(u=2\), and \(Z=Q=4/3\). The upper bound from Lemma~\ref{lem:barrier} becomes
\[
 \frac{Z+1}{2(6-Z)}
 =\frac{7/3}{2(14/3)}=\frac14,\qquad
 L-\frac14=\frac9{35}-\frac14=\frac1{140}.
\]
The gap is positive. Its size explains why a plotted crossing alone is a poor way to establish non-existence.
\vfill\trail{\jump{lem:barrier}{Barrier}\qquad \jump{five}{The fifth power}}

\clearpage
\CFwhere{5\enspace / \enspace The largest profile · Step 1}
\normaltext

\begin{CFlemma}{\hyperref[cf:proof:21]{The largest profile}}\label{lem:largest}\label{cf:item:21}
\CFhyp{Take the scaled profile equation with $M=\max(A,B)$, $t_\Lambda$ the root of $Z(t)=\Lambda$ and $\bP$ the envelope in \eqref{hatP}. Let $(\mu,\Lambda)\in\PP$ be alive.}
\CFcon The envelope has the following properties.
\begin{enumerate}[label=(\alph*)]
\item There is $t_*\in(0,t_\Lambda)$ such that $\bP=\infty$ on $(0,t_*]$ and $\bP<\infty$ on $(t_*,\infty)$. On $(t_*,\infty)$ the function $\bP>h$ solves $\bP'=M(t,\bP)$ and satisfies \eqref{bar}, and $\bP\to\infty$ as $t\downarrow t_*$.
\item $N(\bP)\to0$ as $t\to\infty$, with $N$ from \eqref{N}. So $\bP=\frac{Z+\mu}{2(\Lambda-Z)}(1+o(1))$.
\item Every solution that starts at some $t_0>0$ with $h(t_0)<P(t_0)<\bP(t_0)$ is global, and it remains global if $(\mu,\Lambda)$ is replaced by a sufficiently close element of $\PP$, with the same initial value.
\end{enumerate}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:21}
\CFproofhead{cf:item:21}{Lemma~\ref*{cf:item:21}}
\CFplan{Locate the pole in Steps 1--3. The trapping calculation in Step 4 can be read separately before Step 5.}{%
1 & aliveness, comparison and continuation & \hyperref[cf:step:extremal:96]{The finite envelope}\\
2 & Step 1 and the small-time field & \hyperref[cf:step:extremal:111]{Exclude a pole at zero}\\
3 & Steps 1 and 2 and $Z(t_\Lambda)=\Lambda$ & \hyperref[cf:step:extremal:117]{Locate the pole}\\
4 & the large-time field & \hyperref[cf:step:extremal:142]{Trap small solutions}\\
5 & Steps 1--4 and uniqueness & \hyperref[cf:step:extremal:148]{Separate the extremal orbit}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:96}
\CFstep{1}{The finite envelope}
\begingroup
For $Z\ge\Lambda$ we have $M<0$. Finite forward blow-up therefore occurs where $Z<\Lambda$ and forces $N>0$ before blow-up. Conversely $N>0$ forces blow-up by Lemma~\ref{lem:barrier}. This is an open condition on initial data and parameters, by continuous dependence up to the point where $N>0$. Hence a finite supremum in \eqref{hatP} is attained and satisfies \eqref{bar}. In particular $\bP$ is finite for $t>t_\Lambda$.

The global solution starting at $\bP(t_0)<\infty$ must equal $\bP$ at every later time. Otherwise a slightly larger initial value would still reach that time below the supremum and hence be global. Conversely, continuing this solution to the left above $h$ gives the envelope there too, by uniqueness and comparison. It cannot reach $h$ at a positive left endpoint, since a global solution starting there above $h$ would exceed $\bP(t_0)$ at $t_0$. Thus the interval of finiteness is $(t_*,\infty)$ with $t_*\le t_\Lambda$. If $t_*>0$, any bounded sequence of heights as $t\downarrow t_*$ would give a continuation to $t_*$ by local existence on a common compact rectangle. Its limiting value must exceed $h(t_*)$ by the same comparison. This would extend the envelope past $t_*$. Thus $\bP(t_*+)=\infty$.

In particular, any strict supersolution above $h$ on a half-line lies strictly below the finite envelope there. Comparison gives the weak inequality, and equality would give a larger derivative than $\bP'$ and an immediate crossing.

\clearpage
\CFwhere{5\enspace / \enspace The largest profile · Steps 2 and 3}
\normaltext
\phantomsection\label{pole}

\resumetext{Proof of Lemma~\ref{lem:largest}. We locate the pole \(t_*\) strictly between zero and \(t_\Lambda\), where \(Z(t_\Lambda)=\Lambda\).}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:111}
\CFstep{2}{Exclude a pole at zero}
Suppose $\bP$ is finite on $(0,\infty)$, and let $z=\bP-h>0$. For small $t$ we have $h\ge\frac12$, $\kappa\ge\frac12$, $\kappa/h\ge\frac12$ and $Z\ge2\Lambda$. So
\[
 A+h\le-\tfrac14Z\bP^3+1,\qquad B+h\le-\tfrac12\bP(\bP-h)^2Z\le-\tfrac14Zz^2 .
\]
Since $\bP\ge\frac12$ and $\bP\ge z$, we have $\bP^3\ge\frac1{16}+\frac14z^2$, and for small $t$ we conclude $z'=M+h\le-cZz^2\le-\frac{2c}tz^2$ with some $c>0$. Hence $(1/z)'\ge2c/t$, and $1/z$ would become negative as $t\downarrow0$. This is a contradiction.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:117}
\CFstep{3}{Locate the pole}
Suppose $t_*=t_\Lambda$. Set $y=t-t_\Lambda$, $V(y)=1/\bP(t_\Lambda+y)$ and $z=V/y$. Then $V(0+)=0$ and
\[
 V'\le\kappa(1+V)\left(Z-\frac{\Lambda-Z}{yz}\right).
\]
Write $\kappa_0=\kappa(t_\Lambda)$ and $k=(\Lambda^2-\mu^2)/2$. Since $\Lambda^2>2\mu^2$ and $\kappa_0<1$, $(\kappa_0\Lambda)^2<4\kappa_0 k$. Choose $\alpha_0>\kappa_0\Lambda$ and $0<\beta_0<\kappa_0 k$ with $\alpha_0^2<4\beta_0$. As $(\Lambda-Z)/y\to k$, for small $y>0$ we have $V'\le\alpha_0-\beta_0/z$. Integration gives $z\le\alpha_0$. Yet $yz'=V'-z\le\alpha_0-2\sqrt{\beta_0}<0$ forces $z\to\infty$ as $y\downarrow0$. This proves (a).

\lead{The two logarithmic contradictions}
In Step 2 integrate from \(t\) to a fixed small \(t_0\). The putative positive solution would satisfy
\[
 0<1/z(t)\le 1/z(t_0)-2c\log(t_0/t).
\]
In Step 3 the same integration acts on the new quotient \(z=V/y\). With \(d=2\sqrt{\beta_0}-\alpha_0>0\) it gives
\[
 z(y)\ge z(y_0)+d\log(y_0/y),
\]
incompatible with the uniform upper bound \(\alpha_0\). These inequalities exclude the two possible endpoints separately.
\vfill\trail{\jump{lem:largest}{Statement}\qquad \jump{trap}{Trapping argument}}

\clearpage
\CFwhere{5\enspace / \enspace The largest profile · Steps 4 and 5}
\normaltext
\phantomsection\label{trap}

\resumetext{Proof of Lemma~\ref{lem:largest}. After \(t_\Lambda\) the barrier gives \(N<0\). We distinguish the largest profile from every smaller one by its distance from \(N=0\).}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:142}
\CFstep{4}{Trap small solutions}
For $\gamma\in(0,\frac12]$ let $c_\gamma=(1-\gamma)\frac{Z+\mu}{2(\Lambda-Z)}$. This is the curve $N=-\gamma$. We claim that for every compact set $\mathcal K\subset\PP$ there is $t_\gamma>0$ such that for all parameters in $\mathcal K$ and $t\ge t_\gamma$ we have $h<c_\gamma$ and $M(t,c_\gamma)<c_\gamma'$. For $A$ we use \eqref{Np} with equality. At $N=-\gamma$ its right side is at most
\[
 -\tfrac12\gamma(1-\gamma)(Z+\mu)+(Z-\mu)c_\gamma\le(Z+\mu)\Bigl[-\tfrac12\gamma(1-\gamma)+\frac{1}{t(\Lambda-Z)}\Bigr],
\]
because $\eps\ge1$ and $Z-\mu\le\frac2t$. This is negative for large $t$, so $A(t,c_\gamma)<c_\gamma'$. Moreover $c_\gamma\ge\frac{Z+\mu}{4\Lambda}\ge\frac1{2\Lambda t}$, while $h=e^{-t}$. So $c_\gamma>2h$ and $B(t,c_\gamma)\le-\frac{\Lambda c_\gamma^3}{4h}\le-ce^t/t^3$, which is smaller than $c_\gamma'\geq-C$ for large $t$. This proves the claim. It follows that a solution with $P(t_1)\le c_\gamma(t_1)$ for some $t_1\ge t_\gamma$ satisfies $P<c_\gamma$ for all $t>t_1$. We say that it is \emph{trapped}. Trapped solutions are global.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:148}
\CFstep{5}{Separate the extremal orbit}
Suppose $\bP$ is trapped by $c_\gamma$. Then $\bP(t)<c_{\gamma/2}(t)$ for some $t\ge t_{\gamma/2}$, and solutions starting slightly above $\bP(t)$ are also trapped and global. This contradicts the definition of $\bP$. So for each $\gamma$ we have $-\gamma<N(\bP)<0$ for all large $t$, which is (b). Now let $P$ be a solution with $h(t_0)<P(t_0)<\bP(t_0)$ that is never trapped. Then $N(P)\to0$, too. For large $t$ both solutions satisfy $P'=A$, because $B\le-ce^t/t^3$ along them while $A$ is bounded. If $\bP(t_0)=\infty$, start the comparison at some $t_1>t_*$ close to $t_*$, where $P<\bP$ by the pole. So $\Delta:=\bP-P>0$ satisfies $\Delta'=\partial_PA(t,\widetilde P)\Delta$ with an intermediate value $\widetilde P$, for which also $N(\widetilde P)\to0$. From \eqref{N} one computes
\begin{equation}\label{dA}
 \partial_PA=\frac\kappa2\Bigl[2\mu+P(3\mu-Z)+N(Z+\mu)(2+3P)\Bigr].
\end{equation}
If $\mu>0$, then $Z\to\mu$, and for large $t$ the bracket is at least $\mu$. So $\Delta$ grows exponentially, but $\bP$ is bounded. If $\mu=0$, then $Z=\frac2t$ and $\widetilde P\to0$, so the bracket is $o(1/t)$ and in particular at least $-1/t$ for large $t$, and $\Delta^\prime/\Delta\ge-1/(2t)$ gives $\Delta\ge ct^{-1/2}$. But $\Delta\le\bP\le C/t$ by \eqref{bar}. In both cases we have a contradiction. So $P$ is trapped by some $c_\gamma$. Then $P(t_1)<c_{\gamma/2}(t_1)$ for some $t_1\ge t_{\gamma/2}$, where $t_{\gamma/2}$ is chosen uniformly on a compact neighborhood $\mathcal K$ of $(\mu,\Lambda)$. By continuous dependence on $[t_0,t_1]$ this strict inequality holds for close parameters as well. This is (c).
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{N}{Barrier coordinate}\qquad \jump{lem:largest}{Statement}}

\clearpage
\CFwhere{5\enspace / \enspace Continuity in the parameters}
\normaltext
\para{A uniform estimate near the left endpoint.} Fix $t_2<t_\Lambda$. For all sufficiently close parameter pairs there are common constants $E>2$ and $c_0>0$ such that
\begin{equation}\label{cubic}
 M(t,P)\le-c_0P^3 \qquad(0<t\le t_2,\ P\ge E).
\end{equation}
Indeed $Z(t_2)-\Lambda\ge\lambda_0>0$ uniformly, so $A\le-\lambda_0 P^3/2$. Also $P-h\ge P/2$ gives $B\le-\Lambda P^3/4$.
\begin{CFlemma}{\hyperref[cf:proof:22]{Continuity of the largest profile}}\label{lem:cont}\label{cf:item:22}
\CFhyp{Use the global solutions and upper envelope of \CFuse{def:alive}{Definition~\ref*{def:alive}}. Let $(\mu_j,\Lambda_j)\to(\mu,\Lambda)$ in $\PP$, and let $(\mu,\Lambda)$ be alive.}
\CFcon $(\mu_j,\Lambda_j)$ is alive for large $j$, and $\bP_j\to\bP$ locally uniformly on $(t_*,\infty)$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:22}
\CFproofhead{cf:item:22}{Lemma~\ref*{cf:item:22}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:168}
\begingroup
First fix $t_2\in(t_*,t_\Lambda)$ and the constants in \eqref{cubic}. Choose $P_0>E$ with $(2c_0P_0^2)^{-1}<t_*/2$, then $t_0\in(t_*,t_2)$ with $\bP(t_0)>P_0$. By Lemma~\ref{lem:largest}(c) the solutions through $(t_0,P_0)$ for all large $j$ are global. To the left each increases and $(P^{-2})'\ge2c_0$ by \eqref{cubic}. It therefore blows up in $(t_*/2,t_0)$, which lies to the left of the new $t_{\Lambda_j}$. Lemma~\ref{lem:alive} gives the required property for every start.

Now fix any $t>t_*$. Every initial value strictly between $h(t)$ and $\bP(t)$ remains global by Lemma~\ref{lem:largest}(c). Every value above $\bP(t)$ still leads to $N>0$ by continuous dependence. These two observations give $\bP_j(t)\to\bP(t)$. On a compact interval in $(t_*,\infty)$, apply continuous dependence at its left endpoint to obtain uniform convergence.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\lead{Why the pole stays on the correct side}
Integrating \eqref{cubic} for \(U_0=P^{-2}\) between \(t\) and \(t_0\) yields
\[
  0<U_0(t)\le P_0^{-2}-2c_0(t_0-t).
\]
The right side would already vanish at \(t_0-(2c_0P_0^2)^{-1}>t_*/2\). The constants work for all nearby parameter pairs. This provides a common finite interval in which the backward solutions must become unbounded.
\vfill\trail{\jump{trap}{Stability of smaller starts}\qquad \jump{lem:inf}{Uniform tail estimate}}

\clearpage
\CFwhere{5\enspace / \enspace No late contact · Crossing direction}
\normaltext
Near $t_*$ the largest profile is large, and near infinity it is close to the barrier. The next lemma shows that the reaction bound causes no trouble at infinity. To measure the distance to the reaction bound on the smaller scale $Z-\mu$, put
\begin{equation}\label{T}
 T=\frac{(\Lambda-\mu)P-\mu}{Z-\mu},\qquad P\ge\rx_+\iff T\ge\tfrac12(1+h),\qquad N=\frac{Z-\mu}{Z+\mu}\,(2T-1-2P).
\end{equation}
The identity for $N$ applies where $Z<\Lambda$. There the contraction condition and the barrier read
\[
 \tfrac12+\tfrac12h\ \le\ T\ <\ \tfrac12+P .
\]
From $(\Lambda-Z)P-Z=(Z-\mu)(T-1-P)$ and \eqref{Z} we get along solutions of $P'=A$
\begin{equation}\label{TT}
 T'=\kappa(1+P)\bigl(\mu+T(Z-\mu)\bigr)(T-1-P)+\tfrac12T(Z+\mu).
\end{equation}

\begin{CFlemma}{\hyperref[cf:proof:23]{No obstruction at infinity}}\label{lem:inf}\label{cf:item:23}
\CFhyp{Take the scaled parameter region $\PP$ and the two reaction obstacles of \eqref{rx}.}
\CFcon For every compact set $\mathcal K\subset\PP$ there is $\bar t$ such that $\bP>\rx_+$ and $\bP>\rx_-$ on $[\bar t,\infty)$ for all alive parameters in $\mathcal K$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:23}
\CFproofhead{cf:item:23}{Lemma~\ref*{cf:item:23}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:202}
\CFstep{1}{Direction of crossing}
\begingroup
It suffices to consider $\rx_+$. For $\mu>0$ the statement on $\rx_-$ then follows from Lemma~\ref{lem:first}(b), and for $\mu=0$ we have $\rx_-=\rx_+$.

Consider a solution of $P'=M$ and a point $t$ where $T=T_+:=\frac12(1+h)$. There $\kappa T_+=\frac12$ and $(\Lambda-\mu)P=\mu+T_+(Z-\mu)\ge\frac12(Z+\mu)\ge\frac1t$. So $P\ge\frac1{\Lambda t}$, and for large $t$ we have $M=A$ at this point, as in Step 4 above. By \eqref{TT},
\[
 T'=(1+P)\bigl(\kappa\mu+\tfrac12(Z-\mu)\bigr)(T_+-1-P)+\tfrac12T_+(Z+\mu).
\]
Here $\kappa\mu+\frac12(Z-\mu)\ge\frac12(Z+\mu)(1-h)$ and $T_+-1-P=-(\frac12+P-\frac h2)$. For $h\le\frac14$ this gives
\[
 T'\le\tfrac12(Z+\mu)\Bigl[\tfrac12(1+h)-(1-h)(1+P)\bigl(\tfrac12+P-\tfrac h2\bigr)\Bigr]\le\tfrac12(Z+\mu)(2h-P).
\]
Since $P\ge\frac1{\Lambda t}$, $Z+\mu\ge\frac2t$ and $h=e^{-t}$, there is $\bar t$, uniform on $\mathcal K$, such that for $t\ge\bar t$ the right side is less than $-\frac1{2\Lambda t^2}<-\frac h2=T_+'$. So for $t\ge\bar t$ the function $T-T_+$ can change its sign only from $+$ to $-$.

\vfill\trail{\jump{lem:inf}{Statement}\qquad \jump{infcases}{Two limiting cases}}

\clearpage
\CFwhere{5\enspace / \enspace No late contact · Two limiting cases}
\normaltext
\phantomsection\label{infcases}

\resumetext{Proof of Lemma~\ref{lem:inf}. A late contact would keep \(T\) below \(T_+=(1+h)/2\) afterwards. We rule this out separately for positive and zero \(\mu\).}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:extremal:223}
\CFstep{2}{Exclude contact}
Suppose $\bP(t_1)\le\rx_+(t_1)$ for some $t_1\ge\bar t$. Then $T<T_+$ for all $t>t_1$. We show that this contradicts $N\to0$. For large $t$ we have $\bP'=A$, so \eqref{TT} holds.

\emph{Case $\mu>0$.} By Lemma~\ref{lem:largest}(b), $\bP\to P_\infty:=\frac\mu{\Lambda-\mu}=\frac1{s-1}>0$. We write the right side of \eqref{TT} as $\kappa(1+P)(\Lambda-\mu)P\,(T-1-P)+\frac12T(Z+\mu)$. With $t$ and $P$ fixed this expression is increasing in $T$. Since $T<T_+$, it is at most the value with $T_+$ instead of $T$, which tends to $\mu(1+P_\infty)(-\frac12-P_\infty)+\frac\mu2<0$. So $T\to-\infty$. The coefficient of $T$ tends to $\mu(2+P_\infty)$ and the constant term is negative. Once $T<0$ and $t$ is large, we obtain $T'\le\frac32\mu T$. Since $Z-\mu\ge ce^{-\mu t}$, we get $T(Z-\mu)\to-\infty$ and $(\Lambda-\mu)\bP=\mu+T(Z-\mu)<0$, a contradiction.

\emph{Case $\mu=0$.} Here $Z=\frac2t$, $\Lambda\bP=\frac{2T}t$ and $N=2T-1-2\bP$. By Lemma~\ref{lem:largest}(b), $T\to\frac12$. Formula \eqref{TT} becomes
\[
 T'=\frac Tt\bigl[1-2\kappa(1+\bP)(1+\bP-T)\bigr].
\]
From $T<\frac12(1+h)$ we get $2\kappa(1+\bP)(1+\bP-T)\ge(1-h)(1+\bP)(1+2\bP-h)\ge1+\bP-2h$ for large $t$. Since $\bP\sim1/(\Lambda t)$ and $h=e^{-t}$, we obtain $T'\le-\frac Tt(\bP-2h)\le-\frac c{t^2}$ for large $t$ with some $c>0$. As $T\to\frac12$, integration gives $T(t)\ge\frac12+\frac ct$. But $T(t)<\frac12+\frac12e^{-t}$. This is a contradiction.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\lead{The contradiction when \(\mu=0\)}
Here the comparison boundary differs from \(1/2\) by only \(h/2=e^{-t}/2\). In contrast, integration of \(T'\le-c/t^2\) from \(t\) to infinity gives
\[
  \tfrac12-T(t)\le-\int_t^\infty c u^{-2}\,\dd u=-c/t .
\]
Thus \(T(t)-1/2\ge c/t>e^{-t}/2\) for large \(t\). This contradicts the assumed crossing direction, completing the uniform tail estimate.
\vfill\trail{\jump{T}{Reaction coordinate}\qquad \jump{lem:inf}{Statement}}

\clearpage
\CFwhere{6\enspace / \enspace The global criterion}
\normaltext
\section{The criterion}\label{sec:crit}
\begin{CFproposition}{\hyperref[cf:proof:24]{A necessary and sufficient profile test}}\label{prop:crit}\label{cf:item:24}
\CFhyp{For curvatures $a,b>0$ use $F_{\vs m}^{\vs s}=\vs(a^{\vs m}+b^{\vs m})^{s/m}$ with sign $\vs=\pm1$, order magnitude $m>0$ and degree magnitude $s>\sqrt2$. Put $\mu=1/m$, $\Lambda=s/m$. An alive pair admits a global profile from every scaled time $t>0$. Write $\bP$ for the supremal profile \eqref{hatP}, $t_*$ for its pole and $\rx_\vs$ for the reaction bound \eqref{rx}.}
\CFcon The speed $F_{\vs m}^{\vs s}$ admits an MPF if and only if $(\mu,\Lambda)$ is alive and
\begin{equation}\label{crit}
 \bP\ge\rx_\vs\quad\text{on }(t_*,\infty).
\end{equation}
Every MPF has a profile $P\le\bP$.
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:24}
\CFproofhead{cf:item:24}{Proposition~\ref*{cf:item:24}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:criterion:14}
\CFstep{1}{Necessity}
\begingroup
The profile $P$ of an MPF is $C^1$, satisfies $P>h$, $P'\ge M(t,P)$ and $P\ge\rx_\vs$. By Lemma~\ref{lem:alive} with $t_1=0$, the pair $(\mu,\Lambda)$ is alive and $\bP\ge P\ge\rx_\vs$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:criterion:17}
\CFstep{2}{Sufficiency near the pole}
Use $x=\log(b/a)$ to include finite cones. Evaluate $\bP$ at $t=mx$. Multiplication by $m$ turns the bounds \eqref{A}--\eqref{B} into \eqref{G1}--\eqref{G2}. In this variable write $M=\max\{A,B\}$.
\begin{center}
\noindent\CFfigurealt{The left attachment occupies the interval near zero. The unchanged largest profile is used on the right, with a smooth transition just after its pole.}%
\begin{tikzpicture}[x=1mm,y=1mm,font=\small]
\draw[->,Navy] (0,0)--(134,0) node[right] {$x$};
\fill[Result] (0,4) rectangle (50,16);
\fill[Note] (50,4) rectangle (77,16);
\fill[Navy] (77,4) rectangle (130,16);
\node at (25,10) {new beginning};
\node at (63.5,10) {join};
\node[white] at (103.5,10) {original profile};
\draw[dashed,Blue] (35,17)--(35,0) node[below] {$\ell=t_*/m$};
\node[below] at (0,0) {$0$};
\draw[Navy,thick] (77,0)--(77,3);
\end{tikzpicture}\CFfigureend
\captionsetup{hypcap=false}\captionof{figure}{\textbf{Attaching at a pole.} The envelope is finite only for \(x>\ell\). Join a new profile near zero to the envelope strictly to the right of \(\ell\). Distances are schematic.}\label{fig:join}
\end{center}
Near zero we need a regular test after integration. The join must respect both derivative bounds even where they switch. Keeping the original profile on the right preserves the sharp reaction bound.
\vfill\trail{\jump{join}{Attachment}\qquad \jump{prop:cone}{Finite cones}}

\CFturn
\CFwhere{6\enspace / \enspace Recovering a twice differentiable test}
\normaltext
\phantomsection\label{join}

\resumetext{Proof of Proposition~\ref{prop:crit}, continued. Primes denote derivatives in \(x\), with \(M=\max\{A,B\}\) from \eqref{G1} and \eqref{G2}.}
\emph{Attachment at a left pole.} Suppose $s>1$, $m\in\R$ and $Y'=M(x,Y)$ on $(\ell,X)$, where $0<\ell<X\le\infty$, $Y(\ell+)=\infty$, $Y>h$ and $Y\ge\rx_\vs$. Recall that $Q(x_s)=s$. Necessarily $\ell\le x_s$, since otherwise $A>0$ for large $Y$ near $\ell$. We construct $P$ with $P'\ge M$, $P>h$ and $P\ge\rx_\vs$ on $(0,X)$, leaving $Y$ unchanged away from the pole on its right.

Choose $x_1\downarrow\ell$ along points where $Y'(x_1)<0$, possible by the mean value theorem. The value $Y(x_1)$ can be arbitrarily large. On a sufficiently short interval $[x_2,x_1]$ to the left solve
\[
 P'=\lambda(x) M(x,P),\qquad P(x_1)=Y(x_1),\qquad
 \lambda(x)=\frac{x-x_2}{x_1-x_2}.
\]
By continuity $M<0$ throughout a small rectangle about the initial point. Boundedness of $M$ there keeps $P$ in it if the interval is short enough. Thus $P'\ge M$, the derivative matches at $x_1$ and vanishes at $x_2$. Put $\theta=P(x_2)\ge Y(x_1)$ and extend $P=\theta$ to the left as far as $d=\ell/2$. Since $Q$ increases to the left and $A(x_2,\theta)<0$, also $A(x,\theta)<0$ there. For large $\theta$, $B(x,\theta)<0$ uniformly on this compact interval by \eqref{G2}. Both obstacles are bounded on $[d,x_1]$, so the construction respects them even if $\ell=x_s$.

On $(0,d]$ take $P=\theta\psi$ with $\psi$ a fixed smooth positive interpolation between $P_v$ near zero and $1$ near $d$. Here $P_v$ is \eqref{Pv} with $h=e^{-m x}$, the profile of $v$ for the contracting speed of order $m$, or of its dual for expansion. We have $\psi\ge cQ$, $\abs{\psi'}\le CQ^2$, $Q-s\ge cQ$ and $\rx_\vs\le CQ$. Here $\psi$ is also bounded above by $CQ$ by \eqref{Pv} near zero and compactness elsewhere. Since $h,1/h$ are bounded, $\kappa=1/(1+h)$ stays away from zero. For large $\theta$ we have $P=\theta\psi\ge 2h$, so $P-h\ge P/2$. This gives the two estimates separately,
\[
\begin{aligned}
 A&=\kappa P(1+P)\bigl((s-Q)P-Q\bigr)
    \le -c QP^3,\\
 B&=-mP-\frac{\kappa}{h}P(P-h)\bigl(sP+Q(P-h)\bigr)
    \le C\theta Q-c QP^3.
\end{aligned}
\]
The constants $c,C>0$ may change from line to line and are independent of $\theta$. Since $Q>1$ and $|P'|=\theta|\psi'|\le C\theta Q^2$, increasing $\theta$ if needed gives
\[
 M(x,\theta\psi)\le C\theta Q-c\theta^3Q^4\le-C\theta Q^2\le P'.
\]
Choosing $x_1$ sufficiently close to the pole also gives $P>h$ and $P\ge\rx_\vs$. The joins are $C^1$. To check this, read the construction from left to right. At $d$ the interpolation is constant nearby. At $x_2$ and $x_1$ use $\lambda(x_2)=0$ and $\lambda(x_1)=1$.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textcolor{Navy}{Join} & \textcolor{Navy}{Common value} & \textcolor{Navy}{Common derivative}\\
\midrule
$d=\ell/2$ & $\theta$ & $0$\\
$x_2$ & $\theta$ & $0$\\
$x_1$ & $Y(x_1)$ & $M(x_1,Y(x_1))=Y'(x_1)$\\
\bottomrule
\end{tabular*}
\end{center}
\trail{\jump{fig:join}{Location of the join}\qquad \jump{cf:step:criterion:61}{Recover the test}}

\clearpage
\CFwhere{6\enspace / \enspace Integration and the example at 5.4}
\resumetext{Proof of Proposition~\ref{prop:crit}, continued. Step 2 gives a profile $P$ in $x=\log(b/a)$, with the original envelope on the right and a regular model near zero.}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:criterion:61}
\CFstep{3}{Recover the test}
Apply this construction to $Y=\bP$ in the variable $x$ with $\ell=t_*/m$ and $X=\infty$. Near zero the profile $\theta P_v$ is realized by the smooth symmetric function in Remark~\ref{rem:shiftw} with this value of $\theta$, starting from $v$ or $v^*$. Its degree is $\chi=2\vs(s-1)/\theta$. Keep this function near the diagonal. For $a<b$ extend it as $w=a^\chi e^{\omega(x)}$. At fixed $a$, we have $\dd b/\dd x=b$. Thus $\omega'=bw_b/w=-\chi\eta$. The profile variables in \eqref{uni} give
\[
  \omega'(x)=
   \begin{cases}
     \chi\eps(x) &\text{in contraction},\\
     -\chi(\eps(x)-1) &\text{in expansion},
   \end{cases}
   \qquad \eps(x)=\kappa(x)(1+P(x)).
\]
Choose $x_0>0$ in the interval where the starting test is unchanged. Its value fixes the integration constant,
\[
 \omega(x)=\log w(1,e^{x_0})+\int_{x_0}^x\omega'(u)\,\dd u.
\]
The derivative and value agree with the starting test throughout that interval, so this extension preserves smoothness near $a=b$. Elsewhere $P\in C^1$ gives $\omega\in C^2$. Reflecting across $a=b$ now gives a symmetric $C^2$ function. Lemma~\ref{lem:normal} gives all MPF inequalities. The same recovery works for $X<\infty$ on $\Gamma_{e^X}$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\lead{A concrete exponent in the gap}
For \(F=H^{5.4}\) the bound in Table~\ref{tab:cert} puts \(s=5.4\) strictly below \(s_+(1)\). Here \(m=1\), \(h=e^{-x}\) and \(\kappa=1/(1+e^{-x})\). In particular \(\eps=(1+P)/(1+e^{-x})\). Exponentiating the integral above gives
\[
 w(a,b)=a^\chi w(1,e^{x_0})
 \exp\!\left(\chi\int_{x_0}^{\log(b/a)}
           \frac{1+P(u)}{1+e^{-u}}\,\dd u\right),\qquad a<b.
\]
The factor \(w(1,e^{x_0})\) comes from \(w_\theta\) near the diagonal. This construction allows a reaction term with strict slack, precisely the freedom missing from \(v\).
\vfill\trail{\jump{prop:crit}{Criterion}\qquad \jump{uni}{Profile coordinates}}

\clearpage
\CFwhere{7\enspace / \enspace Strict admissibility}
\normaltext
\section{The shape of the region}\label{sec:proofA}
\noindent On each vertical line in the atlas, where can the blue region begin and end? Three comparisons and a compactness argument determine the answer.

\begin{CFdefinition}{Admissibility}\label{def:admissible}\label{cf:item:25}
\CFdata{For order magnitude $m>0$ and signed degree $\sigma\ne0$, write $s=|\sigma|$, $\vs=\sgn(\sigma)$, $\mu=1/m$ and $\Lambda=s/m$. Allow also $\mu=0$ in $\PP=\{\mu\ge0,\ \Lambda>\sqrt2\,\mu\}$. An alive pair admits a global profile from every scaled time $t>0$. The supremal starting value $\bP(t)$ in \eqref{hatP} is finite precisely for $t>t_*$, where $t_*$ is its pole. With $Z=\mu\coth(\mu t/2)$ for $\mu>0$ and $Z=2/t$ otherwise, the reaction bound \eqref{rx} is}
\[
 \rx_\vs(t)=\frac{\vs\mu+\tfrac12(Z-\vs\mu)(1+e^{-t})}{\Lambda-\vs\mu}.
\]
For $\mu\ge0$ and $\vs=\pm1$ let $\adm_\vs(\mu)$ consist of all $\Lambda$ for which $(\mu,\Lambda)\in\PP$ is alive and $\bP\ge\rx_\vs$ on $(t_*,\infty)$. We call $\Lambda$ \emph{strictly admissible} if $\bP>\rx_\vs$ there. For $m>0$ we call $s$ admissible at $m$ if $s/m\in\adm_\vs(1/m)$, and similarly for strict admissibility. \end{CFdefinition}
For $s>\sqrt2$, Proposition~\ref{prop:crit} identifies admissibility with existence of an MPF for $F_{\vs m}^{\vs s}$.
\begin{CFproposition}{\hyperref[cf:proof:26]{Order, openness, closedness}}\label{prop:openclosed}\label{cf:item:26}
\CFhyp{Use scaled parameters $(\mu,\Lambda)\in\PP$ and admissibility as defined in \CFuse{def:admissible}{Definition~\ref*{def:admissible}}.}
\CFcon \begin{enumerate}[label=(\alph*)]
\item \emph{Degree.} If $\Lambda\in\adm_\vs(\mu)$, then every $\tilde \Lambda<\Lambda$ with $(\mu,\tilde \Lambda)\in\PP$ is strictly admissible.
\item \emph{Order.} If the magnitude $s>\sqrt2$ is admissible for the reflected order $m>0$ and the sign $\vs$, it is strictly admissible for every order $\tilde m>m$ and the same sign.
\item \emph{Direction.} If $\mu>0$ and $\Lambda\in\adm_+(\mu)$, then $\Lambda$ is strictly admissible for $\vs=-1$.
\item \emph{Openness.} If $\Lambda$ is strictly admissible for $\mu$, there is a neighborhood $\mathcal U$ of $(\mu,\Lambda)$ in $\PP$ with $\tilde \Lambda\in\adm_\vs(\tilde \mu)$ for all $(\tilde \mu,\tilde \Lambda)\in\mathcal U$.
\item \emph{Closedness.} If $(\mu_j,\Lambda_j)\to(\mu,\Lambda)$ in $\PP$ and $\Lambda_j\in\adm_\vs(\mu_j)$, then $\Lambda\in\adm_\vs(\mu)$.
\end{enumerate}
\end{CFproposition}

\lead{Why strictness matters}
Contact with the reaction bound still permits an MPF. A strict gap allows a perturbation in the parameters. Parts (a)--(c) produce this gap, part (d) turns it into a neighborhood, and part (e) retains existence at the boundary.

\vfill\trail{\jump{comparisons}{Proof of Proposition~\ref*{prop:openclosed}}\qquad \jump{proof:A}{Proof of A}}

\clearpage
\CFwhere{7\enspace / \enspace Three comparisons and two limit arguments}
\normaltext
\phantomsection\label{comparisons}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:26}
\CFproofhead{cf:item:26}{Proposition~\ref*{cf:item:26}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:30}
\CFstep{1}{Parameter comparisons}
\begingroup
\emph{(a)} Denote the quantities for $\tilde \Lambda$ by a tilde. By Lemma~\ref{lem:shift}, $\theta\bP$ is a strict supersolution on $(t_*,\infty)$ above $h$ and at least $\tilde\rx_\vs$. As $t_*<t_\Lambda<t_{\tilde \Lambda}$, Lemma~\ref{lem:alive} gives global starts everywhere and an infinite envelope up to $t_*$. Wherever the new envelope is finite it strictly exceeds $\theta\bP$ by the comparison in Step~1 of Lemma~\ref{lem:largest}.

\emph{(b)} We use the variable $x$ and \eqref{G1}, \eqref{G2}, \eqref{RR}. Let $P$ be the largest profile for $m$. We show that the same $P$ is a strict supersolution for $\tilde m$. Let $\tilde h=e^{-\tilde mx}<h$ and $\tilde\kappa=\frac1{1+\tilde h}>\kappa$. As in the proof of Lemma~\ref{lem:shift}, $(s-Q)P-Q<0$. So the right side of \eqref{G1} becomes smaller if $\kappa$ is replaced by $\tilde\kappa$. The right side of \eqref{G2} is
\[
 -mP-\frac{P(P-h)}{h(1+h)}\bigl(sP+Q(P-h)\bigr),
\]
and it becomes smaller, too. The right side of \eqref{RR}, $\vs+\frac12(Q-\vs)(1+h)$, also decreases strictly. And $P>h>\tilde h$. The old profile has its pole at $x=t_*/m<x_s$. In the new coordinate this point lies at $\tilde m t_*/m<\tilde m x_s$. Apply Lemma~\ref{lem:alive} as in (a).

\emph{(c)} The largest profile does not depend on $\vs$. So this is Lemma~\ref{lem:first}(b).

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:41}
\CFstep{2}{Interior stability}
\emph{(d)} Let $(\mu_j,\Lambda_j)\to(\mu,\Lambda)$ with a strictly admissible limit. By Lemma~\ref{lem:cont} the pairs are alive for large $j$ and $\bP_j\to\bP$ locally uniformly on $(t_*,\infty)$. Lemma~\ref{lem:inf} gives $\bP_j>\rx_{\vs,j}$ on $[\bar t,\infty)$ for a common $\bar t$.

Fix $t_2\in(t_*,t_\Lambda)$ and enlarge $\bar t$ past $t_2$. The constants $E,c_0$ in \eqref{cubic} can be chosen uniformly for $t\le t_2$ and all large $j$. Also $\rx_{\vs,j}\le C_1$ on $[t_*/2,t_2]$. Choose $t_1\in(t_*,t_2)$ near enough to the pole that $E_1=\bP(t_1)/2>\max\{E,C_1\}$ and $1/(2c_0E_1^2)<t_*/2$. On $[t_1,\bar t]$ the strict gap now persists by compactness, with $\bP_j(t_1)>E_1$. To the left, $\bP_j$ increases as $t$ decreases and $(\bP_j^{-2})'\ge2c_0$. Thus the pole occurs before we reach $t_*/2$ and $\bP_j>C_1$ up to the pole.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:43}
\CFstep{3}{Boundary stability}
\emph{(e)} Fix $t_0$ with $\rx_\vs(t_0)>h(t_0)$. For large $j$ the solution starting at $\rx_{\vs,j}(t_0)$ is global since $h(t_0)<\rx_{\vs,j}(t_0)\le\bP_j(t_0)$, including equality at the upper end by Lemma~\ref{lem:largest}(a). The limiting solution through $\rx_\vs(t_0)$ is global too. Otherwise it reaches $N>0$ in finite time, and continuous dependence gives the same contradiction for large $j$. Since $\rx_\vs>h$ near zero, restricting such solutions gives global solutions from every starting point. Thus the limit pair is alive, and $\bP\ge\rx_\vs$ holds both where $\rx_\vs>h$ and, trivially, where $\rx_\vs\le h$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{prop:openclosed}{Five assertions}\qquad \jump{lem:inf}{Tail estimate}}

\clearpage
\CFwhere{7\enspace / \enspace Proof of Theorem A}
\normaltext
\phantomsection\label{proof:A}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:1}
\CFproofhead{cf:item:1}{Theorem~\ref*{cf:item:1}}
\CFplan{At finite positive reflected order the parameter comparisons give the two curves. To compare their slopes, put $\mu=1/m$ and take the limit at $\mu=0$. Parts (a)--(e) below refer to Proposition~\ref{prop:openclosed}.}{%
1 & the reaction bound and the explicit tests & \hyperref[cf:step:classification:52]{Axis and excluded orders}\\
2 & Step 1 and the order and closure proposition & \hyperref[cf:step:classification:54]{Thresholds}\\
3 & Step 2 and strict admissibility & \hyperref[cf:step:classification:60]{Strict comparisons}\\
4 & the scaled problem at $\mu=0$ & \hyperref[cf:step:classification:62]{Limiting scale}\\
5 & Steps 2--4 and open and closed parameter tests & \hyperref[cf:step:classification:64]{Continuity}\\
6 & Steps 4 and 5 and comparison in $\mu$ & \hyperref[cf:step:classification:66]{Strict lower line}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:52}
\CFstep{1}{Axis and excluded orders}
For $0<s\le1$ there is no MPF in contraction by Lemma~\ref{lem:first}(a), whereas in expansion Proposition~\ref{prop:explicit}(b),(c) gives one for every order. Now let $s>1$ and $m=\vs\,\xi$. For $m<0$ there is no MPF, and for $m=0$ there is none if $s>2$, by Corollary~\ref{cor:nec}. For $m=0$, $1<s\le2$ there is one by Proposition~\ref{prop:explicit}(a).

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:54}
\CFstep{2}{Thresholds}
Let $m>0$ and $\mu=1/m$. By Proposition~\ref{prop:explicit}(a) an MPF exists for $1<s\le2$, so $2\mu\in\adm_\vs(\mu)$. By Corollary~\ref{cor:nec} the set $\adm_\vs(\mu)$ is bounded. By (a) and (e) it has a largest element $\Lambda_\vs(\mu)$, and every smaller $\Lambda$ in the parameter set is admissible. We put
\[
 s_\vs(m)=m\Lambda_\vs(1/m)\quad(m>0),\qquad s_\vs(0)=2\qquad(\vs=\pm1).
\]
This gives the table in Theorem~\ref{thm:A} and $s_\vs(m)<\Aa(m)$. Since $s=2$ is admissible for the order $m/2$, it is strictly admissible for $m$ by (b), and (d) gives $s_\vs(m)>2$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:60}
\CFstep{3}{Strict comparisons}
Let $\tilde m>m>0$. By (b), $s_\vs(m)$ is strictly admissible for $\tilde m$. By (d) a slightly larger value is admissible there too. Thus $s_\vs(\tilde m)>s_\vs(m)$ for either sign. In the same way (c) and (d) give $s_-(m)>s_+(m)$.

\vfill\trail{\jump{prop:openclosed}{Comparisons}\qquad \jump{cf:step:classification:62}{Limiting scale}}
\clearpage
\CFwhere{7\enspace / \enspace Proof of Theorem A · The common slope}
\resumetext{Proof of Theorem~\ref{thm:A}, continued. The variables $\mu=1/m$ and $\Lambda=s/m$ turn the large-order limit into a problem at $\mu=0$.}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:62}
\CFstep{4}{Limiting scale}
By Proposition~\ref{prop:explicit}(a) we have $1+2\mu\in\adm_\vs(\mu)$ for $0<\mu\le1$. So (e) gives $1\in\adm_\vs(0)$. The proof of Corollary~\ref{cor:nec} for $\mu=0$ gives the bound $\Lambda<\frac2t+\frac1te^t$ for all $t>0$. So $\Lambda_\vs(0):=\max\adm_\vs(0)\ge1$ exists. Since $\rx_+=\rx_-$ for $\mu=0$, we have $\Lambda_+(0)=\Lambda_-(0)=:\Lambda_\infty$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:64}
\CFstep{5}{Continuity}
Take $\mu_j\to\mu\ge0$. At $t=1$ the barrier \eqref{bar} and $h<\bP$ give
\[
 \Lambda_\vs(\mu_j)< Z_{\mu_j}(1)+\tfrac{e}{2}(Z_{\mu_j}(1)+\mu_j).
\]
Indeed, if $\Lambda_\vs(\mu_j)\le Z_{\mu_j}(1)$ the estimate already holds. Thus the critical values stay bounded. Every subsequential limit $L$ satisfies $L>\sqrt2\mu$, by the lower bound $2\mu_j$ when $\mu>0$ and $1+2\mu_j$ near zero. Closedness in Proposition~\ref{prop:openclosed}(e) gives $L\le\Lambda_\vs(\mu)$.

Conversely, fix $\sqrt2\mu<\Lambda<\Lambda_\vs(\mu)$. By (a) this value is strictly admissible and by (d) it remains admissible for large $j$. Letting $\Lambda$ increase to $\Lambda_\vs(\mu)$ proves the reverse inequality for the lower limit. Hence $\Lambda_\vs$ is continuous. In the original variables this yields continuity for $m>0$ and
\[
 s_\vs(m)/m=\Lambda_\vs(1/m)\longrightarrow\Lambda_\infty\qquad (m\to\infty).
\]
At the other end use $2<s_\vs(m)<\Aa(m)$ and take $x=m^{-1/2}$ in \eqref{Am} to obtain $\Aa(m)\to2$ as $m\downarrow0$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:66}
\CFstep{6}{Strict lower line}
Let $\mu>0$ and let $P$ be the largest profile for $\mu=0$, $\Lambda=\Lambda_\infty$. We compare with the parameters $(\mu,\Lambda_\infty)$, $\vs=-1$. If this pair is not in $\PP$, then $\Lambda_\infty\le\sqrt2\mu<2\mu<\Lambda_-(\mu)$, and we are done. Since $Z_\mu>Z_0$, the right sides of \eqref{A} and \eqref{B} for $\mu$ are strictly smaller than for $\mu=0$. So $P$ is a strict supersolution. We know $\Lambda_\infty P\ge\frac12Z_0(1+h)$. From \eqref{Z} we have $Z_\mu-Z_0<\mu$, and with $P>h$ we get
\[
 (\Lambda_\infty+\mu)P\ge\tfrac12Z_0(1+h)+\mu P>\tfrac12(Z_\mu-\mu)(1+h)+\mu h=-\mu+\tfrac12(Z_\mu+\mu)(1+h).
\]
So $P>\rx_-$. Since $Z_\mu>Z_0$, the old pole precedes the new $t_{\Lambda_\infty}$. By Lemma~\ref{lem:alive} and strict comparison, $\Lambda_\infty$ is strictly admissible for $\mu$ and $\vs=-1$, and (d) gives $\Lambda_-(\mu)>\Lambda_\infty$.\hfill$\square$

\vfill\trail{\jump{thm:A}{Theorem A}\qquad \jump{cor:contact}{Contact}}

\clearpage
\CFwhere{7\enspace / \enspace Rigidity and the fifth power}
\normaltext
\begin{CFcorollary}{\hyperref[cf:proof:27]{Contact and rigidity}}\label{cor:contact}\label{cf:item:27}
\CFhyp{Use the profile envelope and the reaction bound \eqref{rx}. Let $m>0$ and fix a sign $\vs$. At the critical magnitude $s=s_\vs(m)$ the signed degree is $\sigma=\vs s_\vs(m)$.}
\CFcon There is $x_c>0$ with $\bP=\rx_\vs$ at $x_c$. Every MPF for the critical speed has the profile $\bP$ on $[x_c,\infty)$. So on $\{b\ge e^{x_c}a\}$ it is unique up to positive powers and positive constant factors.
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:27}
\CFproofhead{cf:item:27}{Corollary~\ref*{cf:item:27}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:80}
\begingroup
Without contact, Proposition~\ref{prop:openclosed}(d) would allow a larger degree. At any contact $x_c$ the inequalities $\rx_\vs\le P\le\bP$ force $P(x_c)=\bP(x_c)$. Forward comparison gives $P\ge\bP$ from there on, hence equality. For two tests of degrees $\chi_1,\chi_2$, \eqref{uni} now gives $(\log w_2)'=(\chi_2/\chi_1)(\log w_1)'$ at $a=1$. Integration and homogeneity yield $w_2=Cw_1^{\chi_2/\chi_1}$ throughout the stated cone, with $C>0$ and $\chi_2/\chi_1>0$.
\unskip\nobreak\hfill\(\square\)\par\endgroup
At contact the differentiable gap has an interior minimum, so $\rx_\vs^\prime(x_c)=M(x_c,\rx_\vs(x_c))$ in $x$ coordinates. For $H^{s_+(1)}$ the numerical contact ratio is $e^{x_c}\approx1.541$ (Figure~\ref{fig:profile}). Contact at a finite ratio also settles the conjecture from Part~I.

\begin{CFcorollary}{\hyperref[cf:proof:28]{The conjecture in Part I}}\label{cor:conjecture}\label{cf:item:28}
\CFhyp{Use the critical magnitude $s_+(m)$ of \CFuse{thm:A}{Theorem A} at positive order $m$.}
\CFcon For every $m>0$ the speed $F_m^{s_+(m)}$ admits an MPF, but none with $C_w\equiv0$. For $m\ge1$ an MPF can be chosen to satisfy (5). Thus the conjecture of \cite[Section~6]{Fr} fails for every order $m\ge1$.
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:28}
\CFproofhead{cf:item:28}{Corollary~\ref*{cf:item:28}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:classification:88}
\begingroup
Existence follows from Theorem~\ref{thm:A}. If $C_w\equiv0$, equality in \eqref{RR} gives $P=\rx_+$ everywhere. By Corollary~\ref{cor:contact} this forces $\bP=\rx_+$ on $[x_c,\infty)$, contrary to Lemma~\ref{lem:inf}. For $m\ge1$, Theorem~\ref{thm:C}, proved next without using this corollary, supplies (5).
\unskip\nobreak\hfill\(\square\)\par\endgroup

\phantomsection\label{five}
\para{Back to the line $\xi=1$.} We can now answer the opening question without a computer. The function $v$ for $H^5$ is due to Schulze and Schn\"urer \cite{Sz2}. Here is a short check in our notation. For $\xi=1$, $\sigma=5$ we have $4(1-r)(P_v-r)=(1-2r)^2+r^2>0$. Multiply the right side minus the left side in each of \eqref{V1} and \eqref{V2} by $8(1-r)^2(1+r^2)$. The results are $J(r)$ and $r^6J(1/r)$, respectively, where
\[
 J(r)=(r^3-5r+2)^2+(3r^2-6r+1)^2+2(1-r)^4(1+r^2).
\]
Both are positive for $0<r<1$. See also \CFprog{5}. Thus $v$ is an MPF, and since $C_v\equiv0$, Corollary~\ref{cor:conjecture} rules out $5$ as the critical degree. At $6$ the obstruction in Section~\ref{sec:extremal} rules out every MPF. Since the endpoint is attained, Theorem~\ref{thm:A} yields
\[
                    5<s_+(1)<6 .
\]
Theorem~\ref{thm:B} locates this same threshold to within $10^{-7}$.

\vfill\trail{\jump{six}{Obstruction at six}\qquad \jump{tab:cert}{Narrower bounds}}

\clearpage
\CFwhere{8\enspace / \enspace The earlier definition}
\normaltext
\section{Condition (5)}\label{sec:five}
\noindent A fractional power of $a/b$ obstructs condition (5). In expansion we can remove it below the expansion threshold.

\begin{CFdefinition}{Condition (5) as used in the proof in Part I}\label{def:old}\label{cf:item:29}
\CFdata{Let $w$ be a candidate maximum-principle function of the positive principal curvatures $a,b$. Write $x=\log(b/a)$, $r=a/b$. Subscripts mean partial derivatives at fixed other curvature. The degree $\sigma$ of the speed is positive in contraction and negative in expansion.}
Evaluate $\alpha=-w_a/w_b$ and $\alpha_a$ at $(a,b)=(r,1)$ as $r=e^{-x}\downarrow0$. Part~I denotes this ratio by $\rho$. For constants $c>0$ and $d\in\R$ the alternatives are
\begin{align*}
 \text{(i)}\ &\alpha=c,\quad\alpha_a=0,\qquad
 \text{(ii)}\ \alpha=\frac c{r}+o(r^{-1}),\quad\alpha_a=-\frac c{r^2}+o(r^{-1}),\\
 \text{(iii)}\ &\alpha=\frac{c+dr}{r^2}+o(r^{-1}),\quad\alpha_a=-\frac{2c+dr}{r^3}+o(r^{-1}).
\end{align*}
Contraction allows (i) or (ii), expansion (ii) or (iii). In (iii) we use $r^3$ in the denominator of $\alpha_a$, as in the proof of \cite[Theorem~5.8, p.~25]{Fr} and in \cite[Definition~8.2, p.~31]{Diss}. The printed $r^2$ in \cite[Definition~4.2]{Fr} is incompatible with the leading term $c/r^2$ of $\alpha$.
\end{CFdefinition}

Figure~\ref{fig:cond} illustrates how differently this condition acts in the two directions.
\begin{center}\captionsetup{hypcap=false}
\CFfigurealt{Condition five removes the entire contracting interval at order one half and one expanding endpoint at order minus one half.}%
\begin{tikzpicture}[x=1bp,y=1bp,font=\small]
\foreach \xo/\crit/\left in {0/121.673/32,220/125.208/0}{
\begin{scope}[xshift=\xo bp]
\node[right,inner sep=0pt,font=\sffamily\bfseries\small,navy] at (0,77) {\ifnum\xo=0 Contraction at $\xi=1/2$\else Expansion at $\xi=-1/2$\fi};
\node[right,inner sep=0pt] at (0,53) {(1)--(4)};
\node[right,inner sep=0pt] at (0,31) {with (5)};
\foreach \y in {53,31}\draw[navy!30] (60,\y)--(188,\y);
\draw[sea,line width=3bp] (60+\left,53)--(60+\crit,53);
\draw[draw=navy,fill=white,thick] (60+\left,53) circle[radius=3.3bp];
\draw[navy,fill=gold,thick] (60+\crit,53) circle[radius=3.3bp];
\ifnum\xo=0\node[rust,fill=white] at (124,31) {empty};
\else
\draw[sea,line width=3bp] (60,31)--(60+\crit,31);
\foreach \x in {60,185.208} \draw[draw=navy,fill=white,thick] (\x,31) circle[radius=3.3bp];
\fi
\foreach \j in {0,...,4} \node[font=\footnotesize] at (60+32*\j,16) {$\j$};
\node at (124,2) {\ifnum\xo=0$s=\sigma$\else$s=-\sigma$\fi};
\end{scope}}
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{An interval or a single endpoint.} The two changes in Theorem~\ref{thm:C} for $\xi=\pm1/2$. Solid dots include the endpoint. Open circles denote excluded endpoints. The right endpoints are $s_+(1/2)$ and $s_-(1/2)$ (Table~\ref{tab:cert}).}\label{fig:cond}
\end{center}

\phantomsection\label{note:printed}
\lead{What if one reads the printed denominator literally?}
Keeping $r^2$ in the derivative in (iii) would force $\alpha_a(r,1)=O(r^{-2})$. Integration from $r$ to a fixed small radius would give $\alpha(r,1)=O(r^{-1})$, contradicting $r^2\alpha(r,1)\to c>0$. Thus this reading eliminates (iii) altogether.

There is exactly one further loss in the atlas under that reading. For $(\xi,\sigma)=(0,-2)$, one has $h=1$. The barrier \eqref{bar} in $x$ gives, for $0<r<1/3$,
\[
 1<P<\frac{1}{1-3r},\qquad \frac{1}{r\alpha}=\frac{P-1}{1+P}\longrightarrow0 .
\]
The identity follows from \eqref{y}. Hence (ii) is impossible for this speed. With the corrected (iii), $(1/a-1/b)^2$ works. All other expanding cases retained by Theorem~\ref{thm:C} have witnesses satisfying (ii), as shown on page~\pageref{fivecases}.

\vfill\trail{\jump{thm:C}{Theorem C}\qquad \jump{proof:C}{Proof}}

\clearpage
\CFwhere{8\enspace / \enspace A constant tail in expansion}
\normaltext
Let $y=r\alpha>0$. Under duality $y$ goes to $1/y$. Indeed, $y=(1+\eta)/\eta$ and \eqref{uni} give
\begin{equation}\label{y}
 y^\vs=1-\frac1\eps=\frac{P-h}{1+P},\qquad \eps=\frac{1+P}{1+h}.
\end{equation}
In (ii), $y\to c$. For $z=(y-c)/r=\alpha-c/r$, the derivative condition at $b=1$ gives $r z_r=r(\alpha_a+c/r^2)=o(1)$. Integrating $|z_r|\le 1/r$ near zero gives
\begin{equation}\label{ylog}
 y=c+O\bigl(r\log(1/r)\bigr).
\end{equation}
Conversely, a $C^1$ extension of $y$ to $r=0$ with $y(0)>0$ suffices for (ii), since then $y_r$ and $(y-y(0))/r$ have the same limit.

\begin{CFlemma}{\hyperref[cf:proof:30]{A constant tail in expansion}}\label{lem:constanttail}\label{cf:item:30}
\CFhyp{Write $\eps$ for the reflected logarithmic derivative in \eqref{uni}.}
\CFcon For $\xi=-m$, $0<m<1$ and $1<s<s_-(m)$, the speed $F_{-m}^{-s}$ admits an MPF with $\eps$ constant for all sufficiently large $x$.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:30}
\CFproofhead{cf:item:30}{Lemma~\ref*{cf:item:30}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:condition-five:60}
\begingroup
Choose $\max\{2,s\}<s_0<s_-(m)$, possible by Theorem~\ref{thm:A}. Take the MPF $w_0$ of degree $\chi_0$ for $\sigma=-s_0$ constructed in Proposition~\ref{prop:crit}, with profile $P_0$ equal to the largest profile for large $x$. We use $x$ throughout. Set $\theta=s_0/s>1$ and $P=\theta P_0$ as in Remark~\ref{rem:shiftw}. This choice keeps $sP=s_0P_0$ fixed.

We check the inequalities at $\sigma=-s$. In \eqref{G1} the factor $f=(s_0-Q)P_0-Q$ is negative by \eqref{bar} and becomes $f-(\theta-1)QP_0$. Thus $A(x,P)/\theta$ is strictly smaller than the old right side. The same holds for $B(x,P)/\theta$ in \eqref{G2} since $sP=s_0P_0$ and $P-h>P_0-h>0$. In \eqref{RR} we have $(s+1)P>(s_0+1)P_0$.

By Lemma~\ref{lem:largest}(b), $P_0\to1/(s_0-1)$, and $P_0'\to0$ since eventually $P_0'=A(x,P_0)$ at $\sigma=-s_0$. Thus
\[
 P\to L:=\frac{\theta}{s_0-1}\in\Bigl(0,\frac1{s-1}\Bigr),\qquad P'\to0,\qquad \eps\to 1+L .
\]
To make $\eps$ constant, put $P_c=(1+h)(1+L)-1$. Both $P_c$ and $P$ tend to $L$ with derivative tending to zero. For $x\to\infty$ and $u\to L$ we have
\[
 A(x,u)\to L(1+L)((s-1)L-1)<0,\qquad B(x,u)\to-\infty,\qquad h,\rx_-\to0 .
\]
Take a smooth cutoff $0\le\phi\le1$ equal to $0$ on $(-\infty,0]$ and $1$ on $[1,\infty)$. Replace $P$ by
$\widetilde P=P+\phi(x-X)(P_c-P)$. On $[X,\infty)$ the quantities $\widetilde P-L$ and $\widetilde P'$ tend uniformly to zero as $X\to\infty$, since $\phi'$ is bounded. Hence for large $X$ all inequalities hold there and $\eps>1+L/2$ throughout the transition. In the reconstruction of Proposition~\ref{prop:crit}, keep $(w_0)_\theta$ up to $X$ and its degree $\chi_0/\theta$ throughout. Then $\eps=1+L$ for $x\ge X+1$.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{uni}{Profile variables}\qquad \jump{proof:C}{Two exclusions}}

\clearpage
\CFwhere{8\enspace / \enspace Proof of Theorem C · Exclusions}
\normaltext
\phantomsection\label{proof:C}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:3}
\CFproofhead{cf:item:3}{Theorem~\ref*{cf:item:3}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:condition-five:83}
\CFstep{1}{Exclude two regimes}
\begingroup
Fix $0<m<1$. In contraction take $s>1$ and in expansion take $s=s_-(m)$. For all sufficiently small $r$, any MPF would satisfy
\[
 P_\infty:=\frac1{s-1}\le\frac{1+rh}{(s-1)(1-r)}=\rx_+\le P<\frac1{s-1-(s+1)r}.
\]
The upper bound is \eqref{bar} in $x$. In contraction $\rx_+\le P$ is \eqref{RR}. At the expanding endpoint, Corollary~\ref{cor:contact} forces $P=\bP$ for large $x$, so Lemma~\ref{lem:inf} gives $\rx_+\le P$ there as well. Hence $P-P_\infty=O(r)$. With $h=r^m$, \eqref{y} gives the exact identity
\[
 y^\vs=\frac1s-\frac{s-1}s\,r^m+\frac{(P-P_\infty)(1+h)}{(1+P)(1+P_\infty)}.
\]
The last term is $O(r)$. In expansion this is an identity for $1/y$. Thus $y\to s^{-\vs}\in(0,\infty)$, excluding (i) and (iii). Under (ii), \eqref{ylog} and smoothness of inversion at a positive limit give $y^\vs-1/s=O(r\log(1/r))=o(r^m)$. This contradicts the nonzero coefficient $-(s-1)/s$.

\lead{The obstruction in one ratio}
Dividing the size of the forced fractional power by the error allowed in \eqref{ylog} gives
\[
  \frac{r^m}{r\log(1/r)}
  =\frac{e^{(1-m)x}}{x}\longrightarrow\infty
  \qquad(0<m<1,\ x\to\infty).
\]
Its coefficient \(-(s-1)/s\) is nonzero. Taking a reciprocal at a positive finite limit preserves the order of the discrepancy. In contraction the reaction bound applies to every candidate. In expansion, rigidity forces the same behavior at the endpoint. Below that endpoint the construction of Lemma~\ref{lem:constanttail} avoids it.

\vfill\trail{\jump{thm:C}{Two changes}\qquad \jump{fivecases}{Remaining cases}}

\clearpage
\CFwhere{8\enspace / \enspace Proof of Theorem C · Constructions}
\normaltext
\phantomsection\label{fivecases}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:condition-five:109}
\CFstep{2}{Cover the complement}
The table lists the constructions within the existence region of Theorem~\ref{thm:A}. In the paired rows we use the first entry for contraction and the second for expansion.
\begin{center}\small\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllc@{}}
\toprule
Order $m$ & Magnitude $s$ & Function or profile & Case\\
\midrule
All $m$ & $0<s\le1$ in expansion & $u$ if $m\le1$, $W$ otherwise & (ii)\\
$m=0$ & $1<s<2$ & $v$, $v^*$ & (ii)\\
$m=0$ & $s=2$ & $(a-b)^2$, $(1/a-1/b)^2$ & (i), (iii)\\
$m\ge1$ & $1<s\le2$ & $v$, $v^*$ & (ii)\\
$m\ge1$ & $s>2$ & $\bP$ for large $x$ (Prop.~\ref{prop:crit}) & (ii)\\
$0<m<1$ & $1<s<s_-(m)$ in expansion & Lemma~\ref{lem:constanttail} & (ii)\\
\bottomrule
\end{tabular*}
\end{center}
For $u,W$ in Proposition~\ref{prop:explicit}, $\eta=Q-\tfrac12$ and $\eta=Q/(2(s+1))$, respectively. Thus $y=(1+\eta)/\eta$ is smooth at $r=0$ with positive limit. At $m=0$ and $1<s<2$, both $v$ and $v^*$ give $\eps=(s/2+ r/(1- r))/(s-1)$ with $\eps(0)>1$. At $m=0$ and $s=2$ the two functions give $\alpha=1$ and $\alpha=r^{-2}$, respectively. Lemma~\ref{lem:constanttail} gives (ii) directly by \eqref{y}.

For $m\ge1$, $h=r^m$ is $C^1$ at zero. If $1<s\le2$, Proposition~\ref{prop:explicit}(a) gives $v$ and $v^*$ with the common profile $P_v=(1+r h)/((s-1)(1- r))$. Hence $y$ is $C^1$ at zero, with $y(0)=s^{-\vs}$ in both directions.

For $m\ge1$ and $s>2$ use Proposition~\ref{prop:crit}. On its extremal tail write
$T=((s-1)\bP-1)/(Q-1)$ in the variable $x$. By Lemma~\ref{lem:inf} and \eqref{bar}, $\tfrac12<T<\tfrac12+\bP$ for large $x$. Since $\bP\to P_\infty=1/(s-1)$ and eventually $\bP^\prime=A$, multiplying \eqref{TT} by $m$ and using $m\mu=1$ gives
\[
 T_x=(2+P_\infty)(T-T_\infty)+o(1),\qquad T_\infty=\frac{(1+P_\infty)^2}{2+P_\infty}=\frac{s^2}{(s-1)(2s-1)}.
\]
Multiplying by $e^{-(2+P_\infty)x}$ and integrating to infinity gives $T\to T_\infty$ by boundedness, hence $T_x\to0$. Since $\bP=(1+2r T/(1- r))/(s-1)$ and $r T_r=-T_x$, we obtain $\bP_r\to2T_\infty/(s-1)$. Thus $y$ is again $C^1$ at zero with the same positive limits, proving (ii).
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{thm:C}{Theorem C}\qquad \jump{lem:constanttail}{Constant tail}}

\clearpage
\CFwhere{9\enspace / \enspace Proof of Theorem B · Upper bounds}
\normaltext
\section{Certified sharp exponents}\label{sec:cert}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:2}
\CFproofhead{cf:item:2}{Theorem~\ref*{cf:item:2}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:bounds:5}
\CFstep{1}{Upper comparison}
A lower certificate ensures the existence of a global profile. An upper certificate excludes every candidate by backward comparison.

We use $x$ and $h=e^{-mx}$ in \eqref{G1}--\eqref{RR}, with $M=\max\{A,B\}$ in this variable. For $U=P^{-2}$ put $\Phi_1(x,U)=-2A/P^3$ and $\Phi_2(x,U)=-2B/P^3$. Then $P^\prime\ge M$ means $U^\prime\le\min\{\Phi_1,\Phi_2\}$. For each order $m$ and sign $\vs$ in Table~\ref{tab:cert}, denote the two numerical bounds by $\underline s$ and $\overline s$. We prove $\underline s<s_\vs(m)<\overline s$.

\para{Non-existence for $s=\overline s$.} We use a positive piecewise $C^1$ function $\overline P$ on $[x_{\mathrm{test}},X]$ with $\overline P'<M$ on each piece, only upward jumps when moving to the left, and
\[
 \overline P(X)>\frac{Q+1}{2(s-Q)}\Big|_{x=X},\qquad\overline P(x_{\mathrm{test}})<\rx_\vs(x_{\mathrm{test}}).
\]
Any MPF profile would satisfy $P(X)<\overline P(X)$ by \eqref{bar}. Backward comparison then gives $P(x_{\mathrm{test}})<\overline P(x_{\mathrm{test}})<\rx_\vs(x_{\mathrm{test}})$, a contradiction. This argument does not assume the pair is alive.

\lead{Why the inequalities reverse}
For positive \(P\), differentiation of \(U=P^{-2}\) gives
\[
 U'=-2P^{-3}P',\qquad
 P'\ge\max\{A,B\}\iff U'\le\min\{\Phi_1,\Phi_2\}.
\]
Thus for the upper certificate \(\overline P'\le M\) it suffices to check \(U'\ge\Phi_i\) for one branch \(i\) at each point. To prove \(\underline P'\ge M\) for the lower certificate we need \(U'\le\Phi_i\) for both branches.

\scopebox{Example at order one}{For \(H^s\) the upper test uses \(s=5.4956157\). The contradiction occurs near \(x=0.432352\). This is one evaluation point chosen to exclude the upper degree. The contact location of the critical solution in Figure~\ref{fig:profile} is a separate numerical observation.}

\vfill\trail{\jump{tab:cert}{Table 1}\qquad \jump{lower}{Lower certificates}}

\clearpage
\CFwhere{9\enspace / \enspace Proof of Theorem B · Lower bounds}
\normaltext
\phantomsection\label{lower}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:bounds:31}
\CFstep{2}{Lower comparison}
The lower function $\underline P$ consists of three parts.
\begin{itemize}
\item \emph{Right part, $x\ge X$.} We take $\underline P=\frac{1+T_0(Q-1)}{s-1}$ with a constant $T_0$ between $\frac12$ and $T_\infty=s^2/((s-1)(2s-1))$. By \eqref{TT} and \eqref{G2} it satisfies $\underline P'\ge M$ and $\underline P>\rx_+$, provided $\underline P>h$ and
\[
 \kappa(1+\underline P)(s-1)\underline P(T_0-1-\underline P)+\tfrac12T_0(Q+1)\le0,\quad \tfrac{T_0(Q^2-1)}{2(s-1)}\le m\underline P,\quad\tfrac12(1+h)<T_0 .
\]
Since $\underline P>h$, Lemma~\ref{lem:first}(b) also gives $\underline P>\rx_-$. The same right-hand piece therefore works for both signs. With $r=e^{-x}\in[0,e^{-X}]$ we check the three inequalities on a small box around $r=0$.
\item \emph{Middle part, $[x_L,X]$.} A piecewise polynomial for $U$ with $\underline P'>M$, $\underline P>\max\{h,\rx_\vs\}$ and only upward jumps of $\underline P$ in the direction of increasing $x$.
\item \emph{Left part, $(0,x_L]$.} We verify $\rx_\vs'>M(x,\rx_\vs)$ throughout. For every sufficiently small $x_0>0$ we have $\rx_\vs(x_0)>h(x_0)$. The solution starting at $\rx_\vs(x_0)$ stays above $h$ and below $\rx_\vs$ up to $x_L$, where it is below $\underline P$. Hence it is global by comparison with the middle and right parts.
\end{itemize}
Restriction gives global starts everywhere. In addition, at each $x\ge x_L$ we may start at $\underline P(x)$ itself. The solution stays above $h$ and below the remaining pieces by forward comparison, including the upward jump allowed at $X$. Thus $\bP\ge\underline P>\rx_\vs$ on $[x_L,\infty)$. On the finite part of the envelope to the left every zero of $\bP-\rx_\vs$ would have negative derivative, impossible since the difference is positive at $x_L$ if finite there. This proves strict admissibility. Proposition~\ref{prop:openclosed}(d) now gives the strict lower bound in Table~\ref{tab:cert}.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:bounds:43}
\CFstep{3}{Certify both sides}
Appendix~\ref{app:cert} specifies the interval tests, including the two unbounded ends and the jumps between pieces. The stored certificates in \texttt{anc/pieces/} pass these tests for all ten pairs in Table~\ref{tab:cert}. This computer-assisted step assumes the correctness of the checker and of its arithmetic.\hfill\(\square\)

\lead{Why the inequalities in the table are strict}
Admissibility alone at \(\underline s\) would give only \(\underline s\le s_\delta(m)\). The strict gap proved above permits a slightly larger degree. At the other end, non-existence at \(\overline s\) excludes equality because Theorem~\ref{thm:A} includes its endpoints.
\vfill\trail{\jump{thm:B}{Theorem B}\qquad \jump{app:cert}{Checks and reproduction}}

\clearpage
\CFwhere{9\enspace / \enspace Numerical scales and offsets}
\normaltext
\begin{center}\captionsetup{hypcap=false}\CFfigurealt{The boundaries at three scales, with numerical large-order slopes and their separation.}%
\includegraphics[width=.94\linewidth]{fig_far.pdf}\CFfigureend
\captionof{figure}{\textbf{The atlas at three scales.} (a) On the scale $\abs\xi\le100$ the map looks almost symmetric about the origin. The dashed line is $\sigma=\Lambda_\infty\xi$. (b) The offsets from this line at $m=100$ are about $2.087$ and $2.468$. (c) The strip $\abs\xi\le12$, $\abs\sigma\le3.2$ near the axis. The open circle excludes $(0,1)$. The plotted curves are numerical, with $\Lambda_\infty\approx3.383110$. \CFprog{13}}\label{fig:far}\end{center}

\para{Numerical observations.} The figures use floating-point integration and bisection. The pale curve in Figure~\ref{fig:map} instead comes from solving \eqref{V1}--\eqref{V2} for $P_v-h$ at fixed $x$, then minimizing the resulting upper degree in $x$. For $m=\frac12,1,2$ it gives about $3.664,5.174,8.144$. In scaled variables the limiting problem gives $\Lambda_\infty\approx3.38311038$. The offsets in Figure~\ref{fig:far}(b) continue as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
$m$ & 50 & 100 & 200 & 400 & 800\\\midrule
$s_+(m)-\Lambda_\infty m$ & 2.0875 & 2.0869 & 2.0865 & 2.0864 & 2.0863\\
$s_-(m)-\Lambda_\infty m$ & 2.4592 & 2.4680 & 2.4727 & 2.4751 & 2.4763\\\bottomrule
\end{tabular}
\end{center}

At \(m=800\) the offsets are about \(2.09\) and \(2.48\). These values describe the finite calculation only. The analytic conclusion in \eqref{slope} concerns the ratios \(s_\pm(m)/m\).

\clearpage
\CFwhere{9\enspace / \enspace Separating the two obstructions}
\normaltext
\para{Two ways the test can fail.} Why do $(1,5.6)$ and $(-1,-5.6)$ have different colors? Take any $s_+(1)<s\le s_-(1)$ in Figure~\ref{fig:opening}. The expanding speed $-(H/K)^s$ still admits an MPF. Its profile stays above $h$ and satisfies both gradient inequalities for the contracting speed $H^s$ as well. Only the reaction bound rules out an MPF for $H^s$. At $s=6$ even the common gradient inequalities have no global profile above $h$ (Section~\ref{sec:extremal}).

\para{The common gradient threshold.} Let $D=\{s\ge3:(\mu,\Lambda)=(1,s)\text{ is alive}\}$. This set contains $s_-(1)$ by Proposition~\ref{prop:crit} for the expanding speed and is relatively open in $[3,\infty)$ by Lemma~\ref{lem:cont}. It is also downward closed within this interval. Indeed, given $s\in D$ and $3\le \tilde s<s$, apply Lemma~\ref{lem:shift} to $\bP$ on its finite interval. The multiple $(s-1)\bP/(\tilde s-1)$ is a supersolution of both gradient inequalities at $\tilde s$. Its pole precedes $x_s<x_{\tilde s}$, so Lemma~\ref{lem:alive} gives $\tilde s\in D$. This uses only the gradient part of the comparison.

The obstruction at $6$ persists for nearby values of $s$. Start $Y'=M(x,Y)$ at $x_{\mathrm{ref}}=\log(7/3)$ with $Y(x_{\mathrm{ref}})=h(x_{\mathrm{ref}})$. At $s=6$, comparison with $L$ in Section~\ref{sec:extremal} gives $Y\ge L$ up to $\log 7$ or earlier blow-up. In either case $N(Y)>0$ at some finite point of existence with $Q<6$, since $L(\log 7)>1/4$ and $Q(x_{\mathrm{ref}})<6$. This strict inequality persists at the same point for all nearby $s$ by continuous dependence. Any global solution starting above $h(x_{\mathrm{ref}})$ would lie above $Y$ there, contradicting Lemma~\ref{lem:barrier}. Hence
\[
 D=[3,s_\nabla),\qquad s_-(1)<s_\nabla<6 .
\]
To estimate $s_\nabla$, take $s>3$. Direct subtraction gives
\[
 A-B=\frac{P^2}{h}\left((s+1)P-\frac{4h}{1-h}\right),\qquad
 x_0(s)=\log\frac{s+1}{s-3}.
\]
Here $x_0(6)=x_{\mathrm{ref}}$. For $x_0=x_0(s)$, $h=e^{-x}$ solves $P'=M$ up to $x_0$, while to the right of $x_0$ we have $M=A$ for $P\ge h$. If a global solution starts above $h$ at $x_0$, take any earlier $x_1>0$. By continuous dependence along $h$ on $[x_1,x_0]$, a solution starting just above $h(x_1)$ reaches $x_0$ below that global solution. Comparison then makes it global as well. Following the $A$-branch backwards from large $x$ and looking for contact with $h$ at $x_0$ suggests a transition near $s=5.867$. This estimate has no certified error bound. The calculation in \texttt{anc/gradient\_only.py} varies both the mesh and the terminal data.

\vfill\trail{\jump{six}{Obstruction at six}\qquad \jump{fig:opening}{The reflected pair}}

\clearpage
\CFwhere{10\enspace / \enspace The reach of a local test}
\normaltext
\section{The reach}\label{sec:reach}
\noindent The first map records existence. To draw the second, we need to know how far a profile can be continued when the test is restricted to a cone.

\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:7}
\CFproofhead{cf:item:7}{Proposition~\ref*{cf:item:7}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:reach:7}
\CFstep{1}{Construct on a cone}
Let $F$ be any speed with the standing assumption and $s=\abs\sigma>1$. By duality \eqref{dual} the profile of a function does not change if we pass from $F$ to $F^*$. We may therefore start with the contracting member, $\sigma=s$. Consider $v=F^2(a-b)^2/(ab)^2$ and
\[
 w_\theta=v\,F^{-\frac{2(s-1)}s(1-1/\theta)},\qquad\theta\ge1 .
\]
This function is symmetric, smooth, positive off the diagonal and homogeneous of degree $\frac{2(s-1)}\theta>0$. As in Remark~\ref{rem:shiftw} its profile is $\theta P_v$, where $P_v=\rx_+$ by equality in \eqref{RR}. Let $1<R<e^{x_s}$ and $X=\log R$. For $x\le X$ we have $Q\ge\coth\frac X2=\frac{R+1}{R-1}>s$, so $Q-s\ge\lambda_0 Q$ for some $\lambda_0>0$. The functions $\kappa$, $h$, $1/h$ and $h'/h$ are bounded on $(0,X]$, and $cQ\le P_v\le CQ$, $\abs{P_v'}\le CQ^2$. Hence for $P=\theta P_v$
\[
 A\le-\kappa\lambda_0 QP^3\le-c\,\theta^3Q^4,\qquad B\le C\theta Q-c\,\theta^3Q^4,\qquad P'\ge-C\theta Q^2 .
\]
For large $\theta$ this gives \eqref{G1}, \eqref{G2} and $P>h$ on $(0,X]$, and \eqref{RR} holds for both signs since its right side is at most $CQ$. So $w_\theta$ is an MPF for $F$ on $\Gamma_R$, and $w_\theta^*$ is one for $F^*$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:reach:17}
\CFstep{2}{Other regimes}
Part (b) follows from Lemma~\ref{lem:first}(a) and Theorem~\ref{thm:A}. Restriction gives one implication in (c). For the converse it remains to consider $s>1$. Suppose $P_j$ are MPF profiles on $(0,X_j)$ with $X_j\to\infty$. At each $x_0$ with $\rx_\vs(x_0)>h(x_0)$ start the equation $Y'=M(x,Y)$ at $Y(x_0)=\rx_\vs(x_0)$. For every $X_j>x_0$ this solution stays above $h$ and at most $P_j$ up to $X_j$ by comparison. It is therefore global.

Such $x_0$ occur arbitrarily close to zero. The bound \eqref{bar} at infinity excludes $m<0$ and also $m=0$ with $s>2$, exactly as in Corollary~\ref{cor:nec}. For $m\ge0$ and $1<s\le2$ use Proposition~\ref{prop:explicit}(a). Otherwise $m>0$ and $s>2$. Restriction of the global solutions just constructed gives every starting point, and $\bP\ge\rx_\vs$ wherever $\rx_\vs>h$. Elsewhere the inequality is automatic. Proposition~\ref{prop:crit} gives a global MPF.\hfill$\square$

\begin{CFremark}{Andrews and preservation of the cone}\label{rem:pinching}\label{cf:item:31}
\CFhyp{Take a strictly convex surface with principal curvatures $0<a\le b$ and a speed of degree $\sigma>1$ satisfying the standing assumption.}
\CFcon Proposition~\ref{prop:reach}(a) uses the constant
\[
 e^{x_s}=\frac{\sigma+1}{\sigma-1}=1+\frac{2}{\sigma-1}
\]
of Andrews \cite[Theorem~3 and the construction that follows]{ASurf}. Up to this ratio the maximal curvature ratio is non-increasing and the rescaled surfaces become round. For every larger ratio Andrews gives initial surfaces on which the maximum increases. An MPF on a wider cone can yield a convergence argument only with additional control that keeps the evolving surface in the cone.
\end{CFremark}

\vfill\trail{\jump{prop:reach}{Proposition~\ref*{prop:reach}}\qquad \jump{prop:cone}{Cone criterion}}

\CFturn
\CFwhere{10\enspace / \enspace A necessary and sufficient test on a cone}
\normaltext
\begin{CFproposition}{\hyperref[cf:proof:32]{Criterion on a cone}}\label{prop:cone}\label{cf:item:32}
\CFhyp{Fix $s>1$, $\vs=\pm1$, $m\in\R$ and $X=\log R>x_s=\log((s+1)/(s-1))$. For $x=\log(b/a)>0$ set $h=e^{-mx}$, $\kappa=1/(1+h)$, $Q=\coth(x/2)$ and $M=\max(A,B)$ from \eqref{G1}--\eqref{G2}. Put $\rx_\vs=[Q(1+h)+\vs(1-h)]/[2(s-\vs)]$.}
\CFcon There is a unique maximal positive branch $Y'=M(x,Y)$ on $(\ell,X)$ with $Y(X-)=\infty$. The speed $F_{\vs m}^{\vs s}$ in \eqref{hoelder} admits an MPF on the cone of ratios below $R$ if and only if
\begin{equation}\label{conecrit}
 Y(x)\ge L(x):=\max\{h(x),\rx_\vs(x)\}\qquad(\ell<x<X).
\end{equation}
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:32}
\CFproofhead{cf:item:32}{Proposition~\ref*{cf:item:32}}
\par\phantomsection\label{cf:step:reach:40}
\CFstep{1}{Start at the right pole}
Near $X$, $s>Q$ and the leading cubic coefficients of $A$ and $B$ have opposite signs. Thus $M=A>0$ for large $Y$. Use $z=1/Y$ as independent variable. The equation
\[
  \frac{\dd x}{\dd z}=\frac{z}{\kappa(x)(1+z)[Q(x)-s+Q(x)z]},\qquad x(0)=X
\]
is smooth near $(0,X)$ and gives a strictly decreasing $x(z)$ for small $z>0$. Inversion gives the unique branch, since any such branch has this same inverse. Continue to the left. The field $M$ is locally Lipschitz in $Y$ for $x>0$, with $M(x,0)=0$. If $\ell>0$, a bounded sequence of heights approaching $\ell$ would give continuation by uniform local existence and uniqueness. Thus $Y(\ell+)=\infty$ in that case.

\par\phantomsection\label{cf:step:reach:47}
\CFstep{2}{A comparison valid for larger starting heights}
If $Z'=M(x,Z)$ and $Z(x_0)>Y(x_0)$, uniqueness keeps $Z>Y$ to the right. If it existed up to $X$, we would have $Z(X-)=\infty$, contradicting uniqueness of the branch in Step~1. Its right endpoint is therefore strictly less than $X$.

For an MPF profile $P$, Lemma~\ref{lem:normal} gives $P'\ge M(x,P)$ and $P\ge L$. If $P(x_0)>Y(x_0)$, start $Z$ at $P(x_0)$. On each compact common interval to the right,
\[
   ((Z-P)_+)'\le C(Z-P)_+ \quad\text{a.e.},
\]
where $C$ is a local Lipschitz bound on the strip between the graphs. Hence $Z\le P$ even with equal initial values (Appendix~\ref{detail}, Step~1). The bound $0<Y<Z\le P$ allows continuation through any endpoint before $X$, a contradiction. Thus $Y\ge P\ge L$.

\par\phantomsection\label{cf:step:reach:49}
\CFstep{3}{Recover the strict derivative signs}
Assume \eqref{conecrit}. If $\ell=0$, then $Y\ge\rx_\vs\ge c/x$ near zero. For $U=Y^{-2}$, $z=\sqrt U$,
\[
 U'=\min\left\{2\kappa(1+z)(Q-s+Qz),\
 2mU+\frac{2\kappa}{h}(1-hz)\bigl(s+Q(1-hz)\bigr)\right\}.
\]
Both entries divided by $Q$ tend to one. Integrating $U'\ge Q/2$ from $x$ to a fixed small $d$ contradicts $U(x)>0$ as $x\downarrow0$. Thus $\ell>0$. Since $B(x,h)=h'$, the gap satisfies $(Y-h)'\ge-C(Y-h)$ on each compact subinterval. For $\ell<u<x<X$ this gives
\[
  Y(x)-h(x)\ge e^{-C(x-u)}(Y(u)-h(u))>0
\]
when $u$ is near the left pole. Also $\ell\le x_s$, since $\ell>x_s$ would force $Y^\prime\ge A>0$ just to the right of the left pole. The attachment on p.~\pageref{join} and integration on p.~\pageref{cf:step:criterion:61} give the required $C^2$ test.\done

\clearpage
\CFwhere{10\enspace / \enspace The largest open cone}
\normaltext
\subhead{Is the supremum attained?}
One comparison suffices even if each smaller cone uses a different test.

\begin{CFcorollary}{\hyperref[reachproof]{Strict lower bound and attainment on the open cone}}\label{cor:attain}
\CFhyp{Let $F(a,b)$ be smooth and symmetric for $a,b>0$, homogeneous of degree $\sigma$ with $s=|\sigma|>1$ and $F_a,F_b>0$. For $R>1$ put $\Gamma_R=\{(a,b)\in(0,\infty)^2:\max(a,b)<R\min(a,b)\}$. Apply Definition~\ref{def:mpf} on $\Gamma_R$.}
\CFcon \textbf{(a)} $F$ admits an MPF on $\Gamma_R$ for some $R>(s+1)/(s-1)$.

\textbf{(b)} Let $F=\sgn(\sigma)f_\xi^\sigma$, $\xi\in\R$, where $f_\xi=(a^\xi+b^\xi)^{1/\xi}$ if $\xi\ne0$ and $f_0=\sqrt{ab}$. If the supremum $R_*=\Rr(\xi,\sigma)$ of admissible ratios is finite, $F$ admits an MPF on~$\Gamma_{R_*}$.
\end{CFcorollary}

\phantomsection\label{reachproof}\CFproofhead{cor:attain}{Corollary~\ref*{cor:attain}}
\lead{(a) The quadratic term at the threshold}
Write $G$ for the contracting member of \eqref{dual}. As on p.~\pageref{cf:step:reach:7}, take
\[
  w_\theta=G^{2-2(s-1)(1-1/\theta)/s}\frac{(a-b)^2}{(ab)^2}.
\]
It has degree $2(s-1)/\theta$ and profile $\theta P_v$. Set $\kappa=bG_b/(sG)$, $h=(1-\kappa)/\kappa$. On $0<x\le x_s$, $Q\ge s$. Smoothness and ellipticity bound $\kappa,h$ away from zero and bound $h,|h'/h|$ above. Since $Q'=-(Q^2-1)/2$,
\[
 P_v=\frac{1+(Q-1)/(2\kappa)}{s-1},\qquad cQ\le P_v\le CQ,\qquad |P_v'|\le CQ^2 .
\]
Take $P=\theta P_v\ge2h$ with $\theta$ large. Even where $Q=s$, the term $-Q$ inside the brackets of \eqref{G1} survives. Using $P-h\ge P/2$ in \eqref{G2} gives
\[
 A\le-\kappa QP(1+P)\le-c\theta^2Q^3,\quad
 B\le C\theta Q-c\theta^3Q^4,\quad P'\ge-C\theta Q^2.
\]
The constants are independent of $\theta$. Since $\rx_\pm\le CQ$, one fixed $\theta$ gives strict inequalities for both gradients and both reactions on $(0,x_s]$. Continuity at $x_s$ extends them and $P>h$ a short distance farther. The same test and its reflection therefore work beyond $e^{x_s}$.

\lead{(b) Keep the initial value fixed}
By (a), $X_*=\log R_*>x_s$. Take the branch $Y$ of Proposition~\ref{prop:cone} for $X=X_*$, $\vs=\sgn\sigma$, $m=\vs\xi$. If \eqref{conecrit} fails at $x_0\in(\ell,X_*)$, solve
\[
 Z'=M(x,Z),\qquad Z(x_0)=L(x_0)>Y(x_0).
\]
Its right endpoint $b_0$ satisfies $b_0<X_*$ by Proposition~\ref{prop:cone}, Step~2. By the supremum property and restriction, choose an admissible $R$ with $b_0<\log R<X_*$. Its profile has $P(x_0)\ge L(x_0)$, so $0<Y<Z\le P$ up to $b_0$. Since $P$ is bounded on $[x_0,b_0]$, $Z$ extends past $b_0$, a contradiction. Thus \eqref{conecrit} holds. Proposition~\ref{prop:cone} gives one test on the entire open cone.\done

\scopebox{The sixth power}{Appendix~\ref{app:reach} proves $9.807294354<\Rr(1,6)<9.807294355$. Part (b) asserts neither a test at the boundary nor preservation of the cone by the flow.}
\vfill\trail{\jump{prop:cone}{Cone criterion}\qquad \jump{app:reach}{Sixth power}\qquad\jump{fig:world}{Reach map}}

\clearpage
\CFwhere{10\enspace / \enspace The entire parameter plane}
\compacttext
\para{The numerical reach.} For $s>1$ start at $X=x_s$, where Corollary~\ref{cor:attain} guarantees existence. For $X>x_s$ integrate backward from $U(X)=0$ and test \eqref{conecrit}. Restriction to smaller cones permits bisection in $X$. Figures~\ref{fig:relief} and~\ref{fig:world} use floating-point integration on a finite mesh. The color scale saturates at $e^{14}$ and the blue region is drawn separately using Theorem~\ref{thm:A}. The grid is illustrative. Appendix~\ref{app:reach} separately certifies the value for $H^6$ to within $10^{-9}$.

\begin{center}\captionsetup{hypcap=false}\CFfigurealt{A compactified plot of the whole parameter plane. Dark blue indicates infinite reach.}%
\includegraphics[width=.94\linewidth]{fig_world.pdf}\CFfigureend
\captionof{figure}{\textbf{The reach across the whole atlas.} Both axes are compressed to display all orders and nonzero degrees. The horizontal coordinate is $\xi/(2+\abs\xi)$. The vertical coordinate is $0.12\sigma$ for $s\le1$ and $\vs(0.12+0.88(s-1)/(s+3))$ for $s>1$. Colors and level lines as in Figure~\ref{fig:relief}, here with levels $1.25,1.5,2,3,5,10$. Diamonds mark three points from Theorem~\ref{thm:B} on the two critical curves. Both curves grow linearly by \eqref{slope}. Beyond $|\xi|=100$ the drawing extrapolates with the slope and offsets of Figure~\ref{fig:far} at $m=100$. Towards the left edge above the axis, and the right edge below it, the computed reach approaches the explicit lower bound $(s+1)/(s-1)$ of Proposition~\ref{prop:reach}(a). \CFprog{10} \CFprog{11}}\label{fig:world}\end{center}

\clearpage
\CFwhere{10\enspace / \enspace The interval between five and six}
\normaltext
\phantomsection\label{answer}

\phantomsection\addcontentsline{toc}{section}{The interval between five and six}
\heading{The interval between five and six}
\begin{mainresult}{Which powers of \(H\) admit a test?}
For \(5<s<6\), a maximum-principle function for \(H^s\) exists precisely when \(s\le s_+(1)\). The endpoint itself is admissible under both definitions. Its location satisfies
\[
              5.4956156<s_+(1)<5.4956157 .
\]
\end{mainresult}
The first inequality leaves room above \(5.4\), where all vanishing tests fail. The second excludes \(5.6\), although the reflected expansion still admits a test there. At \(6\) even the gradient inequalities together with \(P>h\) obstruct a global profile. Corollary~\ref{cor:attain} gives a test for $H^6$ on its largest open cone of finite ratios.

The threshold separates two answers to the existence problem posed in my dissertation. A degree on the admissible side gives round convergence for every smooth closed connected strictly convex initial surface in \(\mathbb R^3\). A degree on the other side rules out an MPF on the full positive cone. That exclusion alone carries no conclusion about the limiting shape.

\phantomsection\label{credits}\section*{Author contributions}\addcontentsline{toc}{section}{Author contributions}
Martin Franzen posed the questions and directed the revisions. The dissertation \cite{Diss} and Part~I \cite{Fr} provide the original problem and definition. Figure~\ref{map:history} and Table~\ref{tab:history} identify earlier constructions and the authors responsible for them. The proof of Corollary~\ref{cor:flow} identifies the geometric results used in each direction.

\CFai\label{sec:origin}
\para{Status of the checks.} ChatGPT assisted with Corollary~\ref{cor:attain}, the proof revisions, the ten certificate pairs and both enclosures in Appendix~\ref{app:reach}, including their code. The review reports were generated by a language model. The proofs await human review.

\clearpage
\CFwhere{Appendix A\enspace / \enspace The sign calculation}
\normaltext
\appendix
\section{Differentiating along a level direction}\label{app:signs}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:8}
\CFproofhead{cf:item:8}{Lemma~\ref*{cf:item:8}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:6}
\begingroup
We derive the three inequalities directly from Definition~\ref{def:mpf}. We have $aw_a+bw_b=\chi w$, $a^2F_a+b^2F_b=\sigma F(a(1-q)+bq)$ and $a^2w_a+b^2w_b=\chi w(a(1+\eta)-b\eta)$. So \eqref{CEG} and \eqref{Q} give
\[
 C_w=-\chi Fw\,(b-a)\bigl[(1-\sigma)\eta-\sigma q-\tfrac12(Q-1)\bigr].
\]
For the second derivatives note that $\alpha=\frac ba\cdot\frac{1+\eta}\eta$ and move along the line $z\mapsto(a,b)+za(1,\alpha)$. On it $x(z)=x+\log(1+(1+\frac1\eta)z)-\log(1+z)$, so $x_z=\frac1\eta$ and $x_{zz}=-\frac2\eta-\frac1{\eta^2}$ at $z=0$. Write $\log w=\chi\log a+\omega(x)$ with $\omega'=-\chi\eta$, and $\log\abs F=\sigma\log a+\varphi(x)$ with $\varphi'=\sigma q$. For a nonzero function \(f\) of constant sign along the line put \(L=\log|f|\). Then \(f_{zz}/f=L_{zz}+L_z^2\). At zero,
\[
\begin{aligned}
(\log w)_z&=\chi-\chi\eta/\eta=0,\\
(\log w)_{zz}&=-\chi-\chi\eta'/\eta^2+
 \chi\eta(2/\eta+1/\eta^2),\\
(\log|F|)_z&=\sigma+\sigma q/\eta,\\
(\log|F|)_{zz}&=-\sigma+\sigma q'/\eta^2-
  \sigma q(2/\eta+1/\eta^2).
\end{aligned}
\]
Since \(f_{zz}=a^2D_\alpha^2 f\) at zero, substitution gives
\[
 a^2D_\alpha^2 w=\frac{\chi w}{\eta^2}\bigl[\eta(1+\eta)-\eta'\bigr],\qquad
 a^2D_\alpha^2 F=\frac{\sigma F}{\eta^2}\bigl[(\sigma-1)(\eta+q)^2+q'-q(1-q)\bigr],
\]
and $B_\times=\sigma\chi Fw\,\frac{\eta+q}{ab(b-a)}$. Inserting this into \eqref{CEG} and collecting terms with \eqref{Q} we obtain
\[
 a^3\eta^2E_w=\sigma\chi Fw\,\Ee,\qquad a^2b\,\eta^2\alpha^2G_w=-\sigma\chi Fw\,\Gg .
\]
Since $\chi F>0$, this gives \eqref{log4}. A symbolic check is recorded in \CFprog{3}.
\unskip\nobreak\hfill\(\square\)\par\endgroup

\vfill\trail{\jump{lem:log}{Return to Lemma 2.1}\qquad \jump{CEG}{Original coefficients}}

\clearpage
\CFwhere{Appendix B\enspace / \enspace Expansion at small degrees}
\normaltext

\section{Two expanding tests at small degrees}\label{app:exp}
\resumetext{Proof of Proposition~\ref{prop:explicit}(b) and (c). Set \(\sigma=-s\) and \(m=-\xi\). By Lemma~\ref{lem:log}, the two required signs are \(\Ee\ge0\) and \(\Gg\le0\).}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:app:exp}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:41}
\emph{(b)} We use Lemma~\ref{lem:log} with $\sigma=-s$. Here $\chi=-1$, $\eta=Q-\frac12>0$, $\eta'=-\frac12(Q^2-1)$, and the reaction inequality $(1+s)\eta+sq\ge\frac12(Q-1)$ is clear. We have to show $\Ee\ge0$ and $\Gg\le0$. Put $D=\eta+q$. Since $s\le1$,
\[
 Q(1+\eta)-sD\ge Q(Q+\tfrac12)-D=(1-q)+(Q-1)(Q+\tfrac12)\ge1-q .
\]
Since $q'=-mq(1-q)\ge-q(1-q)$, we obtain
\[
 \Ee\ge(1-q)\bigl[-(Q+\tfrac12)q-\tfrac12(Q^2-1)+(Q+\tfrac12)(Q-\tfrac12+q)\bigr]=(1-q)\bigl[\tfrac12Q^2+\tfrac14\bigr]>0 .
\]
The condition $\Gg\le0$ reads $\eta q'+\frac12q(Q^2-1)\le\eta D(sD+Q\eta)$, and the right side is at least $\eta^2QD$. If $m\ge0$, then $q'\le0$ and $q\le\frac12$, and $\eta^2QD\ge(Q-\frac12)^3Q>\frac14(Q^2-1)$. Indeed, for \(z=Q-1>0\),
\[
 (Q-\tfrac12)^3Q-\tfrac14(Q^2-1)
 =z^4+\tfrac52z^3+2z^2+\tfrac38z+\tfrac18>0.
\]
 If $m<0$, then $q'\le(-m)e^{mx}\le\frac1{ex}\le\frac Q{2e}<\frac Q5$ because $Q\ge2/x$. Moreover $q\ge\frac12$, so $D\ge Q$. With $J_0=Q\eta=Q(Q-\frac12)$ we have $Q\le2J_0$, so $\frac12(Q^2-1)=\frac12J_0+\frac14Q-\frac12\le J_0-\frac12$. Hence
\[
 \eta^2QD-\eta q'-\tfrac12q(Q^2-1)\ge J_0^2-\tfrac15J_0-J_0+\tfrac12>0 ,
\]
since the discriminant $\frac{36}{25}-2$ is negative.

\emph{(c)} Put $c=s+1$. With $a_+=\frac{a+b}2$, $a_-=\frac{b-a}2$ we have $W=4a_-^2(a_+^2-a_-^2)^{-1}(a_+-\abs{a_-})^{-2c}$, which is $C^2$ across $a_-=0$. The degree is $\chi=-2c$ and $\eta=\frac Q{2c}$, $\eta'=-\frac{Q^2-1}{4c}$. The reaction inequality is clear. For $\Gg\le0$ note $q'<0$, $D=\eta+q>q$ and $sD+Q\eta>(s+Q)\eta$, so
\[
 \eta q'-q\eta'<\frac{q(Q^2-1)}{4c}\le\frac{qQ^2(s+Q)}{4c^2}=q\eta^2(s+Q)<\eta D(sD+Q\eta).
\]
For $\Ee\ge0$ put $h=e^{-mx}$, $g=1/Q\in(0,1)$, $d_1=sg$, $d_2=mg$ and $Y_0=1+2cg$. Then $q=h/(1+h)$, $q'=-mq(1-q)$, and a computation gives
\[
 \Ee=\frac{(1-q)Y_0}{8c^3g^4}\Bigl[1+g+(g+d_1)\Bigl(g^2+\frac{1-g^2}{Y_0}\Bigr)+hY_0^2(1-d_1)-(d_2-d_1)\frac{h(Y_0-1)^2}{1+h}\Bigr].
\]
Here $d_1\le1$ and $z:=d_2-d_1\ge0$. From $x=2\operatorname{artanh}g\ge2g$ we get $h\le e^{-2d_2}$. Since $Y_0-1=2(g+d_1)\le2(1+d_1)$, the magnitude of the last term is at most
$4ze^{-2z}\,(1+d_1)^2e^{-2d_1}\le\frac2e<1$. So $\Ee>0$.

\vfill\trail{\jump{prop:explicit}{Return to Proposition 4.1}\qquad \jump{lem:log}{Gradient signs}}

\clearpage
\CFwhere{Appendix C\enspace / \enspace Reproducing the ten pairs}
\normaltext

\section{Checking the interval certificates}\label{app:cert}
\resumetext{Verification step for Theorem~\ref{thm:B}. Here \(U=P^{-2}\), \(h=e^{-mx}\) and primes denote derivatives in \(x\). The interval checks are independent of the plotting mesh.}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:app:cert}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:79}
The files in \texttt{anc/pieces/} store degree-12 polynomials for $U$ on adjacent subintervals ending at $X=16$. The candidates come from a perturbed equation $U'=\min(\Phi_1,\Phi_2)\mp10^{-10}$. Only the following checks enter the proof. The program verifies coverage, positivity of $U$, jump directions and endpoint comparisons. For existence it checks $U'<\Phi_i$ for both $i$ and $U\max\{h,\rx_\vs\}^2<1$. For non-existence it suffices to check $U'>\Phi_i$ for one specified $i$ on each piece and $U\rx_\vs^2>1$ at one point.

For either smooth residual $D_i=\Phi_i-U'$ let $I=z_0+J$ be a cell with midpoint $z_0$ and $J$ centered at zero. Taylor's theorem gives the interval enclosure
\[
 D_i(I)\subseteq\sum_{k=0}^{10}\frac{D_i^{(k)}(z_0)}{k!}J^k+
                     \frac{D_i^{(11)}(I)}{11!}J^{11},
\]
where the superscripts mean differentiation in $z$ and the prime on $U$ is in $x$. We bisect inconclusive cells. This calculation never differentiates a minimum across a change of branch. On the left we divide by $Q^4$ and enclose $1/Q$ from zero through $\tanh(x_L/2)$. On the right we enclose $e^{-x}$ and $h$ on $x\ge X$.

\lead{Polynomial coordinates and jump directions}
For one stored piece on \([x_L',x_R']\) let \(d=x_R'-x_L'>0\). The file uses \(z=(x_R'-x)/d\). Thus
\[
 U=\sum_{i=0}^{12}u_i z^i,\qquad
 \frac{\dd U}{\dd x}=-\frac1d\sum_{i=1}^{12}i u_i z^{i-1}.
\]
In increasing \(x\), a lower certificate for existence may jump upwards in \(P\), hence downwards in \(U\). An upper certificate allows the reverse jumps. The checker uses exact rational exponents and the stored binary endpoints. Arb encloses the decimal coefficients. Floating-point search selects the upper witness, whose sign is then checked with Arb.
\para{Reproduction.} To check the stored pieces, run the following command from the source directory.
\begin{center}\texttt{python anc/certify.py -{}-replay}\end{center}
\noindent Omit \texttt{-{}-replay} to regenerate the pieces and check them. Both runs passed all ten pairs with Python 3.12.16, python-flint 0.8.0 and FLINT 3.3.1 using Arb \cite{J} at 128 bits. The logs are \texttt{anc/replay.log} and \texttt{anc/certificates.log}. The proof assumes a correct checker and arithmetic.

\noindent The computation uses \CFprog{1}. For ODE candidates see \CFprog{2}. See \CFprog{3}--\CFprog{7} and \CFprog{17} for checks, \CFprog{8}--\CFprog{14} for figures and \CFprog{15}--\CFprog{16} for explorations.
\vfill\trail{\jump{lower}{Return to the lower bound}\qquad \jump{tab:cert}{Certified intervals}}

\clearpage
\CFwhere{D\enspace / \enspace Comparison at singular endpoints}
\section{Comparison without finite endpoint data}\label{detail}
\noindent This gives the comparison details used in \CFuse{prop:crit}{Proposition~\ref*{prop:crit}} and in \CFuse{thm:B}{Theorem B}. Time here is $t$ in \eqref{scale}, or $x$ if the fields and derivatives are both returned to the unscaled variable. Write $M=\max(A,B)$ in that same variable.

\CFstep{1}{Comparison on compact pieces}
On a common compact subinterval for two finite graphs, let $L$ be a Lipschitz constant of $M$ on the strip between them. For $u'\le M(t,u)$ and $v'\ge M(t,v)$, the absolutely continuous function $(u-v)_+$ has derivative at most $L(u-v)_+$ almost everywhere. Multiplying by $e^{-Lt}$ preserves the initial order. An upward jump of $v$ also preserves it. For backward comparison change $t$ to $-t$ and $M$ to $-M$. In particular the upper certificate, which has derivative below $M$ in forward time, bounds a candidate from above to the left if it does so at the right endpoint. At a strict contact of a differentiable supersolution with an exact solution the derivative of their difference is positive. This last assertion requires strictness at that point.

\CFstep{2}{A supremum that is attained}
For fixed start $t_0>0$ the set of global initial values above $h(t_0)$ is downward closed within that interval. Indeed $B(t,h)=h'$ prevents a first loss of strict separation on any compact interval by the same Lipschitz estimate. The smaller solution remains bounded above by the larger one. Blow-up cannot occur while $Z\ge\Lambda$, since $M<0$ there. Thus every finite blow-up passes $N>0$ in \eqref{N} before its endpoint. The converse is Lemma~\ref{lem:barrier}. This strict finite-time event persists under perturbation, so the set is relatively closed. If the supremum is finite and the set is nonempty, it belongs to the set. If its trajectory were below a later supremum, continuous dependence would let us raise the initial value and still reach a global starting value, a contradiction.

\CFstep{3}{Working to the left of the pole}
Let $P$ solve $P^\prime=M(t,P)$ above $h$, with $P(t_0)>E$ and $t_0<t_\Lambda$ where \eqref{cubic} holds on $(0,t_0]$ with constants $E,c_0$. Going backwards, $P$ increases and
\[
 P(t)^{-2}\le P(t_0)^{-2}-2c_0(t_0-t).
\]
If the right side vanishes at a positive time, the trajectory must blow up going backwards at or before reaching that time. A finite solution from an earlier start extends through this pole since $M<0$ up to $t_\Lambda$. Just to the right it lies below the diverging branch. Step 1 then applies with finite values. This is the comparison used also when the parameters vary in \CFuse{lem:cont}{Lemma~\ref*{lem:cont}}.

\clearpage
\CFwhere{D\enspace / \enspace Strictness and the old condition}
\noindent{\sffamily\bfseries\color{Navy}Appendix D \enspace / \enspace The two endpoint tests}\par
\CFstep{4}{Strictness of a lower certificate}
Let $x_p$ denote the pole of the envelope in $x$ coordinates. For every $x_0\ge x_L$, starting an exact solution at the right-hand value of the lower certificate gives a global solution by Step 1. This proves $\widehat P>\rx_\vs$ there, including the joints. The polynomial pieces need not themselves join to a smooth MPF.

If $x_p\ge x_L$ this settles the whole finite branch. Otherwise set $d(x)=\widehat P(x)-\rx_\vs(x)$ on $(x_p,x_L]$. At every zero we have
\[
 d'=M(x,\rx_\vs)-\rx_\vs'<0 .
\]
A zero would give a negative value immediately to its right. The first subsequent return to zero would have nonnegative derivative, since $d(x_L)>0$. This is impossible. Strict admissibility now gives a neighborhood of the lower degree by Proposition~\ref{prop:openclosed}(d). At the other endpoint an exclusion suffices because the critical degree is attained.

\CFstep{5}{The uniform tail in the openness argument}
Write $\Lambda_{\max}$ for the largest $\Lambda$ on a compact neighborhood in $\PP$. Choose $t$ so large that $4t e^{-t}<1/\Lambda_{\max}$ and $t^2e^{-t}<1/\Lambda_{\max}$ thereafter. At a contact with $T_+=(1+h)/2$, $P\ge1/(\Lambda t)$ and $Z+\mu\ge2/t$ give $T^\prime<-1/(2\Lambda t^2)<T_+^\prime$. This gives one cutoff. Beyond it every zero of $T-T_+$ crosses downwards. A single such contact would force a negative tail for that fixed pair. The two contradictions in Lemma~\ref{lem:inf} are pointwise in the parameters, including $\mu=0$. They exclude any such pair beyond the common cutoff. This order of quantifiers permits the compact middle interval and the backward estimate of Step 3 to be used independently.

\CFstep{6}{Recovering the derivative condition}
In the case $m\ge1$, $s>2$, write $z=T-T_\infty$, $\beta=2+P_\infty>0$ and $z'=\beta z+e(x)$ with $e(x)\to0$. Boundedness gives
\[
 z(x)=-\int_x^\infty e^{-\beta(u-x)}e(u)\,\dd u,\qquad
 |z(x)|\le \beta^{-1}\sup_{u\ge x}|e(u)|.
\]
Thus $z,z'\to0$. In $r=e^{-x}$ this yields $rT_r\to0$, hence a continuous first derivative of the extended profile at zero as in \S\ref{sec:five}. For $y=r\alpha$ with $y(0)=c>0$, the expression $r(\alpha_a+c/r^2)=y_r-(y-c)/r$ at $(r,1)$ tends to zero. This supplies the stated little-oh estimate. \hfill$\square$

\clearpage
\CFwhere{E\enspace / \enspace A certified cone for the sixth power}
\normaltext
\section{The reach for the sixth power}\label{app:reach}
Figure~\ref{fig:relief} suggests a ratio near $9.8$. We first verify an interval of width $10^{-5}$ without the grid. A second calculation on p.~\pageref{pr:ratio} reduces the width to $10^{-9}$. Corollary~\ref{cor:attain} is independent of both checks.

\begin{CFproposition}{\hyperref[proof:sixreach]{A rational enclosure of the largest cone}}\label{pr:sixreach}
\CFhyp{Let $a,b>0$ be principal curvatures, $H=a+b$ and $F=H^6$. Write $\Rr(1,6)$ for the supremum of $R>1$ admitting a maximum-principle function as in Definition~\ref{def:mpf} on $\max(a,b)<R\min(a,b)$.}
\CFcon With the finite polynomial checks of \CFprog{18},
\[
  \color{Navy}\boxed{\quad 9.80729<\Rr(1,6)<9.80730 .\quad}
\]
The two decimals are exact rationals. A test exists on the open cone of ratio $\Rr(1,6)$.
\end{CFproposition}

\phantomsection\label{proof:sixreach}
\CFproofhead{pr:sixreach}{Proposition~\ref*{pr:sixreach}}
\CFstep{1}{Turn the pole into a finite starting slope}
For either proposed $R$ take $X=\log R$ and the branch $Y$ in Proposition~\ref{prop:cone}. Use $a<b$. As $x$ decreases from $X$, $r=a/b=e^{-x}$ increases from $r_0=1/R$. Put
\[
  v=\sqrt{r-r_0},\qquad p(v)=1/Y(-\log r).
\]
Then $r=r_0+v^2$, $\dd x/\dd v=-2v/r$ and $p(0)=0$ by continuity. The positive branch is defined for $0<v<v_\ell:=\sqrt{e^{-\ell}-r_0}$. We use $s=6$, $h=r$, $\kappa=1/(1+r)$ and $Q=(1+r)/(1-r)$. Thus $\dd p/\dd v=(2v/r)p^2\max(A,B)$ at $Y=1/p$, and
\begin{equation}\label{reach:poly}
\begin{aligned}
 Dp\,\frac{\dd p}{\dd v}&=2v\max\{f(r,p),g(r,p)\},\qquad D=r^2(1-r^2),\\
 f(r,p)&=r(1+p)\bigl(5-7r-(1+r)p\bigr),\\
 g(r,p)&=-r(1-r^2)p^2-(1-rp)\bigl(7-5r-(1+r)rp\bigr).
\end{aligned}
\end{equation}
Indeed, multiplying $A(x,1/p)$ and $B(x,1/p)$ by $r(1-r^2)p^3$ gives $f$ and $g$. The maximum selects $f$ near zero since $f(r_0,0)>0>g(r_0,0)$. The right side of $(p^2)'=4v f(r,p)/D$ extends continuously to zero. Integrate first from $\epsilon>0$ to $v$ and let $\epsilon\downarrow0$ to obtain
\[
 p(v)^2=\frac{2f(r_0,0)}{D(r_0)}v^2+o(v^2),\qquad
 \lim_{v\downarrow0}\frac{p(v)}v
  =\sqrt{\frac{2f(r_0,0)}{D(r_0)}} .
\]
Since $\rx_+=(1+r^2)/(5(1-r))$, the two lower bounds on $Y$ in \eqref{conecrit} are equivalent to
\begin{equation}\label{reach:ob}
  1-rp\ge0,\qquad 5(1-r)-(1+r^2)p\ge0 .
\end{equation}
\lead{Reading the enclosure}
\begin{center}
\CFfigurealt{Increasing cone ratios. Existence holds through 9.80729, nonexistence from 9.80730. The largest admissible ratio lies strictly between the two bounds.}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small,text=Navy]
\fill[Note] (3.45,-.03) rectangle (9.25,1.04);
\draw[Blue,line width=1.5pt] (0,0)--(3.45,0);
\draw[Navy,densely dotted,line width=1.15pt] (3.45,0)--(9.25,0);
\draw[Navy,line width=.9pt,->] (9.25,0)--(12.85,0);
\foreach \x/\lab in {3.45/9.80729,9.25/9.80730}{
 \draw[Navy] (\x,-.10)--(\x,.16);
 \node[below] at (\x,-.13){$\lab$};}
\node at (1.72,.52){MPF exists};
\node at (6.35,.55){$\Rr(1,6)$ lies in this interval};
\node at (11,.52){No MPF};
\node[below] at (12.65,-.13){$R$};
\end{tikzpicture}\CFfigureend
\end{center}
\noindent The barriers in Step~2 certify the two outer regions. The highlighted interval is narrowed further in Proposition~\ref{pr:ratio}.
\vfill\trail{\jump{prop:cone}{Cone criterion}\qquad\jump{reach:comparison}{Comparison}\qquad\jump{reach:check}{Exact checks}}

\clearpage
\CFwhere{E\enspace / \enspace Two comparisons in opposite directions}
\normaltext
\phantomsection\label{reach:comparison}
\CFstep{2}{Which side of the solution do we need?}
Use a continuous piecewise polynomial $W(v)$ on $[0,V]$ with $r_0+V^2<1$, $W(0)=0$ and $W>0$ in the interior. For $j=f,g$ write
\[
  L_j[W]=D\,W\,\frac{\dd W}{\dd v}-2v\,j(r,W).
\]
At a join test each incident piece with its own one-sided derivative. On the first piece test the strict signs of $L_j/v$ up to and including zero. The polynomials need only be continuous across joins. The MPF is recovered from $Y$ by Proposition~\ref{prop:cone}.

\begin{center}\small\renewcommand{\arraystretch}{1.32}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
$R$ & Required sign for $v>0$ & Comparison & End of the barrier\\\midrule
$9.80729$ & $L_f,L_g>0$ & $p<W$ & $W(V)=0$\\
$9.80730$ & $\min(L_f,L_g)<0$ & $p>W$ & reaction fails\\
\bottomrule
\end{tabular*}
\end{center}
For the second row use $L_f<0$ on the first piece. Since
\[
 \lim_{v\downarrow0} L_f[W]/v=D(r_0)W'(0)^2-2f(r_0,0)
\]
and $W'(0)\ge0$, Step~1 gives the stated strict order for small $v>0$. At a first contact with $p=W>0$, use the incoming derivative $W'_-$, including at a join. Equation~\eqref{reach:poly} gives
\[
  D W\,(W'_- -p')=\min\{L_f[W],L_g[W]\}.
\]
In the first row $W-p$ would reach zero from above, so $W'_--p'\le0$, whereas the minimum is positive. In the second row $W-p$ would reach zero from below, so $W'_--p'\ge0$, whereas one negative residual makes the minimum negative. This also excludes contact at $V$ when both heights are positive.

\lead{The smaller cone admits a test}
If $v_\ell>V$, continuity would give $0<p(V)\le W(V)=0$. Thus $v_\ell\le V$. Both expressions in \eqref{reach:ob} decrease in $p$ and are strictly positive at $W$. Hence they are positive at $p$ throughout $(0,v_\ell)$. Proposition~\ref{prop:cone} gives existence.

\lead{The larger cone admits none}
If $v_\ell\le V$, then $e^{-\ell}=r_0+v_\ell^2<1$, so $\ell>0$. The left pole gives $p\to0$, contradicting $p>W$ and $W(v_\ell)>0$. Thus $V<v_\ell$. At $V$ the second expression in \eqref{reach:ob} is strictly negative at $W(V)$, hence also at $p(V)>W(V)$. This violates the necessary inequality.

\scopebox{Why both bounds are strict}{Fix $W$ and its mesh. On the first piece $W(0)=0$ makes $L_j/v$ jointly continuous in $(R,v)$ even at zero. All required strict signs persist on the finitely many closed pieces for nearby $R$. The prescribed endpoint zeros stay fixed. Thus a slightly larger cone still works in the first row and a slightly smaller one still fails in the second. Admissibility is downward closed by restriction.}
\vfill\trail{\jump{pr:sixreach}{Statement}\qquad\jump{reach:check}{Polynomial checks}}

\clearpage
\CFwhere{E\enspace / \enspace Exact verification on closed intervals}
\normaltext
\phantomsection\label{reach:check}
\CFstep{3}{Check the inequalities on whole intervals}
The data in \texttt{anc/reach.json} specify the two barriers exactly. Each piece uses $u\in[0,1]$, $v=v_i+d_i u$ with $d_i=v_{i+1}-v_i>0$, and $W(v)=\sum_k c_k u^k$. Successive $v_{i+1}$ are stored in units of $10^{-18}$ starting from $v_0=0$, and $c_k$ in units of $10^{-30}$. The constant on each new piece equals the sum of the coefficients of the immediately preceding piece. The second row uses $f$ (code $0$) on its first 85 pieces and $g$ (code $1$) on its last 18. The first row uses both fields throughout.

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrrll@{}}
\toprule
Ratio & Pieces & Max.\ degree of $W$ & $V$ & Condition at $V$\\\midrule
$9.80729$ & 120 & 14 & $0.886$ & linear tail to zero\\
$9.80730$ & 103 & 14 & $0.777277$ & $5(1-r)<(1+r^2)W$\\
\bottomrule
\end{tabular*}
\end{center}
The exact residual on a piece is
\[
 d_i L_j[W]=r^2(1-r^2)W\,\frac{\dd W}{\dd u}-2d_i v\,j(r,W).
\]
On the first piece divide by $u$ after checking the constant coefficient is zero. Since $v=d_0u$, this gives $d_0^2 L_j/v$, including its limit at zero. Positivity of $W$ uses the same division on the first piece. The linear tail in the first row is checked by its two endpoint values.

\lead{From signs of coefficients to signs of polynomials}
For a polynomial $C(u)=\sum_{j=0}^n a_j u^j$, its degree-$n$ Bernstein coefficients are
\[
  \beta_k=\sum_{j=0}^k a_j\,\frac{\binom{k}{j}}{\binom{n}{j}}\qquad(0\le k\le n).
\]
This follows by expanding $u^j(u+(1-u))^{n-j}$ in the basis $\binom{n}{k}u^k(1-u)^{n-k}$. The basis is nonnegative and sums to one. To certify $C>0$ the verifier checks $\beta_k>0$ for every $k$, bisecting by repeated midpoint averaging if needed. The child coefficients are the successive left and right ends of the averaging rows, reversing the right list. The code multiplies the initial coefficients by $n!$ and a common positive denominator, then both child lists by $2^n$ at each split. A failed sign test at the depth limit rejects the data.

For both rows \CFprog{18} checks the partition, continuity, positivity, residuals and the indicated obstacle tests. It uses only integers and rational numbers. The signs in Step~2 follow. Corollary~\ref{cor:attain} gives attainment on the open cone.\done

\scopebox{Reproduction}{Run \texttt{python3 -I -S anc/reach\_check.py} from the directory of \texttt{main.tex}. The input polynomials are witnesses. The construction by \CFprog{20} requires no accuracy guarantee. A separate calculation in \CFprog{19} starts from the level direction in Definition~\ref{def:mpf}.}
\vfill\trail{\jump{pr:sixreach}{Certified interval}\qquad\jump{cor:attain}{Attainment}\qquad\jump{pr:ratio}{Second certificate}}

\clearpage
\CFwhere{E\enspace / \enspace A second certificate for the sixth power}
\normaltext
\subhead{A narrower interval from the reciprocal ratio}
Changing the ratio coordinate changes the differential equation, the mesh and the comparison polynomials. We keep the analytic cone criterion. This second calculation can be checked without the first set of polynomials.

\begin{CFproposition}{\hyperref[proof:ratio]{A second enclosure of width $10^{-9}$}}\label{pr:ratio}
\CFhyp{Let $H=a+b$ for positive principal curvatures $a,b$. For the speed $F=H^6$, let $\Rr(1,6)$ be the supremum of all $R>1$ admitting an MPF as in Definition~\ref{def:mpf} on $\max(a,b)<R\min(a,b)$.}
\CFcon With the exact polynomial checks of \CFprog{21},
\[
  \color{Navy}\boxed{\quad 9.807294354<\Rr(1,6)<9.807294355 .\quad}
\]
The bounds are exact. A single MPF covers all ratios strictly below $\Rr(1,6)$.
\end{CFproposition}

\phantomsection\label{proof:ratio}
\CFproofhead{pr:ratio}{Proposition~\ref*{pr:ratio}}
\CFstep{1}{Measure distance from the outer ratio}
On $a<b$ put $\lambda=b/a$, $t=\sqrt{R-\lambda}$ and $Z(t)=1/Y(\log\lambda)$ for the branch in Proposition~\ref{prop:cone} with $X=\log R$. Its positive interval becomes $0<t<t_\ell=\sqrt{R-e^\ell}$. With $\lambda=R-t^2$ we have $\dd x/\dd t=-2t/\lambda$, so
\[
  \frac{\dd Z}{\dd t}=\frac{2t}{\lambda}Z^2 M(\log\lambda,1/Z).
\]
Using $h=1/\lambda$, $\kappa=\lambda/(1+\lambda)$ and $Q=(\lambda+1)/(\lambda-1)$ gives
\begin{equation}\label{ratio:ode}
\begin{aligned}
 (\lambda^2-1)Z\,\frac{\dd Z}{\dd t}
   &=2t\max\{\tilde f(\lambda,Z),\tilde g(\lambda,Z)\},\\
 \tilde f(\lambda,Z)&=(1+Z)(5\lambda-7-(\lambda+1)Z),\\
 \tilde g(\lambda,Z)&=5\lambda-7\lambda^2+4(2\lambda-1)Z-(\lambda+1)Z^2.
\end{aligned}
\end{equation}
Indeed, multiply the fields $A$ and $B$ of \eqref{G1} and \eqref{G2} at $P=1/Z$ by $(\lambda^2-1)Z^3/\lambda$ to get the two fields. Equivalently they are $\lambda^2 f(1/\lambda,Z)$ and $\lambda^2 g(1/\lambda,Z)$. The two inequalities in \eqref{conecrit} become
\begin{equation}\label{ratio:ob}
  \lambda-Z\ge0,\qquad
  \mathcal B(\lambda,Z):=5\lambda(\lambda-1)-(\lambda^2+1)Z\ge0.
\end{equation}
The pole gives $Z(0)=0$ by extension. Since $5R-7>0>5R-7R^2$, integration of the equation for $Z^2$ yields
\[
  \lim_{t\downarrow0}\frac{Z(t)}t=\sqrt{\frac{2(5R-7)}{R^2-1}} .
\]
\scopebox{Same comparison, new data}{The factor $\lambda^2-1$ is positive throughout both tests. For an upper barrier both residuals must be positive. For a lower barrier a negative residual for either field suffices. No location of a switch between the fields is assumed.}
\vfill\trail{\jump{prop:cone}{Cone criterion}\qquad \jump{ratio:check}{Exact checks}\qquad\jump{ratio:code}{New data}}

\clearpage
\CFwhere{E\enspace / \enspace Checking the reciprocal ratio}
\normaltext
\phantomsection\label{ratio:check}
\CFstep{2}{Compare on the entire interval of interest}
For each new piecewise polynomial $W$ on $[0,T]$, take $t=t_i+d_i u$ on piece $i$, with $d_i=t_{i+1}-t_i>0$ and $0\le u\le1$. For $j=\tilde f,\tilde g$ put
\[
 \mathcal D_j=(\lambda^2-1)W\,\frac{\dd W}{\dd u}-2d_i t\,j(\lambda,W).
\]
The verifier checks $R-T^2>1$, continuity, $W(0)=0$ and $W>0$ in the interior. On the first piece test $W/u$ and $\mathcal D_j/u$ after exact division. The signs in the table apply on closed pieces with the indicated division at zero.
\begin{center}\small\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlll@{}}
\toprule
$R$ & Pieces & $T$ & Residuals & Terminal condition\\\midrule
$9.807294354$ & 287 & $2.94530$ & both $>0$ & $W(T)=0$\\
$9.807294355$ & 246 & $2.89674212$ & min $<0$ & $\mathcal B(\lambda(T),W(T))<0$\\
\bottomrule
\end{tabular*}
\end{center}
For the lower barrier the first field is $\tilde f$. As $u\downarrow0$, $\mathcal D_{\tilde f}/u$ tends to $d_0^2[(R^2-1)W_t(0)^2-2(5R-7)]$ on the initial piece. This starts the two strict comparisons of p.~\pageref{reach:comparison}. At a first positive contact the sign of the minimum residual is that of $W'_--Z'$ because $d_i(\lambda^2-1)W>0$. This rules out contact in either case.

In the first row both inequalities in \eqref{ratio:ob} hold strictly at $W$. Since $0<Z<W$ up to the earlier endpoint and $W(T)=0$, we have $t_\ell\le T$. Thus both bounds hold throughout the positive branch. In the second row $Z>W$ and $W(T)>0$. If $t_\ell\le T$, the left pole of $Y$ at $\ell\ge\log(R-T^2)>0$ gives $Z\to0$, a contradiction. Thus $Z(T)$ exists. Since $\mathcal B$ decreases in its second argument,
\[
 \mathcal B(\lambda(T),Z(T))<\mathcal B(\lambda(T),W(T))<-10^{-11}.
\]
 Proposition~\ref{prop:cone} gives existence and exclusion respectively.

\CFstep{3}{Verify the signs by integer arithmetic}
Clear positive denominators. For any resulting polynomial $C(u)=\sum_{k=0}^n c_k u^k$, let $z$ run over the unit circle. Then $u=(2+z+z^{-1})/4$ spans $[0,1]$. Since $2+z+z^{-1}=z^{-1}(1+z)^2$,
\[
 4^n C(u)=h_0+\sum_{j=1}^n h_j(z^j+z^{-j}),\qquad
 h_j=\sum_{k=j}^n 4^{n-k} c_k\binom{2k}{k+j}.
\]
As $|z^j+z^{-j}|\le2$, the test $h_0>2\sum_{j=1}^n|h_j|$ proves $C>0$. Apply this to $-C$ for a negative sign. If needed, substitute $u/2$ and $(1+u)/2$ and verify both halves. The linear tail to zero is checked directly. On the supplied data \CFprog{21} proves all signs with 1492 and 492 interval bounds respectively. The maximum bisection depth is 13.

Keep both barriers and their meshes fixed. All strict tests persist for nearby $R$ by compactness, including the divided tests since $\mathcal D_j(0)=0$ for every $R$ on the first piece. Restriction then gives both strict bounds. Corollary~\ref{cor:attain} gives attainment on the open cone.\done
\vfill\trail{\jump{pr:ratio}{Narrower interval}\qquad\jump{pr:sixreach}{First certificate}\qquad\jump{ratio:code}{Programs}}

\clearpage
\CFwhere{Glossary\enspace / \enspace Concepts and definitions}

\CFglossary\label{glossary}
\begingroup\fontsize{10.9}{13.7}\selectfont\setlength{\parskip}{6pt}
\newcommand{\entry}[3]{\par\noindent\hyperref[#1]{\CFtag{#2}\,{\sml(p.\,\pageref*{#1})}}\enspace #3}
\entry{def:admissible}{Admissibility}{In the scaled parameter domain, an alive pair is admissible for a sign if the largest profile clears its reaction bound. Strict admissibility requires strict inequality at each finite point of the profile.}
\entry{def:alive}{Alive pair}{Every starting time \(t_0>0\) admits an initial height strictly above \(h(t_0)\) whose solution remains finite for all larger times.}
\entry{lem:barrier}{Barrier}{An upper bound on the height of every global profile wherever \(Z<\Lambda\). Reaching the barrier forces blow-up in finite time.}
\entry{def:old}{Condition (5)}{An additional asymptotic restriction on \(\alpha=-w_a/w_b\) and its derivative as \(a/b\) tends to zero, used in Part~I.}
\entry{def:cone}{Cone}{The open set \(\Gamma_R\) of positive curvature pairs for which the larger curvature is less than \(R\) times the smaller.}
\entry{cor:contact}{Contact}{Equality between the largest profile and the reaction bound. From contact onwards all MPF profiles agree.}
\entry{dual}{Dual speed}{The speed obtained by inverting both curvatures and reversing the sign. In the atlas this is reflection through the origin.}
\entry{def:alive}{Largest profile}{The supremum of global starting heights. Its finite part solves the extremal differential equation and diverges at its left endpoint.}
\entry{def:mpf}{Maximum-principle function}{A homogeneous \(C^2\) test satisfying Definition~\ref{def:mpf}. Its maximum cannot increase while the curvatures stay in its domain, the full cone or a specified subcone.}
\entry{def:profile}{Obstacle}{The strict lower bound \(P>h\) encoding condition (3). Equality here is forbidden, even though equality in the reaction bound is allowed.}
\entry{def:profile}{Profile}{The dimensionless function \(P\) obtained from the logarithmic derivative of \(w\). Its definition uses the sign of the speed.}
\entry{def:cone}{Reach}{The supremum of the cone sizes admitting an MPF, with value one if no such cone exists. For the Hölder family every finite reach above one is attained on its open cone (Corollary~\ref{cor:attain}).}
\entry{lem:normal}{Reaction bound}{For \(s>1\) the lower bound \(\varrho_\delta\) on \(P\) equivalent to \(C_w\le0\). Reflection changes this bound.}
\entry{sec:notation}{Reflected order}{The signed quantity \(m=\delta\xi\). A dual pair has the same \(m\) and the same degree magnitude \(s\).}
\entry{Pv}{Vanishing function}{A candidate with \(C_w\equiv0\). In contraction above degree one, its profile is fixed by the reaction equality.}
\par\endgroup

\clearpage
\CFwhere{Notation\enspace / \enspace Flow and sign conventions}
\CFnotation\label{sec:index}
\noindent On the axes read $(\xi,\sigma)=(\vs m,\vs s)$. The points $(1,5.6)$ and $(-1,-5.6)$ share $m=1$ and $s=5.6$. A prime denotes differentiation in the current variable, $x$ or $t$.

\begingroup\small\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{.221\linewidth}p{.545\linewidth}p{.199\linewidth}@{}}
\toprule\textbf{Symbol}&\textbf{Meaning and scope}&\textbf{First definition}\\\midrule
\multicolumn{3}{@{}l}{\color{Navy}\bfseries Flow and maximum principle}\\
$a\le b$, $H,K,\abs A$&Principal curvatures, $a+b$, $ab$, $\sqrt{a^2+b^2}$&Section~\ref{sec:answer}\\
$F$, $\nu$, $\tau$, $\tau_{\mathrm e}$&Signed speed, outer normal, flow time, extinction time&\eqref{flow}, Cor.~\ref{cor:flow}\\
$f_\xi$, $F_\xi^\sigma$&H\"older mean up to scale, signed power&\eqref{hoelder}\\
$\sigma$, $\vs$, $s$&Signed degree, sign $\vs=\sgn(\sigma)$, magnitude $s=|\sigma|$&Section~\ref{sec:notation}\\
$\xi$, $m$&Order of the H\"older mean and reflected order $m=\vs\,\xi\in\R$&Section~\ref{sec:notation}\\
$A^\circ$, $\Pi$&Trace-free second fundamental form and a uniform upper bound for $b/a$&\hyperref[pinch]{Sec.\ 1.5, p.\,\pageref*{pinch}}\\
$\Psi$&Scale-invariant quotient $w^{\sigma/\chi}/F$&\hyperref[pinch]{p.\,\pageref*{pinch}}\\
$w$, $\chi$&Maximum-principle function and its degree&Def.~\ref{def:mpf}\\
$\alpha$, $D_\alpha^2 f$&Slope $-w_a/w_b$, Hessian on the fixed vector $(1,\alpha)$&\hyperref[def:hessian]{p.\,\pageref*{def:hessian}}\\
$B_\times$&Mixed coefficient $(w_bF_a-w_aF_b)/(a-b)$&\eqref{CEG}, p.\,\pageref{CEG}\\
$C_w$, $E_w$, $G_w$&Reaction and the two gradient coefficients&\eqref{CEG}\\
$s_+(m)$, $s_-(m)$&Positive thresholds at orders $m$ and $-m$ for $m\ge0$&Theorem~\ref{thm:A}\\
$\underline s$, $\overline s$&Lower and upper bounds on a fixed $s_\vs(m)$&Section~\ref{sec:cert}\\
$\Aa(m)$, $\Lambda_\infty$&Upper bound and common limiting slope&\eqref{Am}, \eqref{slope}\\
$\Gamma_R$, $\Rr(\xi,\sigma)$&Cone of ratios below $R$ and reach of the test&Section~\ref{sec:reachintro}\\[6pt]
\multicolumn{3}{@{}l}{\color{Navy}\bfseries One-dimensional inequalities}\\
$r$, $x$, $Q$&$a/b$, $\log(b/a)$, $\coth(x/2)=(1+r)/(1-r)$&Section~\ref{sec:notation}\\
$q$, $\eta$&Logarithmic slopes of the speed and the MPF&\eqref{qeta}\\
$\eps$, $\kappa$, $h$, $P$&$\eps=\kappa(1+P)$, $\kappa=1/(1+h)$. For H\"older means $h=r^m$. The profile of $w$ satisfies $P>h$.&\eqref{uni}\\
\bottomrule
\end{tabular}
\endgroup

\vfill\trail{\jump{n2}{Scaled variables and certificates}\qquad \jump{glossary}{Glossary}}

\clearpage
\CFwhere{Notation\enspace / \enspace Profiles and certificates}
\phantomsection\label{n2}
\heading{Index of notation \enspace · \enspace continued}

\begingroup\small\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{.221\linewidth}p{.545\linewidth}p{.199\linewidth}@{}}
\toprule\textbf{Symbol}&\textbf{Meaning and scope}&\textbf{First definition}\\\midrule
\multicolumn{3}{@{}l}{\color{Navy}\bfseries Changes of variable and profile bounds}\\
$F^*$, $w^*$&Reflected speed and test after inversion&\eqref{dual}\\
$P'$&Derivative in $x$ or, after scaling, in $t$. The latter is $1/m$ times the former.&\eqref{qeta}, \eqref{scale}\\
$A$, $B$, $M$&Gradient bounds in $x$ or $t$, with $M=\max\{A,B\}$&\eqref{G1}, \eqref{G2}\\
$t$, $\mu$, $\Lambda$, $Z$&For $m>0$, $t=mx$, $\mu=1/m$, $\Lambda=s/m$, $Z=Q/m$. At $\mu=0$ use $Z=2/t$.&\eqref{scale}\\
$\rx_\vs$&Reaction bound for $s>1$ in $x$ and $t$&Lemma~\ref{lem:normal}, \eqref{rx}\\
$N$, $T$&Positions relative to the barrier and reaction bound&\eqref{N}, \eqref{T}\\
$\theta$, $w_\theta$&Scaling $P\mapsto\theta P$ and the corresponding function&\eqref{wtheta}\\
$v$, $P_v$&$F^2(a-b)^2/(ab)^2$ for contraction, with profile $P_v=\rx_+$&\eqref{Pv}\\[6pt]
\multicolumn{3}{@{}l}{\color{Navy}\bfseries Global profiles and certificates}\\
$\PP$, alive&$\mu\ge0$, $\Lambda>\sqrt2\,\mu$. Alive requires global starts at every $t_0>0$.&Section~\ref{sec:extremal}\\
$\bP$, $t_*$, $t_\Lambda$&Largest profile, its pole, solution of $Z(t_\Lambda)=\Lambda$&\eqref{hatP}\\
$c_\gamma$&Comparison curve $N=-\gamma$&Lemma~\ref{lem:largest}\\
$x_s$, $X$&$Q(x_s)=s$. On a cone $\Gamma_R$, $X=\log R$.&Prop.~\ref{prop:reach}, \ref{prop:cone}\\
$\adm_\vs(\mu)$, $\Lambda_\vs(\mu)$&Interval of admissible $\Lambda$ and its maximum&Section~\ref{sec:proofA}\\
$x_c$&Contact point at the critical magnitude&Cor.~\ref{cor:contact}\\
$x_{\mathrm{test}}$&Point of failure of the reaction bound&Section~\ref{sec:cert}\\
$y$&$r\alpha$, with $y^\vs=(P-h)/(1+P)$&\eqref{y}\\
$P_\infty$, $T_\infty$&Extremal limits $1/(s-1)$ and $s^2/((s-1)(2s-1))$&Section~\ref{sec:five}\\
$U$, $\Phi_1$, $\Phi_2$&$P^{-2}$ and the derivative bounds $-2A/P^3$, $-2B/P^3$&Section~\ref{sec:cert}\\
$v,p,W$ (App.~\ref{app:reach})&$\sqrt{r-1/R}$, reciprocal $1/Y$ and comparison polynomial&\eqref{reach:poly}\\
$\lambda,t,Z$ (App.~\ref{app:reach})&$b/a$, $\sqrt{R-\lambda}$ and $1/Y(\log\lambda)$&\eqref{ratio:ode}\\
$s_\nabla$&Common gradient threshold for $m=1$&Section~\ref{sec:cert}\\
\bottomrule
\end{tabular}
\endgroup

\scopebox{Local conventions}{In the proof of Corollary~\ref{cor:flow}, \(\Psi=w^{\sigma/\chi}/F\) is a scale-invariant quotient. In Sections~9--10 and Appendix~\ref{app:cert}, \(U=P^{-2}\) or \(Y^{-2}\) regularizes a large profile. The flow time is always \(\tau\).}

\vfill\trail{\jump{sec:index}{Flow and signs}\qquad \jump{sec:notation}{Parameter examples}}

\clearpage\CFwhere{References\enspace / \enspace Literature}
\phantomsection\label{refs}\addcontentsline{toc}{section}{References}
\providecommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begingroup\fontsize{10.8}{13.35}\selectfont

\endgroup

\clearpage\CFwhere{Program sources}\CFnormal
\phantomsection\section*{Program sources}\label{sources:prog}\addcontentsline{toc}{section}{Program sources}
\noindent Paths refer to the source archive accompanying this edition. The runtime baseline is Python 3.12.16 with assertions enabled. Use a copy for scripts that write files. Unless specified, inputs are constants and formulas in the source, arithmetic in proof scripts is exact, and output is written to the terminal. Records are relative to \texttt{anc/} unless a figure is named. See \texttt{anc/README.yaml} for details.
\par\CFtag{Reading the roles.} Only entries marked \emph{Part of the proof} can supply a required finite calculation. Independent checks are supplementary. Illustrations and explorations use approximate values where appropriate. A driver runs other tests.
\par Run commands from the directory containing \texttt{main.tex}.
Numerical plots may import NumPy 2.3.5. The ODE grid is not required for interval replay. The stored input pieces are not themselves a proof.
\begingroup\setlength{\parskip}{3pt}\raggedright
\CFprogram{1}{certify.py}{Part of the proof}{Twenty candidate records in pieces/ are enclosed on every polynomial piece and at both ends. The ten strict pairs in Table 1 require both comparison directions. Use Arb at 128 bits, python-flint 0.8.0 and NumPy 2.3.5.}{\texttt{python3 anc/certify.py --replay}\par Record\enspace \texttt{replay.log}\enspace $\cdot$\enspace\CFuse{sec:cert}{See the calculation}}
\CFprogram{2}{core.py}{Exploration}{ODE candidates and floating-point search for a witness during replay. The sign itself is checked with Arb by [Prog 1]. Imported by certify.py. Omit the replay switch only in a copy.}{\texttt{python3 anc/certify.py}\par Record\enspace \texttt{certificates.log}\enspace $\cdot$\enspace\CFuse{app:cert}{Numerical context}}
\CFprogram{3}{notation\_check.py}{Independent check}{SymPy 1.14.0 simplifies 58 algebraic identities, including the slope expansions. No sampling or assertion about limits.}{\texttt{python3 anc/notation\_check.py}\par Record\enspace \texttt{notation\_check.log}\enspace $\cdot$\enspace\CFuse{lem:log}{See the calculation}}
\CFprogram{4}{verify.py}{Independent check}{The formulas in the two rational tests and the sixth-power obstruction are compared by exact arithmetic and pointwise evaluations with mpmath 1.3.0. Only consistency is tested by sampling.}{\texttt{python3 anc/verify.py}\par Record\enspace \texttt{verify.log}\enspace $\cdot$\enspace\CFuse{rem:conj}{See the calculation}}
\clearpage\CFwhere{Programs\enspace / \enspace Checks and data}
\subhead{Additional checks and numerical data}
\CFprogram{5}{h5\_check.py}{Independent check}{Expand the sum of squares for the fifth power with rational coefficients and compare both polynomials.}{\texttt{python3 anc/h5\_check.py}\par Record\enspace \texttt{h5\_check.log}\enspace $\cdot$\enspace\CFuse{cor:conjecture}{See the calculation}}
\CFprogram{6}{atlas\_check.py}{Independent check}{Substitute the historical tests and compare the sign formulas by symbolic arithmetic with SymPy 1.14.0.}{\texttt{python3 anc/atlas\_check.py}\par Record\enspace \texttt{atlas\_check.log}\enspace $\cdot$\enspace\CFuse{sec:prev}{See the calculation}}
\CFprogram{7}{atlas\_ranges.py}{Independent check}{Check the ranges for entries 6 and 7 from the logarithmic identities with SymPy 1.14.0.}{\texttt{python3 anc/atlas\_ranges.py}\par Record\enspace \texttt{atlas\_ranges.log}\enspace $\cdot$\enspace\CFuse{sec:prev}{See the calculation}}
\CFprogram{8}{comparison.py}{Illustration}{Floating-point limiting degrees for the vanishing test give the comparison curve.}{\texttt{python3 anc/comparison.py}\par Record\enspace \texttt{v\_curve.csv}\enspace $\cdot$\enspace\CFuse{sec:explicit}{Figure context}}
\CFprogram{9}{diagrams.py}{Illustration}{Sample the plotted atlas and failure boundaries for the TikZ coordinates. Floating-point output is embedded in the drawings.}{\texttt{python3 anc/diagrams.py}\par Record\enspace \texttt{no separate log}\enspace $\cdot$\enspace\CFuse{sec:answer}{Figure context}}
\CFprogram{10}{data.py}{Illustration}{Generate the numerical ODE grid for the reach maps using NumPy. The archived input to the plots is data.json.}{\texttt{python3 anc/data.py newdata.json}\par Record\enspace \texttt{data.json}\enspace $\cdot$\enspace\CFuse{sec:reachintro}{Figure context}}
\clearpage\CFwhere{Programs\enspace / \enspace Figures and table checks}
\subhead{Figures, explorations and table checks}
\CFprogram{11}{heatmaps.py}{Illustration}{Render the supplied grid as the two reach maps, including the extrapolated tail. Uses NumPy, Pillow, ReportLab and pdfLaTeX.}{\texttt{python3 anc/heatmaps.py anc/data.json .}\par Record\enspace \texttt{fig\_relief.pdf, fig\_world.pdf}\enspace $\cdot$\enspace\CFuse{sec:reach}{Figure context}}
\CFprogram{12}{profile\_plot.py}{Illustration}{Render the profile comparison for powers of the mean curvature. Uses pdfLaTeX and TikZ.}{\texttt{python3 anc/profile\_plot.py fig\_profile.pdf}\par Record\enspace \texttt{fig\_profile.pdf}\enspace $\cdot$\enspace\CFuse{sec:ideas}{Figure context}}
\CFprogram{13}{far.py}{Illustration}{Read the numerical grid and draw the three scales of the atlas with NumPy and pdfLaTeX.}{\texttt{python3 anc/far.py anc/data.json .}\par Record\enspace \texttt{fig\_far.pdf}\enspace $\cdot$\enspace\CFuse{sec:cert}{Figure context}}
\CFprogram{14}{reach\_examples.py}{Illustration}{Estimate the marked reach values by numerical integration at the indicated step sizes.}{\texttt{python3 anc/reach\_examples.py}\par Record\enspace \texttt{reach\_examples.log}\enspace $\cdot$\enspace\CFuse{sec:reachintro}{Figure context}}
\CFprogram{15}{gradient\_only.py}{Exploration}{Numerical terminal-value comparison of the two gradient restrictions at order one.}{\texttt{python3 anc/gradient\_only.py}\par Record\enspace \texttt{gradient\_only.log}\enspace $\cdot$\enspace\CFuse{sec:cert}{Numerical context}}
\CFprogram{16}{offsets.py}{Exploration}{Sample critical offsets at large order by floating-point integration. These estimates do not enclose the limiting slope.}{\texttt{python3 anc/offsets.py}\par Record\enspace \texttt{offsets.log}\enspace $\cdot$\enspace\CFuse{sec:cert}{Numerical context}}
\CFprogram{17}{table\_check.py}{Consistency check}{Compare all twenty endpoints in the typeset source with the checker, the stored input headers and the replay log. Verify the partition of each stored domain. This check uses only the standard library.}{\texttt{python3 anc/table\_check.py}\par Record\enspace \texttt{table\_check.log}\enspace $\cdot$\enspace\CFuse{tab:cert}{Table 1}}
\clearpage\CFwhere{Programs\enspace / \enspace The sixth power}
\subhead{Two checks of the same barriers}
The two polynomial comparisons in Appendix~\ref{app:reach} use exact data in \texttt{anc/reach.json}. Both verifiers read this file from their own directory. The first is sufficient for Proposition~\ref{pr:sixreach}.
\CFprogram{18}{reach\_check.py}{Part of the proof}{Check all 223 pieces by integer arithmetic in the Bernstein basis. No external package is needed.}{\texttt{python3 -I -S anc/reach\_check.py}\par Record\enspace \texttt{reach\_check.log}\enspace $\cdot$\enspace\CFuse{reach:check}{Polynomial signs}}
\CFprogram{19}{reach\_direct.py}{Independent check}{Evaluate the original coefficients of Definition~\ref{def:mpf} by rational arithmetic with python-flint 0.8.0. Bound each polynomial about the midpoint of the interval and bisect as needed.}{\texttt{python3 anc/reach\_direct.py}\par Record\enspace \texttt{reach\_direct.log}\enspace $\cdot$\enspace\CFuse{def:mpf}{Gradient coefficients}}
\CFprogram{20}{reach\_build.py}{Exploration}{Construct candidate polynomials from local Taylor series with python-flint 0.8.0. The output is separate from the verified input. The proof uses no accuracy assumption on this step.}{\texttt{python3 anc/reach\_build.py}\par Output\enspace \texttt{reach-candidate.json}\enspace $\cdot$\enspace\CFuse{reach:comparison}{Comparison}}
\par\medskip
\lead{How the second check relates to the first}
At $(a,b)=(r,1)$ put $N=1-rp$ and $J=r(1+p)$. The level slope is $\alpha=N/J$. Differentiating $w_a+\alpha w_b=0$ in the level direction gives
\[
  D_\alpha^2w=-w_b(1-r\alpha)\,\partial_r\alpha.
\]
Substitute $F=(a+b)^6$ in \eqref{CEG}. With $r_u=\dd r/\dd u$ and $L_f,L_g$ from Appendix~\ref{app:reach}, this gives
\[
\begin{aligned}
 \frac{J\, C_w}{(1+r)^5 w_b}&=r(1+r)\big((1+r^2)p-5(1-r)\big),\\
 \frac{J^3(1-r)r_u}{6(1+r)^4 w_b}\,(E_w,\alpha^2G_w)
 & =-(1+r)^2d_i\,(L_g[p],L_f[p]).
\end{aligned}
\]
These identities hold in the interior with $\partial_r\alpha$ taken along the slope function. The verifier evaluates the cleared polynomials at $p=W$. At $v=0$ it divides the gradient expressions by $u$ before checking their signs, without assuming that $w$ extends to the cone boundary. \CFprog{19} proves positivity on each subinterval if the constant after centering exceeds the sum of the absolute values of the other coefficients in a coordinate ranging from $-1$ to $1$.
\vfill\trail{\jump{pr:sixreach}{Sixth power}\qquad \jump{cor:attain}{General theorem}\qquad\jump{sources:prog}{Program list}}
\clearpage\CFwhere{Programs\enspace / \enspace A second set of barriers}
\phantomsection\label{ratio:code}
\subhead{Independent polynomials in the reciprocal ratio}
Proposition~\ref{pr:ratio} uses \texttt{anc/reach-ratio.json}. The verification does not read \texttt{reach.json} or depend on the earlier calculation. Both proofs use the same analytic criterion and comparison argument.
\CFprogram{21}{reach\_ratio.py}{Part of the proof}{Check all 533 pieces by exact polynomial operations using python-flint 0.8.0. Integer coefficients on the unit circle bound the sign on each closed interval.}{\texttt{python3 anc/reach\_ratio.py}\par Record\enspace \texttt{reach\_ratio.log}\enspace $\cdot$\enspace\CFuse{ratio:check}{Sign calculation}}
\CFprogram{22}{reach\_ratio\_build.py}{Exploration}{Construct a separate pair of candidates with the Python standard library. The generator never overwrites the verified input.}{\texttt{python3 -I -S anc/reach\_ratio\_build.py}\par Output\enspace \texttt{ratio-candidate.json}\enspace $\cdot$\enspace\CFuse{pr:ratio}{Result}}
\par\medskip
\lead{Reading the data}
Each record contains $10^9R$ as an integer followed by the list of pieces. On the piece $t=t_i+d_i u$ the three stored entries are
\[
  10^{17}t_{i+1},\qquad \text{field code},\qquad
  (a_0,\ldots,a_n)\quad\text{with}\quad W=10^{-33}\sum_{k=0}^n a_k u^k .
\]
Start at $t_0=0$ and use $d_i=t_{i+1}-t_i$. The degree is at most 11. Code $0$ denotes $\tilde f$ and code $1$ denotes $\tilde g$. The upper barrier uses both fields on every piece. For the lower barrier the first 193 pieces use $\tilde f$ and the remaining 53 use $\tilde g$. The verifier requires exact agreement of adjacent endpoint values and rejects a failed check, including any unresolved sign at depth 20.

\lead{How the candidates were found}
For a chosen field $j$ in \eqref{ratio:ode} we fit the perturbed equation
\[
   (\lambda^2-1)W W_t=2t(j(\lambda,W)+\varepsilon),
   \qquad\varepsilon=\pm10^{-11}.
\]
\CFprog{22} uses the positive sign for the upper barrier and the negative sign for the lower one. It matches successive Taylor coefficients, shortens steps near a change of field and rounds the local polynomials to integers after rescaling. The upper barrier ends in a straight segment from $t=2.92530$ to $t=2.94530$.
\scopebox{What matters for the proof}{The verifier uses the unperturbed equation and the stored coefficients. Every sign is tested over an interval, including both sides of each join. The accuracy of the search and its estimates of switch locations play no role.}
\vfill\trail{\jump{pr:ratio}{Proposition~\ref*{pr:ratio}}\qquad\jump{sources:prog}{Program list}}
\endgroup


\begin{thebibliography}{ASurf}
\raggedright\setlength{\itemsep}{7pt}\setlength{\parsep}{0pt}\interlinepenalty=10000
\bibitem[AGau]{AGau} B.~Andrews, \href{https://doi.org/10.1007/s002220050344}{\emph{Gauss curvature flow: the fate of the rolling stones}}, Invent. Math. \textbf{138} (1999), 151--161.
\bibitem[ASurf]{ASurf} B.~Andrews, \href{https://doi.org/10.1007/s00526-010-0329-z}{\emph{Moving surfaces by non-concave curvature functions}}, Calc. Var. Partial Differential Equations \textbf{39} (2010), 649--657. \arx{math/0402273}.
\bibitem[AC]{AC} B.~Andrews and X.~Chen, \href{https://doi.org/10.4310/PAMQ.2012.v8.n4.a1}{\emph{Surfaces moving by powers of Gauss curvature}}, Pure Appl. Math. Q.~\textbf{8} (2012), 825--834. \arx{1111.4616}.
\bibitem[AGN]{AGN} B.~Andrews, P.~Guan and L.~Ni, \href{https://doi.org/10.1016/j.aim.2016.05.008}{\emph{Flow by powers of the Gauss curvature}}, Adv. Math. \textbf{299} (2016), 174--201. \arx{1510.00655}.
\bibitem[AM]{AM} B.~Andrews and J.~McCoy, \href{https://doi.org/10.1090/S0002-9947-2012-05375-X}{\emph{Convex hypersurfaces with pinched principal curvatures and flow of convex hypersurfaces by high powers of curvature}}, Trans. Amer. Math. Soc. \textbf{364} (2012), 3427--3447. \arx{0910.0376}.
\bibitem[BCD]{BCD} S.~Brendle, K.~Choi and P.~Daskalopoulos, \href{https://doi.org/10.4310/ACTA.2017.v219.n1.a1}{\emph{Asymptotic behavior of flows by powers of the Gaussian curvature}}, Acta Math. \textbf{219} (2017), 1--16. \arx{1610.08933}.
\bibitem[Ch]{Ch} B.~Chow, \href{https://doi.org/10.4310/jdg/1214439724}{\emph{Deforming convex hypersurfaces by the $n$th root of the Gaussian curvature}}, J.~Differential Geom. \textbf{22} (1985), 117--138.
\bibitem[CF1]{CF1} M.~Franzen, \emph{From maximum-principle functions to round convergence}, Curvature Flows, Paper~1, preprint v4.4 (2026). \href{https://hexagonmath.org/abs/2612.12664v1}{hexagon:2612.12664v1}.
\bibitem[Diss]{Diss} M.~Franzen, \href{https://nbn-resolving.de/urn:nbn:de:bsz:352-0-298036}{\emph{Existenz und Nicht-Existenz monotoner Größen für geometrische Flüsse. Potenzen von mittlerer und Gaußscher Krümmung}}, doctoral dissertation, Universität Konstanz, 2015. \href{https://nbn-resolving.de/urn:nbn:de:bsz:352-0-298036}{urn:nbn:de:bsz:352-0-298036}.
\bibitem[FK]{FK} M.~Franzen, \href{https://arxiv.org/abs/1312.5107}{\emph{On maximum-principle functions for flows by powers of the Gauss curvature}}, preprint (2013), \arx{1312.5107}.
\bibitem[Fr]{Fr} M.~Franzen, \href{https://arxiv.org/abs/1501.07259}{\emph{When maximum-principle functions cease to exist}}, preprint (2015), \arx{1501.07259}.
\bibitem[GLW]{GLW} S.~Gao, H.~Li and X.~Wang, \href{https://doi.org/10.1515/crelle-2021-0068}{\emph{Self-similar solutions to fully nonlinear curvature flows by high powers of curvature}}, J.~Reine Angew. Math. \textbf{783} (2022), 135--157. \arx{2011.04200}.
\newpage
{\sffamily\bfseries\color{Navy}\large References\enspace ·\enspace continued\par}
\bibitem[Ge]{Ge} C.~Gerhardt, \href{https://doi.org/10.1007/s00526-012-0589-x}{\emph{Non-scale-invariant inverse curvature flows in Euclidean space}}, Calc. Var. Partial Differential Equations \textbf{49} (2014), 471--489. \arx{1112.5626}.
\bibitem[GHL]{GHL} P.~Guan, J.~Huang and J.~Liu, \href{https://doi.org/10.1515/ans-2022-0077}{\emph{Non-homogeneous fully nonlinear contracting flows of convex hypersurfaces}}, Adv. Nonlinear Stud. \textbf{24} (2024), 141--154.
\bibitem[Hu]{Hu} G.~Huisken, \href{https://doi.org/10.4310/jdg/1214438998}{\emph{Flow by mean curvature of convex surfaces into spheres}}, J.~Differential Geom. \textbf{20} (1984), 237--266.
\bibitem[J]{J} F.~Johansson, \href{https://doi.org/10.1109/TC.2017.2690633}{\emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}}, IEEE Trans. Comput. \textbf{66} (2017), 1281--1292.
\bibitem[KS]{KS} H.~Kr\"oner and J.~Scheuer, \href{https://doi.org/10.1002/mana.201700370}{\emph{Expansion of pinched hypersurfaces of the Euclidean and hyperbolic space by high powers of curvature}}, Math. Nachr. \textbf{292} (2019), 1514--1529. \arx{1703.07087}.
\bibitem[LW1]{LW1} H.~Li, X.~Wang and Y.~Wei, \href{https://doi.org/10.1007/s10455-018-9625-1}{\emph{Surfaces expanding by non-concave curvature functions}}, Ann. Global Anal. Geom. \textbf{55} (2019), 243--279. \arx{1609.00570}.
\bibitem[L]{L} Q.-R.~Li, \href{https://doi.org/10.1090/S0002-9939-2010-10431-8}{\emph{Surfaces expanding by the power of the Gauss curvature flow}}, Proc. Amer. Math. Soc. \textbf{138} (2010), 4089--4102.
\bibitem[LWZZ]{LWZZ} T.~Luo, Y.~Wei, R.~Zhang and R.~Zhou, \href{https://arxiv.org/abs/2611.03249}{\emph{Entropy and round-point convergence for the $\sigma_k$-curvature flow}}, preprint (2026), \arx{2611.03249}.
\bibitem[Sc]{Sc} J.~Scheuer, \href{https://doi.org/10.1007/s12220-015-9627-1}{\emph{Pinching and asymptotical roundness for inverse curvature flows in Euclidean space}}, J.~Geom. Anal. \textbf{26} (2016), 2265--2281. \arx{1404.2719}.
\bibitem[Sn1]{Sn1} O.~C.~Schnürer, \href{https://doi.org/10.4310/jdg/1143571987}{\emph{Surfaces contracting with speed $|A|^2$}}, J.~Differential Geom. \textbf{71} (2005), 347--363. \arx{math/0409388v2}.
\bibitem[Sn2]{Sn2} O.~C.~Schn\"urer, \href{https://doi.org/10.1515/CRELLE.2006.088}{\emph{Surfaces expanding by the inverse Gau{\ss} curvature flow}}, J.~Reine Angew. Math. \textbf{600} (2006), 117--134. \arx{math/0412297}.
\bibitem[Sz2]{Sz2} F.~Schulze, \href{https://doi.org/10.2422/2036-2145.2006.2.06}{\emph{Convexity estimates for flows by powers of the mean curvature}}, Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{5} (2006), 261--277. Appendix by F.~Schulze and O.~C.~Schnürer, \href{https://www.numdam.org/item/ASNSP_2006_5_5_2_261_0.pdf#page=13}{\emph{The 2-dimensional case}}, pp.~273--276.
\end{thebibliography}
\end{document}